\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{graphicx,booktabs,array,microtype,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Sharp interleaving bounds and concave transport for finite merge trees},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\GW}{\operatorname{GW}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\anc}{\operatorname{anc}}
\graphicspath{{figures/}}
\begin{document}

\title[Sharp interleaving bounds and concave LCA transport]{Sharp interleaving bounds and concave transport\\ for finite merge trees}

\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}

\date{December 8, 2026}


\begin{abstract}
For finite merge trees encoded by least-common-ancestor heights, we establish sharp inverse bounds for Gromov--Wasserstein distortion and structural results for transport optimizers. For samples containing every leaf with positive mass, a simultaneous leaf-cover construction converts any coupling into explicit interleaving maps. The resulting bounds have optimal constants and leaf-mass exponents. Normalized interval examples establish the non-domination predicted by Pegoraro and Secchi as leaf masses deteriorate. Independently of leaf coverage, every real-valued Monge scalar cost defines a concave coupling functional. Power losses with exponent greater than one give strict concavity for geometrically distinct samples. These results yield sparse extreme optimizers and scaled permutation optimizers for equal-size uniform marginals. On a common hierarchy with a common probability vector and no global height-order reversals, the identity coupling attains the classical scalar kernel-distribution lower bound. We also derive exact rational plan certificates and a quantitative bound on entropy regularization bias in the objective.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}
\label{sec:p2-introduction}

A merge tree records how connected components appear and merge as the sublevel threshold of a function increases. The interleaving distance $d_I$ compares the complete height-dependent branching structures of two merge trees and is the natural metric for stability questions. A transport comparison instead equips the trees, or finite samples of them, with probability measures and averages discrepancies between kernel entries; this gives a convenient computational representation, used for merge-tree alignment by Curry et al.~\cite[Section~5.2]{curry2022}, for topology tracking by Li et al.~\cite{li2025} and for functional data by Pegoraro and Secchi~\cite{pegoraroSecchi2026}. Averaging, however, can suppress a geometrically significant discrepancy when it occurs on a set of small probability. Pegoraro and Secchi~\cite[Remark~7]{pegoraroSecchi2026} point out exactly this attenuation and predict that no domination of $d_I$ by a Gromov--Wasserstein distance should hold, in contrast with their comparison between the edit and interleaving distances. A quantitative theory must say which mass information controls the attenuation, how strongly, and whether it can be removed. We answer these questions with sharp constants for least-common-ancestor (LCA) height kernels.

\subsection{The setting in brief}
\label{subsec:p2-brief-setting}
The objects and functionals that appear in the main theorems are summarized here; complete definitions are given in Section~\ref{subsec:p2-definitions}.

Let $T$ and $G$ be finite merge trees, with height functions $h_T,h_G$. Each is a finite rooted geometric tree whose height increases strictly toward the root, extended above the root by an unbounded ray. The children of a finite vertex are its neighbors farther from the root. A leaf has no children, and a branching vertex has at least two; the critical vertices are the leaves and branching vertices. A finite rooted tree is reduced if it has no vertex with exactly one child, binary if every branching vertex has two children, and a rooted star if its finite edges join its root directly to its leaves.

For points in the same tree, write $x\preceq z$ when $z$ is an ancestor of $x$ along its rootward path, continued through the upper ray. Write $x\vee z$ for their least common ancestor and $x^{\uparrow s}$ for the unique ancestor of $x$ at height $h_T(x)+s$, for $s\ge0$, with the corresponding notation in $G$. For $\varepsilon\ge0$, an $\varepsilon$-interleaving is a pair of continuous ancestor-preserving maps $A:T\to G$ and $B:G\to T$ that increase every height by $\varepsilon$ and satisfy $B(A(x))=x^{\uparrow2\varepsilon}$ and $A(B(y))=y^{\uparrow2\varepsilon}$. The interleaving distance $d_I(T,G)$ is the infimum of such $\varepsilon$, with the convention $\inf\varnothing=+\infty$; for finite merge trees it is finite and attained (Sections~\ref{subsec:p2-definitions} and~\ref{sec:p2-exact-leaf-maps}).

Let $I\subseteq T$ and $J\subseteq G$ be finite samples containing every leaf, and let $p,r$ be probability vectors on them such that every leaf has positive mass; interior sample points may have zero mass. The LCA-height kernels are $U_{ik}=h_T(i\vee k)$ and $V_{j\ell}=h_G(j\vee\ell)$, including the diagonal entries $U_{ii}=h_T(i)$ and $V_{jj}=h_G(j)$. Put
\[
 \eta=\min\bigl(\{p_i:i\text{ a leaf of }T\}\cup\{r_j:j\text{ a leaf of }G\}\bigr)>0.
\]
Write $\Pi(p,r)$ for the nonnegative matrices with row sums $p$ and column sums $r$; its elements are couplings. The support is $\supp\pi=\{(i,j):\pi_{ij}>0\}$. A relation $R\subseteq I\times J$ covers every leaf if each leaf of $T$ occurs as a first coordinate and each leaf of $G$ occurs as a second coordinate. For a nonempty relation $R$, put
\[
 \rho(R)=\max_{(i,j),(k,\ell)\in R}|U_{ik}-V_{j\ell}|.
\]
For $\pi\in\Pi(p,r)$ and a finite-valued nondecreasing function $\varphi:[0,\infty)\to[0,\infty)$ with $\varphi(0)=0$, let $C_\varphi(\pi)=\sum_{i,j,k,\ell}\pi_{ij}\pi_{k\ell}\,\varphi(|U_{ik}-V_{j\ell}|)$, and let $\GW_q=\frac12\min_\pi C_{t\mapsto t^q}(\pi)^{1/q}$ for $0<q<\infty$. At the endpoint, $\GW_\infty=\frac12\min_{\pi\in\Pi(p,r)}\rho(\supp\pi)$. For $0<q<1$ the symbol $\GW_q$ only names this distortion functional. In a probability statement, $D=|U_{\mathsf I\mathsf K}-V_{\mathsf J\mathsf L}|$ is the discrepancy of two independent $\pi$-distributed pairs $(\mathsf I,\mathsf J)$ and $(\mathsf K,\mathsf L)$; their joint law is denoted by $\pi\otimes\pi$. The geometric definitions and existence of the displayed minima are established in Section~\ref{subsec:p2-definitions}.

\subsection{Main results}
\label{subsec:p2-main-results}

The first theorem is a comparison that holds for every coupling and every monotone loss.

\begin{introtheorem}[Sharp comparison for every monotone loss]
\label{thm:p2-A}
For every coupling $\pi$ and every finite-valued nondecreasing $\varphi\ge0$ with $\varphi(0)=0$,
\[
 \eta^2\varphi\bigl(d_I(T,G)\bigr)\le C_\varphi(\pi).
\]
More precisely, for each fixed loss $\varphi$, $\pi$ determines a relation $R\subseteq\supp\pi$ covering every leaf whose cophenetic distortion $\rho(R)$ satisfies $d_I(T,G)\le\rho(R)$ and $\eta^2\varphi(\rho(R))\le C_\varphi(\pi)$, together with explicit interleaving maps. Consequently
\begin{gather*}
 d_I(T,G)\le 2\eta^{-2/q}\GW_q(U,V)\quad(0<q<\infty),\\
 d_I(T,G)\le2\GW_\infty(U,V),
\end{gather*}
and, for $u\ge0$, a coupling with $\mathbb P_{\pi\otimes\pi}(D>u)<\eta^2$ certifies $d_I\le u$. For every $\eta\in(0,1]$ and $q>0$ there are pairs of trees attaining equality, so neither the factor $2$, nor the exponent $2/q$, nor the strict inequality in the certificate can be improved. In particular, the domination of $d_I$ by $\GW_q$ that Pegoraro and Secchi~\cite[Remark~7]{pegoraroSecchi2026} expect to fail in general holds as soon as every leaf carries mass at least $\eta$, with the optimal factor $2\eta^{-2/q}$.
\end{introtheorem}

Its proof, at the end of Section~\ref{sec:p2-ray-sharpness}, combines Proposition~\ref{thm:p2-monotone-loss}, Corollary~\ref{cor:p2-sharp-gw} and the tail bound~\eqref{eq:p2-open-tail} with the two extremal families of Propositions~\ref{prop:p2-leaf-distance}, \ref{prop:p2-sharp-loss} and~\ref{thm:p2-ray-sharpness}.

Pegoraro and Secchi~\cite[Remark~5]{pegoraroSecchi2026} bound the edit distance by the interleaving distance, and in Remark~7 they predict that the analogous domination of $d_I$ by Gromov--Wasserstein fails. Theorem~\ref{thm:p2-A} identifies the exact repair: the domination holds with the factor $2\eta^{-2/q}$, and for a given exponent the minimum leaf mass is the only feature of the trees and of the measures on which this factor depends. The forward stability theorem of Li et al.~\cite[Theorem~2 and Appendix~A]{li2025} goes in the opposite direction, bounding the transport distance by a perturbation of the functions on a common complex. Curry et al.~\cite[arXiv v5, Section~5.2, Algorithm~5.8]{curry2022} already use estimated couplings to produce leaf labels and then evaluate a labeled interleaving certificate, and Gasparovic et al.~\cite{gasparovic2025} relate interleavings to leaf-covering labels with cophenetic matrices. Theorem~\ref{thm:p2-A} supplements these labeling constructions with an explicit bound in terms of the product-coupling energy. The new ingredient here is a minimum-cost cover of all leaves chosen simultaneously, whose total profile budget yields the exact constant.

The second theorem determines the best constants in the two weighting schemes used in practice.

\begin{introtheorem}[Exact uniform and balanced constants]
\label{thm:p2-B}
Let $N\ge1$ be an integer and let $0<q<\infty$. Among pairs with at most $N$ labels per tree and uniform probabilities, the smallest constant $\Lambda$ with $d_I\le\Lambda\,\GW_q$ is $\Lambda_{\mathrm{unif}}(N,q)=2N^{2/q}$. Among pairs with at most $N$ labels per tree whose two probability vectors are independently balanced, that is $p_{\max}^2\le p_{\min}$ and $r_{\max}^2\le r_{\min}$, where $p_{\max}=\max_i p_i$, $p_{\min}=\min_i p_i$ and likewise for $r$, it is
\[
 \Lambda_{\mathrm{bal}}(N,q)=2t_N^{-4/q},\qquad t_N=\frac{2}{\sqrt{(N-1)^2+4}+N-1}.
\]
For $N\ge2$ and $\Lambda_*>2$, one has $\Lambda_{\mathrm{unif}}(N,q)\le \Lambda_*$ if and only if $q\ge2\log N/\log(\Lambda_*/2)$, and $\Lambda_{\mathrm{bal}}(N,q)\le \Lambda_*$ if and only if $q\ge4\log(1/t_N)/\log(\Lambda_*/2)$. Both constants are attained by stars with any number $N\ge3$ of critical vertices and by reduced binary trees with any odd number $N\ge3$ of critical vertices, with positive mass at every critical vertex. For the balanced class used by Li et al.~\cite[Section~V]{li2025} in the forward direction, $\Lambda_{\mathrm{bal}}$ is therefore the exact constant of the inverse direction.
\end{introtheorem}

Its proof, at the end of Section~\ref{subsec:p2-restricted-constants}, combines Proposition~\ref{thm:p2-balanced-exact}, Corollary~\ref{cor:p2-uniform-exact}, the threshold computations of Sections~\ref{subsec:p2-exponent-threshold}--\ref{subsec:p2-uniform-threshold} and the critical-vertex families of Section~\ref{sec:p2-critical-sharp}.

The balance condition $p_{\max}^2\le p_{\min}$ is equivalent to $p_up_v\le p_w$ for all labels $u,v,w$ (Section~\ref{sec:p2-balanced}), which is the condition used by Li et al.~\cite[Section~V, Theorem~2 and Appendix~A]{li2025} for their forward stability inequality; Theorem~\ref{thm:p2-B} gives the exact constant in the inverse direction for the same class. For the uniform weights of Pegoraro and Secchi~\cite[Remark~7]{pegoraroSecchi2026} it quantifies the attenuation they describe: the constant grows exactly like $N^{2/q}$, and, when $q=q_N$ may vary with $N\to\infty$, it stays bounded precisely when $q_N/\log N$ stays bounded away from zero.

The third theorem proves the prediction of Pegoraro and Secchi by ruling out every inverse modulus of continuity in this encoding.

\begin{introtheorem}[Non-domination on a fixed interval]
\label{thm:p2-C}
Fix $0<q<\infty$ and $0<\delta<1/2$. For every odd $N\ge5$ there are piecewise-linear functions $\widetilde f_N,\widetilde g_N:[0,1]\to[0,1]$, both onto $[0,1]$, defined on a common equispaced mesh whose $N$ vertices are exactly the critical vertices of their merge trees, with distinct critical values, such that for uniform vertex probabilities
\[
 d_I\bigl(T_{\widetilde f_N},T_{\widetilde g_N}\bigr)=\frac{\delta}{5},\qquad
 \GW_q\bigl(T_{\widetilde f_N},T_{\widetilde g_N}\bigr)=\frac{\delta}{10}N^{-2/q}\longrightarrow0.
\]
Consequently there is no function $\omega$ with $\omega(s)\to0$ as $s\downarrow0$ such that $d_I\le\omega(\GW_q)$ on this class. On one fixed three-vertex mesh, letting the leaf mass $\eta\downarrow0$ gives $d_I=\delta/3$ and $\GW_q=(\delta/6)\eta^{2/q}\to0$. At $q=\infty$ the same families satisfy $\GW_\infty=d_I/2$. This confirms the prediction of Pegoraro and Secchi~\cite[Remark~7]{pegoraroSecchi2026}, for every finite exponent and in the strong form of the absence of any inverse modulus.
\end{introtheorem}

Its proof, at the end of Section~\ref{subsec:p2-no-modulus}, combines Proposition~\ref{thm:p2-interval-realization} with the exact values of Section~\ref{subsec:p2-interval-weights} and the normalizations of Sections~\ref{subsec:p2-interval-nonmodulus} and~\ref{subsec:p2-no-modulus}.

Pegoraro and Secchi~\cite[Remark~7]{pegoraroSecchi2026} predict, for uniform probabilities on a common mesh, that mass attenuation prevents a domination of the interleaving distance by Gromov--Wasserstein. Theorem~\ref{thm:p2-C} confirms that prediction for the full absolute LCA-height network, for every finite exponent, and strengthens it from the failure of a linear bound to the failure of every inverse modulus, already for functions on one fixed interval with normalized ranges. It is a confirmation of their conjecture, not a refutation. Together with Theorem~\ref{thm:p2-A}, this identifies the optimal dependence on a lower leaf-mass bound in the present finite setting: controlling that bound gives the sharp inverse estimate, whereas allowing it to vanish permits a fixed interleaving separation with vanishing transport distortion. Individual leaf atoms are not a necessary condition in the measured-tree setting, where descendant mass profiles provide the replacement developed in~\cite{compIII}.

The fourth theorem turns the comparison into certificates for the plans that numerical solvers actually return. For its entropy statement, fix $q>0$, write $F_q(\pi)=C_{t\mapsto t^q}(\pi)$ and $F_q^*=\min_{\pi\in\Pi(p,r)}F_q(\pi)$, and use natural logarithms. For a probability vector $s$, put $H(s)=-\sum_{a:s_a>0}s_a\log s_a$. For the product probability table, $(p\otimes r)_{ij}=p_i r_j$. For a feasible coupling, put
\[
 \operatorname{KL}(\pi\Vert p\otimes r)
  =\sum_{(i,j):\pi_{ij}>0}\pi_{ij}\log\frac{\pi_{ij}}{p_i r_j}.
\]
Feasibility ensures $p_i r_j>0$ on this sum; zero entries contribute zero. Full definitions and the treatment of zero marginal entries are given in Section~\ref{sec:p2-entropic-bias}.

\begin{introtheorem}[Certificates for computed plans]
\label{thm:p2-D}
Let the trees, samples and kernels be as above, and let $q>0$.
\begin{enumerate}
\item For every nonnegative matrix $K$ on $I\times J$ whose actual row and column sums give every leaf a positive mass, with minimum $m_L$, one has $d_I\le\bigl(F_q(K)/m_L^2\bigr)^{1/q}$, where $F_q(K)=\sum K_{ij}K_{k\ell}|U_{ik}-V_{j\ell}|^q$ is the same power energy, evaluated at the unnormalized matrix $K$. No marginal constraint and no optimality is required. For rational heights and weights and a positive integer exponent $q$, an exact rational minimum-cost circulation returns a relation $R$ and explicit interleaving maps with rational parameter $\rho(R)\le\bigl(F_q(K)/m_L^2\bigr)^{1/q}$.
\item For $\lambda,\epsilon_{\mathrm{opt}}\ge0$, if a feasible coupling $\pi_\lambda$ minimizes the entropically regularized energy $F_q+\lambda\operatorname{KL}(\,\cdot\,\Vert p\otimes r)$ up to a global gap $\epsilon_{\mathrm{opt}}$, then $F_q^*\le F_q(\pi_\lambda)\le F_q^*+\lambda\min\{H(p),H(r)\}+\epsilon_{\mathrm{opt}}$, where $F_q^*$ is the unregularized optimum and $H$ is the Shannon entropy.
\end{enumerate}
\end{introtheorem}

Its proof, in Section~\ref{subsec:p2-energy-bias}, combines the certificate~\eqref{eq:p2-raw-power}, the exact implementation of Section~\ref{sec:p2-mincost-implementation} and Proposition~\ref{thm:p2-entropic-energy-bias}.

Li et al.~\cite{li2025} compute transport plans between merge trees with regularized solvers, and Curry et al.~\cite[arXiv v5, Algorithm~5.8]{curry2022} turn estimated couplings into labels. When a computed table has no certified global optimum or has residual marginal error, part~(1) still gives an interleaving bound with the sharp constant from its actual leaf masses. Part~(2) states the exact optimization hypothesis under which the regularized energy is close to the true one. A recent practical exact algorithm for the interleaving distance is due to Beurskens et al.~\cite{sea2026}; the certificates here are of a different nature, since they bound $d_I$ from a transport plan without computing $d_I$.

The same sampled height kernels also admit a structural optimization
result. Unlike the inverse comparison, it requires neither leaf coverage
nor a positive leaf-mass lower bound. For a scalar cost $c$, define
$\mathcal F_c(\pi)=\sum_{i,k,j,\ell}c(U_{ik},V_{j\ell})\pi_{ij}\pi_{k\ell}$.
The cost is Monge when
$c(a,b)+c(a',b')\le c(a,b')+c(a',b)$ for $a\le a'$ and $b\le b'$.
An extreme coupling is a feasible point that is not a nontrivial convex
combination of two different feasible points. A function is concave if
its value at a convex combination is at least the corresponding convex
combination of its values; strict concavity makes this inequality
strict for different endpoints and weights in $(0,1)$. A local minimum
is relative to the Euclidean topology on the feasible polytope.
For uniform marginals of common size $N$, a scaled permutation is
$\pi_{ij}=N^{-1}\mathbf1_{\{j=\sigma(i)\}}$ for a permutation $\sigma$; the indicator $\mathbf1_{\{E\}}$ is one when the condition $E$ holds and zero otherwise.
Additional linear-algebra notation is defined in Appendix~\ref{str:setting}.

\begin{introtheorem}[Concavity for Monge losses on LCA kernels]
\label{thm:p2-E}
For arbitrary finite lists of sampled tree points, including repeated
points, arbitrary probability vectors $p,r$, and every real-valued Monge
scalar cost $c$, the functional $\mathcal F_c$ is concave on the whole
affine space of real matrices with the prescribed row and column sums.
There is consequently an extreme optimal coupling, with at most
$n_++m_+-1$ positive entries, where $n_+$ and $m_+$ count the positive
marginal entries. For equal-size uniform marginals an optimal plan is
a scaled permutation. In particular these conclusions hold for
$|a-b|^q$, $1\le q<\infty$.
If the sampled points are geometrically distinct within each tree and
$1<q<\infty$, the power objective $F_q$ is strictly concave in every
nonzero fixed-marginal direction. Every global or local minimizer is
then extreme. Strictness does not assert uniqueness of the minimizing
vertex. At $q=\infty$, existence of an extreme optimal coupling follows
separately for arbitrary finite kernels by support containment.
\end{introtheorem}

Its proof, at the end of Appendix~\ref{str:strictness}, combines
Propositions~\ref{str:concavity}, \ref{str:extreme-optimum}
and~\ref{str:strict-concavity} with Corollary~\ref{str:local-minima};
every finite decomposition step is proved in full in
Appendix~\ref{str:appendix}.

Quadratic conditional concavity and its consequences
for graph matching are established tools~\cite[Theorem~1 and Corollary~1]{maron2018}.
Related quadratic GW/GM comparisons appear in
\cite[arXiv v3, Proposition~3.8]{memoli2024}, and the general extreme-point
and sparsity principles are reviewed in~\cite[Sections~3.1--3.5]{vayer2026}.
The structural contribution here is the verification of concavity for
the whole Monge cone on finite LCA-value grids. The proof combines
classical mixed differences~\cite[Theorem~2.2]{fiedler2002} with the
positive semidefinite sublevel partition matrices. Strictness for
every $q>1$ refines this certificate, using the known strict negative
type of tree metrics~\cite[Theorem~4.16]{doust2008}.

As an application, Appendix~\ref{str:exact-formulas} evaluates the
objective exactly on a common rooted tree when two height functions
$h,h'$ have no global order reversal on vertices of positive influence.
For a probability vector $p$ on the vertices, let $\kappa_p(v)$ be the
probability that two independent $p$-distributed vertices have LCA $v$.
If $(h(v)-h(w))(h'(v)-h'(w))\ge0$ whenever
$\kappa_p(v)\kappa_p(w)>0$, the identity plan attains the classical
scalar kernel-distribution lower bound, giving
\begin{gather*}
 \GW_q=\frac12\left(\sum_v\kappa_p(v)|h'(v)-h(v)|^q\right)^{1/q}
 \quad(1\le q<\infty),\\
 \GW_\infty=\frac12\max_{\kappa_p(v)>0}|h'(v)-h(v)|.
\end{gather*}
This is an explicit equality case of the lower-bound principle in
\cite[Lemma~6.1 and Proposition~6.2]{memoli2011}
and~\cite[Theorem~3.1]{chowdhury2019}.
Theorem~\ref{str:exact-identity}, Corollary~\ref{str:identity-unique},
and Proposition~\ref{str:one-sided-one} give the complete hypotheses,
uniqueness refinement, and the separate one-sided formula at $q=1$.
The geometric sharpness proofs in the main text remain independent
of these concavity and order assumptions.

Finally, Proposition~\ref{prop:p2-path-translation} shows why the comparison must use absolute LCA heights: if the kernels are replaced by intrinsic path distances, a vertical translation by $\vartheta>0$ gives $d_I=\vartheta$ while every path-kernel Gromov--Wasserstein functional vanishes. Thus, for unanchored path kernels, $d_I$ is bounded neither by a constant multiple of such a functional nor by any function of it that vanishes at zero.

\subsection{Method}
\label{subsec:p2-method}

The construction behind Theorem~\ref{thm:p2-A} selects a relation in the positive support of the coupling that covers every leaf. To each supported pair $(i,j)$ it assigns the profile cost $\mathfrak a_{ij}=\sum_{a,b}\pi_{ab}\varphi(|U_{ia}-V_{jb}|)$, whose $\pi$-average is $C_\varphi(\pi)$. A two-profile estimate, based on the ultrametric inequality of the LCA kernel and on division by leaf masses only, bounds the loss $\varphi(|U_{ik}-V_{j\ell}|)$ of every discrepancy between two distinct pairs by $\eta^{-1}(\mathfrak a_{ij}+\mathfrak a_{k\ell})$, and a separate diagonal estimate handles a pair compared with itself. The fractional choice $\min\{1,\pi_{ij}/\eta\}$ covers every leaf at cost at most $C_\varphi(\pi)/\eta$; total unimodularity of the bipartite incidence system, proved directly by determinants, turns it into an integral cover with the same budget. Two continuous maps are then defined from the selected relation by raising the images of leaves to exact heights, and both composition identities are verified at every point. No optimal coupling, permutation coupling or lower bound on individual coupling entries is used.

The sharpness statements are proved independently of the comparison. The interleaving distance of each extremal pair is computed from the finite leaf-map formula of~\cite[Lemma~4.1 and equation~(4.1)]{pinedaLeaf2026}, reproduced with a complete proof in Section~\ref{sec:p2-exact-leaf-maps}, and the transport minimum by a lower bound that holds for every coupling: the protected event that both independent draws select the perturbed leaf has probability exactly $\eta^2$.

The remaining theorems use four further arguments. For Theorem~\ref{thm:p2-B}, a balanced probability vector with $N$ coordinates has every coordinate at least $t_N^2$, by an elementary optimization with an explicit equality case, and this floor replaces $\eta$ in the comparison. For Theorem~\ref{thm:p2-C}, the extremal binary combs are realized by piecewise-linear functions on $[0,1]$ through an explicit identification of sublevel components with points of the comb, which preserves heights, ancestors and path distances. For Theorem~\ref{thm:p2-D}, the comparison is applied to an unnormalized table, whose total mass cancels, and the entropic bias is controlled by the ceiling $\operatorname{KL}(\pi\Vert p\otimes r)\le\min\{H(p),H(r)\}$. For Theorem~\ref{thm:p2-E}, every Monge cost on the finite grid of kernel values is written as an affine term minus a nonnegative combination of products of sublevel indicators; for LCA kernels the indicator matrix of every sublevel set is a sum of block matrices of ones, hence positive semidefinite, and the objective is concave.

Figure~\ref{fig:p2-dependencies} shows how the results depend on each other. Each of Theorems~\ref{thm:p2-A}--\ref{thm:p2-E} is proved by assembling the results in its row; the arrows between rows show where a result proved for one theorem is used for another.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000},
  res/.style={draw, rounded corners=2pt, align=center, text width=4.4cm, inner sep=3pt, minimum height=0.95cm},
  low/.style={draw, rounded corners=2pt, align=center, text width=3.4cm, inner sep=3pt, minimum height=0.95cm},
  main/.style={draw, very thick, rounded corners=2pt, align=center, text width=2.7cm, inner sep=3pt, minimum height=0.95cm, fill=black!7},
  dep/.style={-{Stealth[length=1.8mm]}, semithick},
]
\node[low]  (l3)   at (1.85, 0)      {Lemmas~\ref{lem:p2-pair-profiles}--\ref{lem:p2-relation-interleaving}\\ profiles; edge cover; maps from a relation};
\node[res]  (p31)  at (6.75, 0)      {Prop.~\ref{thm:p2-monotone-loss}, Cor.~\ref{cor:p2-sharp-gw}\\ comparison for every coupling};
\node[main] (thA)  at (12.55, -0.72) {\textbf{Theorem~\ref{thm:p2-A}}\\ sharp comparison};
\node[low]  (t41)  at (1.85, -1.45)  {Theorem~\ref{thm:p2-exact-leaf-maps}\\ finite leaf-map formula};
\node[res]  (p5)   at (6.75, -1.45)  {Props.~\ref{prop:p2-leaf-distance}, \ref{prop:p2-sharp-loss}, \ref{thm:p2-ray-sharpness}\\ two-leaf family; rays};
\node[low]  (l71)  at (1.85, -2.95)  {Lemma~\ref{lem:p2-mass-floor}\\ coordinate mass floor};
\node[res]  (p72)  at (6.75, -2.95)  {Prop.~\ref{thm:p2-balanced-exact}, Cor.~\ref{cor:p2-uniform-exact}\\ balanced and uniform constants};
\node[main] (thB)  at (12.55, -3.6)  {\textbf{Theorem~\ref{thm:p2-B}}\\ exact constants};
\node[res]  (p10)  at (6.75, -4.25)  {Props.~\ref{prop:p2-protected-critical-di}, \ref{prop:p2-critical-sharp-loss}\\ protected young leaf};
\node[main] (thC)  at (12.55, -4.9)  {\textbf{Theorem~\ref{thm:p2-C}}\\ non-domination};
\node[res]  (p103) at (6.75, -5.55)  {Prop.~\ref{thm:p2-interval-realization}\\ realization on $[0,1]$};
\node[low]  (l11)  at (1.85, -7.0)   {Lemmas~\ref{lem:p2-kl-nonnegative}--\ref{lem:p2-entropic-existence}\\ entropy bounds; minimizers};
\node[res]  (p114) at (6.75, -7.0)   {Sections~\ref{sec:p2-raw-certificate}, \ref{sec:p2-mincost-implementation}, Prop.~\ref{thm:p2-entropic-energy-bias}\\ certificates for tables; entropic bias};
\node[main] (thD)  at (12.55, -7.0)  {\textbf{Theorem~\ref{thm:p2-D}}\\ computed plans};
\node[low]  (lB)   at (1.85, -8.75)   {Lemmas~\ref{str:sublevel-psd}, \ref{str:convex-difference}, \ref{str:forest}, \ref{str:uniform-vertices}, \ref{str:strict-tree}\\ sublevels; Monge costs; extreme plans};
\node[res]  (pB)   at (6.75, -8.75)   {Props.~\ref{str:concavity}, \ref{str:extreme-optimum}, \ref{str:strict-concavity}, Cor.~\ref{str:local-minima}\\ concavity; extreme optimizers};
\node[main] (thE)  at (12.55, -8.75)  {\textbf{Theorem~\ref{thm:p2-E}}\\ concave transport};
\draw[dep] (l3) -- (p31);
\draw[dep] (p31.east) -- (thA.west);
\draw[dep] (t41) -- (p5);
\draw[dep] (p5.east) -- (thA.west);
\draw[dep] (l71) -- (p72);
\draw[dep] (p72.east) -- (thB.west);
\draw[dep] (p10.east) -- (thB.west);
\draw[dep] (p10.east) -- (thC.west);
\draw[dep] (p103.east) -- (thC.west);
\draw[dep] (l11) -- (p114);
\draw[dep] (p114) -- (thD);
\draw[dep] (lB) -- (pB);
\draw[dep] (pB) -- (thE);
\draw[dep] ([yshift=-2.5mm]t41.east) -- ++(0.5,0) |- (p10.west);
\draw[dep] ([yshift=-2.5mm]p31.east) -- ++(0.45,0) |- ([yshift=2.5mm]p72.east);
\draw[dep] ([yshift=2.5mm]p31.east) -- ++(0.95,0) |- ([yshift=2.5mm]p114.east);
\end{tikzpicture}
\caption{Dependence between the results. An arrow points from a group of results to a group or a theorem whose proof uses it. Lemmas~\ref{lem:p2-common-height} and~\ref{lem:p2-exact-shift-lipschitz}, on ancestors at a common height and on exact height shifts, are used in almost every geometric proof and are not drawn.}
\label{fig:p2-dependencies}
\end{figure}

\subsection{Relation to existing constructions}
\label{subsec:p2-relation}

The forward stability theorem of Pegoraro and Secchi~\cite[Assumption~A1 and Theorem~1]{pegoraroSecchi2026} allows tame continuous functions on general path-connected spaces; their interval assumption is used for the later approximation and statistical results. The inverse comparison here complements that theorem and does not imply its total-variation or consistency statements. Combinatorial and algorithmic formulations of merge-tree interleaving have been studied in several settings~\cite{agarwal2018,pegoraro2025,beurskens2026}, and LCA-matrix control through leaf-covering labels is an established ingredient~\cite{gasparovic2025}. The network Gromov--Wasserstein convention of Curry et al.~\cite{curry2022} omits the exterior factor $1/2$ retained here. Li et al.~\cite[Section~V, Theorem~2 and Appendix~A]{li2025} prove a stability inequality for LCA measure networks on the vertex set of a common simplicial complex with a common probability vector; the arbitrary-marginal inverse comparison here is proved separately, and full Gromov--Wasserstein is distinguished throughout from the partial and fused objectives used there.

The ultrametric Gromov--Wasserstein construction of M\'emoli et al.~\cite{ugw2023} uses a modified scalar discrepancy that vanishes on equality and otherwise equals the larger argument; its comparison results concern that discrepancy, whereas the power bounds here use ordinary absolute differences. Assignment losses controlling defects of interleaving diagrams have been studied for mapper graphs by Chambers et al.~\cite{mapper2025}; those losses differ from the product-coupling losses considered here. Lower bounds of Gromov--Wasserstein distances by distributions of kernel values go back to M\'emoli~\cite{memoli2011} and Chowdhury and M\'emoli~\cite{chowdhury2019}. The finite leaf-map formula of Section~\ref{sec:p2-exact-leaf-maps} is the formula previously stated and proved in~\cite[Lemma~4.1 and equation~(4.1)]{pinedaLeaf2026}. It is reproduced here with a complete proof because the sharpness arguments and the exact finite checks use it. Its role here is as a supporting tool, rather than a new formula or a first exact interleaving algorithm; practical exact algorithms are developed in Beurskens et al.~\cite{sea2026}. The new finite comparison is the sharp energy budget for a leaf-covering relation selected from an arbitrary transport plan. The corresponding minimax characterization of $d_I$ by approximate monotone maps is the subject of the companion manuscript~\cite{compI}, the extension to measured real trees with non-atomic measures is~\cite{compIII}, and partial/fused comparisons are developed in~\cite{compV}. The structural results for LCA transport are included here in Appendices~\ref{str:setting}--\ref{str:exact-formulas}. Their all-Monge concavity statement verifies a class of kernels and costs within established conditional-definiteness and extreme-point methods~\cite{maron2018,memoli2024,vayer2026}; the common-order formula is an equality case of the scalar lower bound~\cite{memoli2011,chowdhury2019}. Every geometric and structural lemma used here is proved in full.

\subsection{Organization}
\label{subsec:p2-organization}

Section~\ref{subsec:p2-definitions} fixes the definitions. Section~\ref{sec:p2-sharp-comparison} proves the comparison for general monotone losses, and Section~\ref{sec:p2-exact-leaf-maps} the exact finite formula for $d_I$. Sections~\ref{sec:p2-sharp-two-leaf} and~\ref{sec:p2-ray-sharpness} prove sharpness, Section~\ref{sec:p2-balanced} the exact uniform and balanced constants, and Sections~\ref{sec:p2-raw-certificate} and~\ref{sec:p2-mincost-implementation} the certificates for arbitrary plans and their exact implementation. Section~\ref{sec:p2-critical-sharp} realizes the extremal families with positive mass on every critical vertex and on the fixed interval $[0,1]$. Section~\ref{sec:p2-entropic-bias} bounds the entropic energy bias, Section~\ref{sec:p2-path-translation} proves the obstruction for path kernels, Section~\ref{sec:p2-computation} reports the computational verification, including the exact structural examples, Section~\ref{sec:p2-code} describes the code archive and how to rerun it, and Section~\ref{sec:p2-discussion} draws the conclusions and lists further questions. Appendices~\ref{str:setting}--\ref{str:exact-formulas} give the structural setting, the all-Monge concavity theorem and its strict refinement, and the complete scalar-lower-bound equality arguments.

\section{Merge trees, samples and couplings}
\label{subsec:p2-definitions}

We fix the geometric trees, the interleaving distance, the sampled LCA-height kernels and the transport functionals. All later statements retain these geometric and transport conventions, and every elementary fact about them that is used later is proved here. The structural appendices relax the sampling assumptions as stated there.

A finite rooted tree is a finite connected graph with no cycles and a
distinguished vertex called its root. The parent of a nonroot vertex
is its next vertex on the path toward the root; the children of a
vertex are its adjacent vertices farther from the root. The root
has no parent. Its geometric realization replaces
each edge by an interval. A finite merge tree is the geometric realization
of a nonempty finite rooted tree, together with a single unbounded upward ray attached at its
root. Its height is a real-valued continuous function that increases
strictly along each rootward edge and parametrizes the added ray by
height. Each finite edge is identified with the interval between its
endpoint heights. Vertices with one child may be suppressed without
changing this geometric object; sampled interior points are still
allowed. Let $T$ and $G$ be two such trees, with heights $h_T$ and $h_G$.
Heights increase strictly along every nonconstant ancestral segment.
We write $x\preceq x'$ when $x'$ lies on the rootward path from $x$,
continued along the attached ray; in this case $x'$ is an ancestor of $x$. A leaf is a minimal point
for this order. Write $L(T)$ and $L(G)$ for the finite nonempty sets
of leaves of the two trees.
The point $x\vee x'$ is their least common ancestor: the first point
where their two rootward paths meet. It exists because both paths
eventually lie on the same added ray. The unique ancestor of $x$ at
height $h_T(x)+s$ is denoted by $x^{\uparrow s}$, for $s\geq0$; in particular
$x^{\uparrow 0}=x$. Existence follows from continuity and the unbounded height
range of the ancestral ray, and uniqueness follows from strict height
increase. The same conventions apply in $G$. Every point has a
descendant leaf: below a finite-tree point one can follow child edges
until the finite graph has no further child, and a point of the added
ray has all leaves below it.
Give each edge segment the length equal to its increase in height.
The intrinsic path distance is the length of the unique simple path
between its endpoints, namely
\[
 d_T(x,z)=2h_T(x\vee z)-h_T(x)-h_T(z).
\]
Indeed, the unique path from $x$ to $z$ goes upward from $x$ to $x\vee z$
and then downward to $z$. The two lengths are
$h_T(x\vee z)-h_T(x)$ and $h_T(x\vee z)-h_T(z)$, whose sum is the displayed
expression. This is indeed a metric. Its value is nonnegative, it
is symmetric, and it vanishes for $x=z$. If $x\ne z$, at least one
of the two ancestral segments to $x\vee z$ is nonconstant, so
strict height increase makes at least one summand positive. To prove
the triangle inequality, the union of the paths from $x$ to $y$ and
from $y$ to $z$ is connected and contains $x,z$. It contains the
unique path from $x$ to $z$: removing any interior point of that
path separates $x$ from $z$, so a connected set containing both
cannot omit that point. Thus the $x$-to-$z$ path has length at most
the sum of the lengths of the other two paths, proving
$d_T(x,z)\le d_T(x,y)+d_T(y,z)$.

The metric gives the geometric topology. In the interior of an edge
or of the added ray, sufficiently small metric balls are precisely
height intervals. At a vertex, a ball of radius smaller than every
incident finite edge length consists of initial intervals of that
radius along its incident edges, together with the corresponding
interval on the added ray if present. These are exactly the local
star neighborhoods of the geometric realization. Hence metric
continuity and geometric continuity agree.

The following elementary facts about ancestors are used in almost
every construction of interleaving maps below. None of them requires
distinct heights at incomparable points.

\begin{lemma}[Ancestors at a common height]
\label{lem:p2-common-height}
Let $x,z$ be points of a finite merge tree $T$, and write
$\anc_T(x,t)=x^{\uparrow(t-h_T(x))}$ for the ancestor of $x$ at a height
$t\ge h_T(x)$.
\begin{enumerate}
\item If $w,w'$ are ancestors of $x$, then $w\preceq w'$ if and only if
      $h_T(w)\le h_T(w')$. In particular, two ancestors of $x$ with
      the same height are equal.
\item If $x,z\preceq w$, then $x\vee z\preceq w$.
\item If $t\ge h_T(x\vee z)$, then
      $\anc_T(x,t)=\anc_T(z,t)=\anc_T(x\vee z,t)$.
\item If $w$ is an ancestor of $x$ and $t\ge h_T(w)$, then
      $\anc_T(x,t)=\anc_T(w,t)$; in particular $w\preceq\anc_T(x,t)$.
\end{enumerate}
The same statements hold in $G$.
\end{lemma}

\begin{proof}
(1) The ancestors of $x$ form its rootward path followed by the
attached ray, and the height increases strictly along it. Of two of its
points, the one of smaller height is met first when the path is
followed upward, and is therefore a descendant of the other; equal
heights force equal points.

(2) The common ancestors of $x$ and $z$ are the points of the common
part of their two rootward paths, which begins at $x\vee z$. Every
point of that common part is an ancestor of its first point
$x\vee z$.

(3) The point $\anc_T(x\vee z,t)$ is an ancestor of $x\vee z$, hence of
both $x$ and $z$, and has height $t$. By part~(1) it is the unique
ancestor of $x$, and also of $z$, at that height.

(4) The point $\anc_T(w,t)$ is an ancestor of $w$, hence of $x$, and has
height $t$; by part~(1) it equals $\anc_T(x,t)$.
\end{proof}

Part~(3) is mostly used in the following form: two points whose least
common ancestor has height at most $t$ have the same ancestor at height
$t$; their branches have merged by height $t$.

A map $F$ between two merge trees is ancestor preserving if $x\preceq x'$ implies
$F(x)\preceq F(x')$. For $\varepsilon\ge0$, an
$\varepsilon$-interleaving consists of continuous ancestor-preserving
maps $A:T\to G$ and $B:G\to T$ satisfying the following identities.
Here composition is read from right to left: $BA=B\circ A$.
\begin{gather*}
 h_G(Ax)=h_T(x)+\varepsilon,\qquad
 h_T(By)=h_G(y)+\varepsilon,\\
 BA(x)=x^{\uparrow 2\varepsilon},\qquad AB(y)=y^{\uparrow 2\varepsilon}.
\end{gather*}
The interleaving distance $d_I(T,G)$ is the infimum of nonnegative
parameters permitting such maps; the infimum of an empty set is
understood as $+\infty$ at this stage of the definition. Finiteness and attainment are justified below; the initial definition
does not assume either fact.

Let $I\subseteq T$ and $J\subseteq G$ be finite sets of sampled geometric
points containing every leaf of their respective trees.  Sampling additional
points is allowed.  Put
\[
 U_{ik}=h_T(i\vee k),\qquad V_{j\ell}=h_G(j\vee\ell).
\]
These matrices are called the LCA-height kernels, or cophenetic
matrices. In particular $U_{ii}=h_T(i)$ and $V_{jj}=h_G(j)$; these diagonal entries need
not vanish.  Let $p=(p_i)_{i\in I}$ and $r=(r_j)_{j\in J}$ be probability
vectors: their entries are nonnegative and satisfy
$\sum_{i\in I}p_i=\sum_{j\in J}r_j=1$.
Every leaf has positive probability; non-leaf points may have probability
zero.  Define
\[
 \eta=
 \min\bigl(\{p_i:i\text{ is a leaf of }T\}
       \cup\{r_j:j\text{ is a leaf of }G\}\bigr)>0.
\]
Repeated labels at the same geometric point can first be aggregated.  In
that convention, the probability of a leaf means its total probability.

A \emph{coupling} of $p$ and $r$ is a nonnegative matrix with row
sums $p$ and column sums $r$. The set of all such matrices is
\[
 \Pi(p,r)=\left\{\pi\in[0,\infty)^{I\times J}:
 \sum_j\pi_{ij}=p_i\ (i\in I),\quad
 \sum_i\pi_{ij}=r_j\ (j\in J)\right\}.
\]
It is nonempty because $\pi_{ij}=p_i r_j$ has the required marginals.
It is closed, being defined by finitely many closed linear equalities
and inequalities. Every entry lies in $[0,1]$, since all entries are
nonnegative and their sum is one. It is therefore compact in its
finite-dimensional Euclidean space. The positive support of a coupling
is $\supp\pi=\{(i,j):\pi_{ij}>0\}$. When forming a bipartite graph,
$I$ and $J$ always mean disjoint source and target copies, even when
the original labels use the same names.

A relation $R\subseteq I\times J$ covers all leaves when each
$i\in L(T)$ occurs in at least one pair $(i,j)\in R$ and each
$j\in L(G)$ occurs in at least one pair $(i,j)\in R$. Such a relation
is nonempty. For any nonempty relation define its cophenetic distortion by
\[
 \rho(R)=\max_{(i,j),(k,\ell)\in R}|U_{ik}-V_{j\ell}|.
\]
Repeated pairs are included in this maximum, so it also controls every
height difference $|h_T(i)-h_G(j)|$ for $(i,j)\in R$.

The distance
is finite for the trees considered here independently of any
attainment argument: the full finite relation $I\times J$ of the
samples just defined covers every leaf and has finite distortion,
so Lemma~\ref{lem:p2-relation-interleaving} constructs a finite
interleaving directly from it. That lemma uses only geometric
definitions, not Proposition~\ref{thm:p2-monotone-loss} or the finite minimization
formula. Section~\ref{sec:p2-exact-leaf-maps} subsequently proves
attainment, as well as a second direct finiteness proof.

For a coupling $\pi\in\Pi(p,r)$ and a finite-valued, nonnegative,
nondecreasing function $\varphi:[0,\infty)\to[0,\infty)$ with
$\varphi(0)=0$, set
\[
 C_\varphi(\pi)
 =\sum_{i,k\in I}\sum_{j,\ell\in J}
   \pi_{ij}\pi_{k\ell}\,
   \varphi\bigl(|U_{ik}-V_{j\ell}|\bigr).
\]
There is no continuity or convexity assumption on $\varphi$. All sums
with omitted index bounds range over the finite source and target
index sets indicated by their subscripts. For fixed kernels and loss,
$C_\varphi$ is a polynomial in the coupling entries: each coefficient
$\varphi(|U_{ik}-V_{j\ell}|)$ is a fixed finite real number. Thus it
is continuous on the compact nonempty set $\Pi(p,r)$ and attains
its minimum, even when $\varphi$ itself is discontinuous.

For $0<q<\infty$, define the distortion functional with the normalization
used throughout by
\[
 \operatorname{GW}_q(U,V)
 =\frac12\min_{\pi\in\Pi(p,r)}
       C_{t\mapsto t^q}(\pi)^{1/q}.
\]
For $q\geq1$ this is the usual network Gromov--Wasserstein normalization.
For $0<q<1$ the displayed quantity is only being named as a distortion
functional; no metric assertion is made about it.  At the endpoint define
\[
 \operatorname{GW}_\infty(U,V)
 =\frac12\inf_{\pi\in\Pi(p,r)}\rho(\supp\pi).
\]
The finite-$q$ minimum exists by the preceding compactness argument and
continuity of the positive $q$th root. The endpoint infimum is attained
as well: each support maximum is one of finitely many numbers
$|U_{ik}-V_{j\ell}|$, so the nonempty set of attainable maxima has
a least element, realized by a coupling by its definition. The probability
vectors are suppressed in the notation $\GW_q(U,V)$ but remain part of
the data. We also write $\GW_q(T,G)$ for the same quantity when the
samples and probabilities attached to the two trees have been specified;
this notation does not define a distance depending on the unmeasured
geometric trees alone.

When the two sample sets are identified by a bijection and share the
same probabilities, the \emph{identity coupling} assigns mass $p_i$
to the pair formed by a source point $i$ and its identified target
point, and assigns zero to all other pairs. Its two marginals are
the prescribed probability vectors.

\subsection{Notation and proof dependencies at a glance}
For reference, the notation fixed above is collected in a table, followed by the logical dependencies among the proofs; Figure~\ref{fig:p2-dependencies} displays them for all five main theorems.

The following table collects only notation already defined above. Local
symbols introduced later are defined in their own sections; restricting
$U,V$ to leaf lists in Section~\ref{sec:p2-exact-leaf-maps} does not
change the full sample sets used in Proposition~\ref{thm:p2-monotone-loss}.

\begin{center}
\small
\begin{tabular}{@{}p{.26\linewidth}p{.67\linewidth}@{}}
\toprule
Notation & Meaning \\
\midrule
$T,G$; $h_T,h_G$ & Finite geometric merge trees with upward rays;
  their height functions. \\
$L(T),L(G)$ & Geometric leaf sets. \\
$x\preceq z$, $x\vee z$ & Ancestor order and least common ancestor. \\
$x^{\uparrow s}$; $\anc_T(x,t)$ & Ancestor of $x$ at height $h_T(x)+s$, for $s\ge0$; ancestor at height $t$. \\
$I,J$; $p,r$ & Finite sample sets and their probability vectors. \\
$U,V$ & LCA-height kernels on those samples, including the diagonals. \\
$\Pi(p,r)$; $\supp\pi$ & Set of feasible couplings and positive support of a coupling. \\
$\eta$ & Minimum total geometric leaf probability across both trees. \\
$\varphi$; $C_\varphi$ & Nondecreasing scalar loss and its product-coupling energy. \\
$R$; $\rho(R)$ & A nonempty relation and its maximum LCA discrepancy. \\
$d_I$; $\GW_q$ & Geometric interleaving distance and sampled network
  distortion, with exterior factor $1/2$ for the latter. \\
\bottomrule
\end{tabular}
\end{center}

The proof of Proposition~\ref{thm:p2-monotone-loss} has three independent
inputs: Lemma~\ref{lem:p2-pair-profiles} controls discrepancies by profile
costs, Lemma~\ref{lem:p2-edge-cover} supplies a relation with a bounded
sum of those costs, and Lemma~\ref{lem:p2-relation-interleaving} constructs
two interleaving maps from the relation. None of those lemmas invokes
the main comparison or a transport optimizer. The exact finite leaf-map
formula in Theorem~\ref{thm:p2-exact-leaf-maps} is proved directly from
the interleaving definition and is used for geometric lower bounds and
attainment. The sharpness examples compute the transport minimum by a
separate lower bound for every coupling, not by assuming the inequality
whose constant they test.

\section{Sharp comparison for general nondecreasing losses}
\label{sec:p2-sharp-comparison}

The comparison is obtained by choosing a leaf-covering relation in the
positive support of a coupling. An integral edge cover in a bipartite
graph selects the forward and backward leaf coverage simultaneously.
The resulting total profile budget yields a comparison for every
nondecreasing scalar loss, without a convexity assumption.

\subsection{Main statement}

We use the geometric, sampling, and loss conventions introduced in
Section~\ref{subsec:p2-definitions}. In particular, all leaf masses are
positive and $\eta$ is their minimum across the two trees.

\begin{proposition}[Sharp comparison for a nondecreasing loss]
\label{thm:p2-monotone-loss}
For every coupling $\pi\in\Pi(p,r)$,
\begin{equation}
 \eta^2\varphi\bigl(d_I(T,G)\bigr)\leq C_\varphi(\pi).
 \label{eq:p2-general-loss}
\end{equation}
More precisely, from $\pi$ one can construct a relation
$R\subseteq\operatorname{supp}\pi$ covering every source leaf and every
target leaf such that, with
\[
 \rho(R)=\max_{(i,j),(k,\ell)\in R}|U_{ik}-V_{j\ell}|,
\]
one has
\begin{equation}
 d_I(T,G)\leq\rho(R),\qquad
 \eta^2\varphi\bigl(\rho(R)\bigr)\leq C_\varphi(\pi).
 \label{eq:p2-constructive-loss}
\end{equation}
The relation may depend on the loss function.
\end{proposition}

\begin{corollary}[Exact universal prefactor]
\label{cor:p2-sharp-gw}
For every $0<q<\infty$,
\begin{equation}
 d_I(T,G)\leq2\eta^{-2/q}\operatorname{GW}_q(U,V).
 \label{eq:p2-sharp-gw}
\end{equation}
Also
\begin{equation}
 d_I(T,G)\leq2\operatorname{GW}_\infty(U,V).
 \label{eq:p2-sharp-gwinfty}
\end{equation}
For each exponent in these statements, the numerical prefactor $2$ cannot
be decreased.  Thus the sharp universal prefactor for the finite-$q$ comparison is $2$.
\end{corollary}

\begin{lemma}[Exact height shifts are continuous]
\label{lem:p2-exact-shift-lipschitz}
Let $F:T\to G$ preserve ancestors and suppose that, for a fixed real
number $s$, one has $h_G(Fx)=h_T(x)+s$ at every $x\in T$. Then
$F$ is $1$-Lipschitz for the intrinsic path metrics and hence continuous.
No initial continuity assumption on $F$ is needed.
\end{lemma}

\begin{proof}
For $x,z\in T$, let $m=x\vee z$. Since $x,z\preceq m$, both $F(x)$
and $F(z)$ lie below $F(m)$. Their least common ancestor therefore has
height at most $h_G(F(m))$. Consequently
\begin{align*}
 d_G(Fx,Fz)
 &=2h_G(Fx\vee Fz)-h_G(Fx)-h_G(Fz)\\
 &\le 2h_G(Fm)-h_G(Fx)-h_G(Fz)\\
 &=2(h_T(m)+s)-(h_T(x)+s)-(h_T(z)+s)\\
 &=2h_T(m)-h_T(x)-h_T(z)=d_T(x,z).
\end{align*}
For any prescribed positive output tolerance, an input distance smaller
than that tolerance therefore gives an output distance smaller than it.
This is continuity in the path-metric topology, which is the geometric
topology of each finite tree and its attached ray.
\end{proof}

\subsection{Two elementary geometric observations}

We will repeatedly use two properties of the LCA kernels.  First,
\begin{equation}
 U_{ii}\leq U_{ia},\qquad
 U_{ik}\leq\max\{U_{ia},U_{ka}\}.
 \label{eq:p2-lca-identities}
\end{equation}
The first inequality holds because $i\vee a$ is an ancestor of $i$, and
heights increase along ancestral paths. For the second inequality, the
ancestors $i\vee a$ and $k\vee a$ both lie on the ancestral ray above $a$,
so they are comparable by Lemma~\ref{lem:p2-common-height}(1). The higher
one is an ancestor of $i\vee a\succeq i$ and of $k\vee a\succeq k$, hence a
common ancestor of $i$ and $k$, and its height is the maximum on the right.
By Lemma~\ref{lem:p2-common-height}(2), $i\vee k$ lies below this common
ancestor, so its height $U_{ik}$ cannot be larger. The analogous
statements hold for $V$.

Second, if $b$ is a leaf below $j$, then
\begin{equation}
 V_{jb}=h_G(j),\qquad V_{\ell b}\leq V_{\ell j}
 \quad\text{for every }\ell\in J.
 \label{eq:p2-descendant-column}
\end{equation}
Indeed, $b\preceq j$ gives $j\vee b=j$, which is the first identity.
For the second, $j\vee\ell$ is an ancestor of $j$, hence of $b$, and of
$\ell$; it is therefore a common ancestor of $b$ and $\ell$, so
$b\vee\ell\preceq j\vee\ell$ by Lemma~\ref{lem:p2-common-height}(2), and
taking heights gives $V_{\ell b}\le V_{\ell j}$.  Every point of the finite tree or its upward
ray has a descendant leaf.  Thus the leaf in this observation always exists,
including when $j$ is an internal sampled point.

\subsection{A two-profile estimate with no extra numerical factor}
Each pair $(i,j)$ is assigned the average loss of comparing it with a $\pi$-random pair. The next lemma shows that the loss of any single comparison between two pairs is controlled by these two averages, after division by the leaf-mass floor only.

Fix a coupling $\pi$.  For every pair $(i,j)\in I\times J$, whether or not
$\pi_{ij}$ is positive, define its loss profile by
\[
 \mathfrak a_{ij}=\sum_{a\in I}\sum_{b\in J}
              \pi_{ab}\,
              \varphi\bigl(|U_{ia}-V_{jb}|\bigr).
\]
The definition gives the identity
\begin{equation}
 \sum_{i,j}\pi_{ij}\mathfrak a_{ij}=C_\varphi(\pi).
 \label{eq:p2-profile-average}
\end{equation}

\begin{lemma}[Pair and diagonal profile estimates]
\label{lem:p2-pair-profiles}
For any two pairs $(i,j),(k,\ell)\in I\times J$,
\begin{equation}
 \eta\,\varphi\bigl(|U_{ik}-V_{j\ell}|\bigr)
       \leq \mathfrak a_{ij}+\mathfrak a_{k\ell}.
 \label{eq:p2-two-profile}
\end{equation}
For one pair there is the stronger diagonal estimate
\begin{equation}
 \eta\,\varphi\bigl(|h_T(i)-h_G(j)|\bigr)\leq \mathfrak a_{ij}.
 \label{eq:p2-one-profile}
\end{equation}
\end{lemma}

\begin{proof}
Both estimates are obtained by keeping, in the sums that define the profiles, only the terms of one column or of one row of $\pi$ indexed by a leaf.

\emph{Case $U_{ik}\ge V_{j\ell}$ of \eqref{eq:p2-two-profile}.} Choose a leaf $b_0\preceq j$ of $G$. By \eqref{eq:p2-descendant-column},
\[
 V_{jb_0}=h_G(j)\le h_G(j\vee\ell)=V_{j\ell},\qquad V_{\ell b_0}\leq V_{\ell j}=V_{j\ell}.
\]
Let $a\in I$. By \eqref{eq:p2-lca-identities}, $U_{ik}\le\max\{U_{ia},U_{ka}\}$, so at least one of the two hypotheses in
\[
 U_{ia}\ge U_{ik}\ \Longrightarrow\ U_{ia}-V_{jb_0}\ge U_{ik}-V_{j\ell}\ge0,
 \qquad
 U_{ka}\ge U_{ik}\ \Longrightarrow\ U_{ka}-V_{\ell b_0}\ge U_{ik}-V_{j\ell}\ge0
\]
holds. Since $\varphi$ is nondecreasing and nonnegative,
\[
 \varphi(|U_{ia}-V_{jb_0}|)
 +\varphi(|U_{ka}-V_{\ell b_0}|)\geq\varphi(U_{ik}-V_{j\ell})
 \qquad\text{for every }a\in I.
\]
All summands of the two profiles are nonnegative. Keeping those with $b=b_0$ and using the column marginal of $\pi$ gives
\begin{align*}
 \mathfrak a_{ij}+\mathfrak a_{k\ell}
 &\ge\sum_{a\in I}\pi_{ab_0}\Bigl[\varphi(|U_{ia}-V_{jb_0}|)+\varphi(|U_{ka}-V_{\ell b_0}|)\Bigr]\\
 &\ge\Bigl(\sum_{a\in I}\pi_{ab_0}\Bigr)\varphi(U_{ik}-V_{j\ell})
  =r_{b_0}\,\varphi(U_{ik}-V_{j\ell})
  \ge\eta\,\varphi\bigl(|U_{ik}-V_{j\ell}|\bigr),
\end{align*}
because $b_0$ is a leaf and therefore $r_{b_0}\ge\eta$.

\emph{Case $V_{j\ell}\ge U_{ik}$ of \eqref{eq:p2-two-profile}.} Choose a leaf $a_0\preceq i$ of $T$. The source analogue of \eqref{eq:p2-descendant-column} gives
\[
 U_{ia_0}=h_T(i)\le h_T(i\vee k)=U_{ik},\qquad U_{ka_0}\le U_{ki}=U_{ik}.
\]
Let $b\in J$. The analogue of \eqref{eq:p2-lca-identities} for $V$ gives $V_{j\ell}\le\max\{V_{jb},V_{\ell b}\}$, so at least one of the two hypotheses in
\[
 V_{jb}\ge V_{j\ell}\ \Longrightarrow\ V_{jb}-U_{ia_0}\ge V_{j\ell}-U_{ik}\ge0,
 \qquad
 V_{\ell b}\ge V_{j\ell}\ \Longrightarrow\ V_{\ell b}-U_{ka_0}\ge V_{j\ell}-U_{ik}\ge0
\]
holds, and therefore
\[
 \varphi(|U_{ia_0}-V_{jb}|)
 +\varphi(|U_{ka_0}-V_{\ell b}|)\geq\varphi(V_{j\ell}-U_{ik})
 \qquad\text{for every }b\in J.
\]
Keeping the summands with $a=a_0$ and using the row marginal of $\pi$,
\begin{align*}
 \mathfrak a_{ij}+\mathfrak a_{k\ell}
 &\ge\sum_{b\in J}\pi_{a_0b}\Bigl[\varphi(|U_{ia_0}-V_{jb}|)+\varphi(|U_{ka_0}-V_{\ell b}|)\Bigr]\\
 &\ge p_{a_0}\,\varphi(V_{j\ell}-U_{ik})
  \ge\eta\,\varphi\bigl(|U_{ik}-V_{j\ell}|\bigr),
\end{align*}
because $a_0$ is a leaf. This proves \eqref{eq:p2-two-profile}.

\emph{The diagonal estimate \eqref{eq:p2-one-profile}.} Suppose first that $h_T(i)\geq h_G(j)$, and choose a leaf $b_0\preceq j$ of $G$. For every $a\in I$, \eqref{eq:p2-lca-identities} and \eqref{eq:p2-descendant-column} give
\[
 U_{ia}\geq U_{ii}=h_T(i),\qquad V_{jb_0}=h_G(j),
 \qquad\text{hence}\qquad U_{ia}-V_{jb_0}\ge h_T(i)-h_G(j)\ge0 .
\]
Keeping only the summands with $b=b_0$ in $\mathfrak a_{ij}$,
\[
 \mathfrak a_{ij}\geq\sum_{a\in I}\pi_{ab_0}\varphi(|U_{ia}-V_{jb_0}|)
   \ge r_{b_0}\,\varphi(h_T(i)-h_G(j))
   \geq\eta\,\varphi\bigl(|h_T(i)-h_G(j)|\bigr).
\]
Suppose now that $h_G(j)\geq h_T(i)$, and choose a leaf $a_0\preceq i$ of $T$. For every $b\in J$,
\[
 V_{jb}\geq V_{jj}=h_G(j),\qquad U_{ia_0}=h_T(i),
 \qquad\text{hence}\qquad V_{jb}-U_{ia_0}\ge h_G(j)-h_T(i)\ge0 ,
\]
and keeping only the summands with $a=a_0$,
\[
 \mathfrak a_{ij}\geq\sum_{b\in J}\pi_{a_0b}\varphi(|U_{ia_0}-V_{jb}|)
   \ge p_{a_0}\,\varphi(h_G(j)-h_T(i))
   \geq\eta\,\varphi\bigl(|h_T(i)-h_G(j)|\bigr).
\]
This proves \eqref{eq:p2-one-profile}.
\end{proof}

\subsection{The integral edge-cover step, proved by determinants}

The next lemma is stated independently of merge trees. In its application,
the required vertices will be the leaves, and the edge costs will be the
profiles $\mathfrak a_{ij}$. Integrality of bipartite covering systems is classical;
see, for example, Schrijver~\cite[Chapter~19]{schrijver2003}. We give the
determinant and extreme-point arguments in full, including the variant in
which only a prescribed subset of vertices requires coverage.

\begin{lemma}[A weighted partial edge cover]
\label{lem:p2-edge-cover}
Let $\mathcal E\subseteq I\times J$ be a finite bipartite graph.  Some vertices in
$I\cup J$ are designated as required.  Let $\pi_e\geq0$ be weights on its
edges, and suppose that the sum of weights incident to each required
vertex is at least $\eta>0$.  Give each edge a nonnegative cost $a_e$.
There is an edge set $R\subseteq \mathcal E$ incident to every required vertex such
that
\begin{equation}
 \sum_{e\in R}a_e\leq\frac1\eta\sum_{e\in \mathcal E}\pi_e a_e.
 \label{eq:p2-edge-cover-bound}
\end{equation}
\end{lemma}

\begin{proof}
Throughout the proof, vectors of $\mathbb R^{\mathcal E}$ are written in bold, $\mathbf x=(x_e)_{e\in \mathcal E}$; the dot denotes the Euclidean scalar product, $\mathbf a=(a_e)_{e\in \mathcal E}$ is the cost vector, so that $\mathbf a\cdot\mathbf x=\sum_ea_ex_e$, and $\mathbf0$, $\mathbf1$ are the all-zeros and all-ones vectors of the appropriate dimension. Vector inequalities are interpreted coordinate by coordinate.

\emph{Step 1: a polytope that contains a fractional cover.} Let $W$ be the incidence matrix whose rows are the required vertices and whose columns are the edges in $\mathcal E$, source and target vertices being regarded as disjoint: the entry of $W$ at a required vertex and an edge is $1$ when the vertex is an endpoint of the edge, and $0$ otherwise. A column has at most two nonzero entries, and when it has two, one belongs to each side of the bipartition. Put
\[
 P=\{\mathbf x\in\mathbb R^{\mathcal E}:W\mathbf x\geq\mathbf1,\quad\mathbf0\leq\mathbf x\leq\mathbf1\}.
\]
This set is closed and lies in $[0,1]^{\mathcal E}$, so it is compact. It contains the vector $\mathbf x^0$ with coordinates
\[
 x_e^0=\min\{1,\pi_e/\eta\}\qquad(e\in \mathcal E).
\]
Indeed, fix a required vertex and let $\mathcal E'\subseteq \mathcal E$ be the set of edges incident to it; the corresponding coordinate of $W\mathbf x^0$ is $\sum_{e\in \mathcal E'}x^0_e$. If some $e'\in \mathcal E'$ has $\pi_{e'}/\eta\ge1$, then $\sum_{e\in \mathcal E'}x^0_e\ge x^0_{e'}=1$. Otherwise no value is capped on $\mathcal E'$, and the hypothesis on the incident weights gives
\[
 \sum_{e\in \mathcal E'}x^0_e=\frac1\eta\sum_{e\in \mathcal E'}\pi_e\ge1 .
\]
Since all costs are nonnegative and $x^0_e\le\pi_e/\eta$,
\begin{equation}
 \mathbf a\cdot\mathbf x^0=\sum_ea_ex_e^0\leq\frac1\eta\sum_e\pi_ea_e.
 \label{eq:p2-fractional-cover}
\end{equation}
If $\mathcal E$ is empty, the incident-weight hypothesis permits no required vertex, and $R=\varnothing$ proves the assertion. Assume therefore that $|\mathcal E|>0$.

\emph{Step 2: every square submatrix of the constraint matrix has determinant $0$, $1$ or $-1$.} Multiply each row of $W$ that corresponds to a vertex in $J$ by $-1$, and call the result $\widetilde{W}$. Each column of $\widetilde{W}$ has at most one entry $+1$, at most one entry $-1$, and zeros elsewhere. Let $W'$ be a square submatrix of $\widetilde{W}$; we show by induction on its size that $\det W'\in\{0,1,-1\}$, the case of size one being clear. If some column of $W'$ is zero, then $\det W'=0$. If some column has exactly one nonzero entry, expansion along that column gives $\det W'=\pm\det W''$ for a smaller square submatrix $W''$ of $\widetilde{W}$, the determinant of the empty matrix being $1$. In the remaining case every column of $W'$ contains exactly one entry $+1$ and one entry $-1$; the sum of the rows of $W'$ is then zero, and $\det W'=0$. Changing the signs of rows changes a determinant at most by its sign, so the same property holds for the square submatrices of $W$ and of $-W$. Now write the system of inequalities that defines $P$ as
\[
 \widehat{W}\,\mathbf x\le\mathbf g^0,\qquad
 \widehat{W}=\begin{pmatrix}-W\\ I_{\mathcal E}\\-I_{\mathcal E}\end{pmatrix},\qquad
 \mathbf g^0=\begin{pmatrix}-\mathbf1\\ \mathbf1\\ \mathbf0\end{pmatrix},
\]
where $I_{\mathcal E}$ is the identity matrix with one row and one column for each edge. Consider a square submatrix of $\widehat{W}$ that uses a row coming from $I_{\mathcal E}$ or from $-I_{\mathcal E}$. Within the selected columns this row has at most one nonzero entry, equal to $\pm1$. If it has none, the determinant is $0$; otherwise expansion along this row gives, up to sign, the determinant of a smaller square submatrix of $\widehat{W}$. Repeating the reduction until no such row is left produces a square submatrix of $-W$. Hence every square submatrix of $\widehat{W}$ has determinant in $\{0,1,-1\}$.

\emph{Step 3: a minimizer with $|\mathcal E|$ linearly independent active rows.} For $\mathbf x\in P$ put
\[
 \mathbf s(\mathbf x)=\mathbf g^0-\widehat{W}\,\mathbf x\ge\mathbf0 ,
\]
the vector of slacks. A row of $\widehat{W}$ is \emph{active} at $\mathbf x$ when the corresponding coordinate of $\mathbf s(\mathbf x)$ is $0$. Compactness of $P$ and continuity give at least one minimizer of $\mathbf a\cdot\mathbf x$ on $P$. Among all minimizers choose $\mathbf x^*$ for which the rank of the set of active rows is largest; this is possible because the rank takes values in $\{0,\ldots,|\mathcal E|\}$. Suppose that this rank is less than $|\mathcal E|$. Then there is a nonzero vector $\mathbf v$ orthogonal to every row active at $\mathbf x^*$; that is, the coordinates of $\widehat{W}\,\mathbf v$ at these rows vanish. Since $\widehat{W}$ contains the block $I_{\mathcal E}$, its rows have rank $|\mathcal E|$; hence some row is not active at $\mathbf x^*$, and $\widehat{W}\,\mathbf v\ne\mathbf0$. Write $\|\cdot\|_\infty$ for the largest absolute value of a coordinate, and put
\[
 \varsigma_0=\frac{\min\{\text{positive coordinates of }\mathbf s(\mathbf x^*)\}}{\|\widehat{W}\,\mathbf v\|_\infty}>0 .
\]
For every real $\varsigma$,
\[
 \mathbf s(\mathbf x^*+\varsigma\mathbf v)=\mathbf s(\mathbf x^*)-\varsigma\,\widehat{W}\,\mathbf v .
\]
At a row active at $\mathbf x^*$ both terms on the right vanish; at any other row the first term is at least $\varsigma_0\|\widehat{W}\,\mathbf v\|_\infty$ and the second is at most $|\varsigma|\,\|\widehat{W}\,\mathbf v\|_\infty$ in absolute value. Hence $\mathbf x^*+\varsigma\mathbf v$ and $\mathbf x^*-\varsigma\mathbf v$ belong to $P$ for $0\le \varsigma\le \varsigma_0$, and the minimality of $\mathbf x^*$ gives
\[
 \mathbf a\cdot\mathbf x^*\le\mathbf a\cdot(\mathbf x^*\pm \varsigma_0\mathbf v)=\mathbf a\cdot\mathbf x^*\pm \varsigma_0\,\mathbf a\cdot\mathbf v,
 \qquad\text{that is,}\qquad\mathbf a\cdot\mathbf v=0 .
\]
The set of $\varsigma\ge0$ with $\mathbf x^*+\varsigma\mathbf v\in P$ is a closed interval, because $P$ is closed and convex; it contains $[0,\varsigma_0]$, and it is bounded because $P\subseteq[0,1]^{\mathcal E}$ and $\mathbf v\ne\mathbf0$. Let $\varsigma_*\ge \varsigma_0$ be its largest element and put $\mathbf x'=\mathbf x^*+\varsigma_*\mathbf v$. Then
\[
 \mathbf a\cdot\mathbf x'=\mathbf a\cdot\mathbf x^*+\varsigma_*\,\mathbf a\cdot\mathbf v=\mathbf a\cdot\mathbf x^*,
 \qquad
 \mathbf s(\mathbf x')=\mathbf s(\mathbf x^*)-\varsigma_*\,\widehat{W}\,\mathbf v ,
\]
so $\mathbf x'$ is a minimizer at which every row active at $\mathbf x^*$ is still active. Moreover some row that is not active at $\mathbf x^*$ is active at $\mathbf x'$: otherwise the coordinates of $\mathbf s(\mathbf x')$ at all such rows would be positive, the estimate above, applied at $\mathbf x'$ instead of $\mathbf x^*$, would give $\mathbf x'+\varsigma\mathbf v\in P$ for small $\varsigma>0$, and $\varsigma_*$ would not be the largest element. At this row the coordinate of $\mathbf s$ has changed from a positive value to $0$, so the corresponding coordinate of $\widehat{W}\,\mathbf v$ is not zero. The row is therefore not orthogonal to $\mathbf v$ and does not lie in the span of the rows active at $\mathbf x^*$, and the rank of the active rows at $\mathbf x'$ is strictly larger than at $\mathbf x^*$. This contradicts the choice of $\mathbf x^*$. Hence $\mathbf x^*$ has $|\mathcal E|$ linearly independent active rows.

\emph{Step 4: this minimizer is integral.} Select $|\mathcal E|$ linearly independent rows active at $\mathbf x^*$. They form a square submatrix $W^*$ of $\widehat{W}$, and the corresponding entries of $\mathbf g^0$ form a vector $\mathbf g^*$ with entries in $\{-1,0,1\}$; since the selected rows are active,
\[
 W^*\mathbf x^*=\mathbf g^*,\qquad\det W^*=\pm1,
\]
the determinant being nonzero by independence and hence $\pm1$ by Step~2. By Cramer's rule, $x^*_e$ equals $\pm1$ times the determinant of the integer matrix obtained from $W^*$ by replacing the column of $e$ by $\mathbf g^*$. Every coordinate of $\mathbf x^*$ is therefore an integer, and the bounds $0\le x^*_e\le1$ force $x^*_e\in\{0,1\}$.

\emph{Step 5: conclusion.} Put $R=\{e\in \mathcal E:x_e^*=1\}$. The inequalities $W\mathbf x^*\geq\mathbf1$ say exactly that every required vertex is an endpoint of an edge of $R$. By the minimality of $\mathbf x^*$ and \eqref{eq:p2-fractional-cover},
\[
 \sum_{e\in R}a_e
  =\mathbf a\cdot\mathbf x^*
  \leq\mathbf a\cdot\mathbf x^0
  \leq\frac1\eta\sum_e\pi_ea_e,
\]
which is \eqref{eq:p2-edge-cover-bound}. Edges of $R$ with no required endpoint may be removed without increasing the cost or destroying the coverage.
\end{proof}

\subsection{From a leaf-covering relation to explicit interleaving maps}

We include the construction so that the comparison does not depend on an
unstated implication about correspondences.  A relation is required to
cover leaves only, not every sampled internal point. The two maps built
from a relation $R$ are denoted by $A_R:T\to G$ and $B_R:G\to T$.

\begin{lemma}[Cophenetically controlled leaf coverage]
\label{lem:p2-relation-interleaving}
Let $\rho\ge0$. Suppose $R\subseteq I\times J$ covers every leaf of
$T$ and every leaf of $G$, and
\[
 |U_{ik}-V_{j\ell}|\leq\rho
 \quad\text{for all }(i,j),(k,\ell)\in R.
\]
Then there is a $\rho$-interleaving between $T$ and $G$, and hence
$d_I(T,G)\leq\rho$.
\end{lemma}

\begin{proof}
The hypothesis is used in three forms. For all $(i,j),(k,\ell)\in R$,
\begin{equation}
 V_{j\ell}\le U_{ik}+\rho,\qquad U_{ik}\le V_{j\ell}+\rho,\qquad|h_T(i)-h_G(j)|\le\rho ,
 \label{eq:p2-relation-three-forms}
\end{equation}
the last being the case $(k,\ell)=(i,j)$, because $U_{ii}=h_T(i)$ and $V_{jj}=h_G(j)$. Every point of a finite merge tree, including a point of its upward ray, has a descendant leaf, reached by descending from the point along edges until a leaf is met.

\emph{Step 1: the forward map.} For $x\in T$ choose a leaf $i\preceq x$ of $T$ and a pair $(i,j)\in R$, which exists by leaf coverage, and put
\[
 A_R(x)=\anc_G\bigl(j,\,h_T(x)+\rho\bigr).
\]
This point exists because $h_G(j)\le h_T(i)+\rho\le h_T(x)+\rho$ by \eqref{eq:p2-relation-three-forms}. It does not depend on the choices. Indeed, let $k\preceq x$ be another leaf and $(k,\ell)\in R$. Then $x$ is a common ancestor of $i$ and $k$, so $i\vee k\preceq x$ by Lemma~\ref{lem:p2-common-height}(2), and
\[
 V_{j\ell}\le U_{ik}+\rho=h_T(i\vee k)+\rho\le h_T(x)+\rho .
\]
By Lemma~\ref{lem:p2-common-height}(3) the ancestors of $j$ and of $\ell$ at the height $h_T(x)+\rho\ge h_G(j\vee\ell)$ coincide.

\emph{Step 2: the backward map.} For $y\in G$ choose a leaf $\ell\preceq y$ of $G$ and a pair $(k,\ell)\in R$, and put
\[
 B_R(y)=\anc_T\bigl(k,\,h_G(y)+\rho\bigr),
\]
which exists because $h_T(k)\le h_G(\ell)+\rho\le h_G(y)+\rho$. If $j\preceq y$ is another leaf and $(i,j)\in R$, then $j\vee\ell\preceq y$ and
\[
 U_{ik}\le V_{j\ell}+\rho=h_G(j\vee\ell)+\rho\le h_G(y)+\rho ,
\]
so the ancestors of $i$ and of $k$ at the height $h_G(y)+\rho$ coincide.

\emph{Step 3: heights, ancestor preservation and continuity.} By construction,
\[
 h_G\bigl(A_R(x)\bigr)=h_T(x)+\rho,\qquad h_T\bigl(B_R(y)\bigr)=h_G(y)+\rho .
\]
If $x\preceq x'$ in $T$, a leaf $i\preceq x$ and a pair $(i,j)\in R$ can be used for both points, because $i\preceq x\preceq x'$. Then $A_R(x)$ and $A_R(x')$ are the ancestors of $j$ at the heights $h_T(x)+\rho\le h_T(x')+\rho$, so $A_R(x)\preceq A_R(x')$ by Lemma~\ref{lem:p2-common-height}(1). The same argument shows that $B_R$ preserves ancestors. By Lemma~\ref{lem:p2-exact-shift-lipschitz}, applied with the exact shift $\rho$, both maps are $1$-Lipschitz and hence continuous.

\emph{Step 4: the identity $B_R(A_R(x))=x^{\uparrow2\rho}$.} Let $x\in T$, and let $i\preceq x$ and $(i,j)\in R$ be the choices that define $A_R(x)$. Choose a leaf $\ell\preceq j$ of $G$ and a pair $(k,\ell)\in R$. Since $\ell\preceq j\preceq A_R(x)$, this pair can be used to evaluate $B_R$ at $A_R(x)$:
\[
 B_R\bigl(A_R(x)\bigr)=\anc_T\bigl(k,\,h_G(A_R(x))+\rho\bigr)=\anc_T\bigl(k,\,h_T(x)+2\rho\bigr).
\]
Moreover $j\vee\ell=j$, so $V_{j\ell}=h_G(j)$, and \eqref{eq:p2-relation-three-forms} gives
\[
 U_{ik}\leq V_{j\ell}+\rho
       =h_G(j)+\rho
       \leq h_T(i)+2\rho
       \leq h_T(x)+2\rho.
\]
Hence, by Lemma~\ref{lem:p2-common-height}(3) and Lemma~\ref{lem:p2-common-height}(4),
\[
 \anc_T\bigl(k,\,h_T(x)+2\rho\bigr)=\anc_T\bigl(i,\,h_T(x)+2\rho\bigr)=\anc_T\bigl(x,\,h_T(x)+2\rho\bigr)=x^{\uparrow2\rho}.
\]

\emph{Step 5: the identity $A_R(B_R(y))=y^{\uparrow2\rho}$.} Let $y\in G$, and let $\ell\preceq y$ and $(k,\ell)\in R$ be the choices that define $B_R(y)$. Choose a leaf $i\preceq k$ of $T$ and a pair $(i,j)\in R$. Since $i\preceq k\preceq B_R(y)$, this pair can be used to evaluate $A_R$ at $B_R(y)$:
\[
 A_R\bigl(B_R(y)\bigr)=\anc_G\bigl(j,\,h_T(B_R(y))+\rho\bigr)=\anc_G\bigl(j,\,h_G(y)+2\rho\bigr).
\]
Now $i\vee k=k$, so $U_{ik}=h_T(k)$, and
\[
 V_{j\ell}\le U_{ik}+\rho=h_T(k)+\rho
 \le h_G(\ell)+2\rho\le h_G(y)+2\rho.
\]
As in Step~4,
\[
 \anc_G\bigl(j,\,h_G(y)+2\rho\bigr)=\anc_G\bigl(\ell,\,h_G(y)+2\rho\bigr)=\anc_G\bigl(y,\,h_G(y)+2\rho\bigr)=y^{\uparrow2\rho}.
\]
Thus $(A_R,B_R)$ is a $\rho$-interleaving, and $d_I(T,G)\le\rho$. No step divides by $\rho$ or uses $\rho>0$, so the case $\rho=0$ is included.
\end{proof}

\subsection{Proof of the sharp comparison}
The three ingredients are now combined: the integral cover gives a relation with a bounded total profile, the profile estimates bound its distortion, and the relation lemma produces the interleaving.

\begin{proof}[Proof of Proposition~\ref{thm:p2-monotone-loss}]
\emph{Step 1: a leaf-covering relation with a bounded total profile.}
Apply Lemma~\ref{lem:p2-edge-cover} to the bipartite graph
$\mathcal E=\operatorname{supp}\pi$, with the leaves of $T$ and $G$ as its required
vertices, edge weights $\pi_e=\pi_{ij}$ and costs $a_e=\mathfrak a_{ij}$ for $e=(i,j)$.
The total weight incident to a required source vertex $i$, respectively to a required target vertex $j$, is
\[
 \sum_{j'\in J}\pi_{ij'}=p_i\ge\eta,\qquad\sum_{i'\in I}\pi_{i'j}=r_j\ge\eta .
\]
The lemma supplies a leaf-covering relation $R\subseteq\operatorname{supp}\pi$
such that, by \eqref{eq:p2-edge-cover-bound} and \eqref{eq:p2-profile-average},
\begin{equation}
 \sum_{(i,j)\in R}\mathfrak a_{ij}
 \le\frac1\eta\sum_{(i,j)\in\operatorname{supp}\pi}\pi_{ij}\mathfrak a_{ij}
 =\frac{C_\varphi(\pi)}\eta .
 \label{eq:p2-cover-profile-cost}
\end{equation}

\emph{Step 2: the distortion of the relation.}
Let $(i,j),(k,\ell)\in R$. If the two pairs are distinct, their profiles are two different summands of the nonnegative
sum in \eqref{eq:p2-cover-profile-cost}, and \eqref{eq:p2-two-profile} gives
\[
 \eta\,\varphi(|U_{ik}-V_{j\ell}|)
 \leq \mathfrak a_{ij}+\mathfrak a_{k\ell}
 \leq\sum_{(i',j')\in R}\mathfrak a_{i'j'}
 \leq\frac{C_\varphi(\pi)}\eta .
\]
If the two pairs coincide, the same profile must not be counted twice;
the discrepancy is $|U_{ii}-V_{jj}|=|h_T(i)-h_G(j)|$, and \eqref{eq:p2-one-profile} gives
\[
 \eta\,\varphi(|U_{ii}-V_{jj}|)
 \leq \mathfrak a_{ij}\leq\frac{C_\varphi(\pi)}\eta .
\]
Thus $\eta^2\varphi(|U_{ik}-V_{j\ell}|)\le C_\varphi(\pi)$ for every element of $R\times R$. The finite nonempty set $R\times R$ contains a pair of pairs attaining
$\rho(R)$, so
\[
 \eta^2\varphi\bigl(\rho(R)\bigr)\leq C_\varphi(\pi).
\]

\emph{Step 3: conclusion.}
Lemma~\ref{lem:p2-relation-interleaving}, applied with $\rho=\rho(R)$, gives $d_I(T,G)\leq\rho(R)$; this is \eqref{eq:p2-constructive-loss}.
Since $\varphi$ is nondecreasing,
\[
 \eta^2\varphi\bigl(d_I(T,G)\bigr)\le\eta^2\varphi\bigl(\rho(R)\bigr)\le C_\varphi(\pi),
\]
which is \eqref{eq:p2-general-loss}.
The argument includes $C_\varphi(\pi)=0$ and requires no separate limiting
argument in that case.
\end{proof}

\begin{proof}[Comparison part of Corollary~\ref{cor:p2-sharp-gw}]
\emph{Finite exponents.} Let $0<q<\infty$ and $\pi\in\Pi(p,r)$. With $\varphi(t)=t^q$, \eqref{eq:p2-general-loss} reads
\[
 \eta^2\,d_I(T,G)^q\le C_{t\mapsto t^q}(\pi).
\]
Both sides are nonnegative and $t\mapsto t^{1/q}$ is increasing on $[0,\infty)$, so
\[
 d_I(T,G)\le\eta^{-2/q}\,C_{t\mapsto t^q}(\pi)^{1/q}\qquad\text{for every }\pi\in\Pi(p,r).
\]
Minimizing over $\pi$ and inserting the exterior factor $\frac12$ of the definition of $\GW_q$,
\[
 d_I(T,G)\le\eta^{-2/q}\min_{\pi\in\Pi(p,r)}C_{t\mapsto t^q}(\pi)^{1/q}=2\eta^{-2/q}\GW_q(U,V),
\]
which is \eqref{eq:p2-sharp-gw}. The minimum exists:
the coupling polytope is compact and the objective is a polynomial in its
entries followed by a continuous positive power.  Neither this existence
argument nor the comparison uses convexity of $t^q$.

\emph{The endpoint $q=\infty$.} Fix a coupling $\pi$ and take its positive support as the
relation, $R=\supp\pi$. Every leaf $i$ of $T$ has $\sum_j\pi_{ij}=p_i\ge\eta>0$, so some $\pi_{ij}$ is positive and $i$ is covered; the same holds for the leaves of $G$. By the definition of the cophenetic distortion,
\[
 |U_{ik}-V_{j\ell}|\le\rho(\supp\pi)\qquad\text{for all }(i,j),(k,\ell)\in\supp\pi ,
\]
so Lemma~\ref{lem:p2-relation-interleaving} applies with $\rho=\rho(\supp\pi)$ and gives
\begin{gather*}
 d_I(T,G)\le\rho(\supp\pi)\quad\text{for every }\pi\in\Pi(p,r),\\
 \text{hence}\qquad
 d_I(T,G)\le\min_{\pi\in\Pi(p,r)}\rho(\supp\pi)=2\GW_\infty(U,V).
\end{gather*}
This is \eqref{eq:p2-sharp-gwinfty}; no exchange of a limit and a minimum is needed.
The minimum is attained: there are finitely many scalar discrepancies
$|U_{ik}-V_{j\ell}|$, and $\rho(\supp\pi)$ is one
of those values for every coupling. The coupling set is nonempty, so the set of attained values
is a nonempty finite set, and its least element is attained
by a coupling.
\end{proof}

The sharpness part of Corollary~\ref{cor:p2-sharp-gw} is proved
independently in Section~\ref{sec:p2-sharp-two-leaf}, including exact
minimization over all couplings. Section~\ref{sec:p2-critical-sharp} gives
versions with positive mass on every critical vertex.

\subsection{Threshold and probability consequences}
Indicator losses turn the comparison into statements about the probability of large discrepancies under the product law of a coupling.

Let $(\mathsf I,\mathsf J)$ and $(\mathsf K,\mathsf L)$ be
independent random pairs, each with distribution $\pi$ on $I\times J$.
Thus $\mathsf I,\mathsf K$ take values in the sample set $I$, whereas
$\mathsf J,\mathsf L$ take values in $J$; the upright random symbols
are distinct from the sample-set notation. Define the random discrepancy
$D=|U_{\mathsf I\mathsf K}-V_{\mathsf J\mathsf L}|$. Independence
means that the probability of
$((\mathsf I,\mathsf J),(\mathsf K,\mathsf L))=((i,j),(k,\ell))$
is $\pi_{ij}\pi_{k\ell}$; this product law is denoted by
$\pi\otimes\pi$. The indicator $\mathbf1_{\{t>u\}}$ is $1$ if
$t>u$ and $0$ otherwise. Choosing this loss for $u\geq0$ gives
$C_\varphi(\pi)=\mathbb P_{\pi\otimes\pi}(D>u)$ and
$\varphi(d_I)=1$ whenever $d_I>u$. Substituting into
\eqref{eq:p2-general-loss} proves
\begin{equation}
 d_I(T,G)>u\quad\Longrightarrow\quad
 \mathbb P_{\pi\otimes\pi}(D>u)\geq\eta^2.
 \label{eq:p2-open-tail}
\end{equation}
Taking the contrapositive, $\mathbb P(D>u)<\eta^2$ certifies
$d_I(T,G)\leq u$.
The strict inequality in this certificate matters: equality is attained
by the two-leaf example whenever $0\leq u<\delta$.
For $u>0$, the alternative loss
$\varphi(t)=\mathbf1_{\{t\geq u\}}$ is also admissible and gives
\begin{equation}
 d_I(T,G)\geq u\quad\Longrightarrow\quad
 \mathbb P_{\pi\otimes\pi}(D\geq u)\geq\eta^2.
 \label{eq:p2-closed-tail}
\end{equation}
In particular, if $d_I(T,G)>0$, every coupling assigns at least $\eta^2$
product probability to discrepancies at least as large as $d_I(T,G)$.
The argument treats the discontinuous losses directly; it does not infer
these statements from a moment inequality or a limiting interchange.

\subsection{Scope and relation to earlier ingredients}

Proposition~\ref{thm:p2-monotone-loss} permits different cardinalities, different marginals,
irrational probabilities, repeated critical heights, arbitrary real
heights, and zero masses at internal sampled points.  It needs every leaf
to be represented with positive total mass.  No minimum positive coupling
entry is assumed.  In particular, small entries of an extreme coupling
are harmless.  The proof works with any coupling and does not use the
concavity or permutation structure of an optimal Gromov--Wasserstein plan.

The integrality of bipartite incidence constraints~\cite[Chapters~13 and~19]{schrijver2003}
and the conversion of cophenetic control into merge-tree interleavings
\cite{gasparovic2025,curry2022} are established mathematical principles.  The new contribution is their
combination with the two-profile estimate, producing the exact constant,
the arbitrary-marginal leaf-mass comparison, and the stronger monotone-loss
and threshold statements.  The complete proofs given here identify the exact hypotheses used at each step.

\paragraph{Why the positive leaf-mass hypothesis cannot be dropped.}
In the two-leaf family of Section~\ref{sec:p2-sharp-two-leaf}, assign
mass one to the older leaf $a$ and zero to $b$ in both trees. Then the
only coupling has $\pi_{aa'}=1$. Its only compared kernel entries are
$U_{aa}=V_{a'a'}=0$, so every admissible loss has cost zero. The underlying
geometric distance is still $\delta>0$ by
Proposition~\ref{prop:p2-leaf-distance}. The same failure occurs if $b$
is omitted from the samples. Thus the positive-mass leaf-coverage
hypothesis cannot simply be removed.

\paragraph{Aggregation of repeated geometric labels.}
Suppose several source labels represent one point $x$, with total mass
$\bar p_x$, and several target labels represent one point $y$, with total
mass $\bar r_y$. Aggregate a coupling by
$\widehat\pi_{xy}=\sum_{i\mapsto x,\ j\mapsto y}\pi_{ij}$.
Its row sums are $\bar p_x$ and its column sums are $\bar r_y$, by summing the
original marginal equalities. All kernel values depend only on the
geometric points, so regrouping the finite fourfold sum shows that
$C_\varphi(\widehat\pi)=C_\varphi(\pi)$.
Conversely, given an aggregated coupling, define for $\bar p_x\bar r_y>0$
\[
 \pi_{ij}=\widehat\pi_{xy}\frac{p_i}{\bar p_x}\frac{r_j}{\bar r_y}
 \quad(i\mapsto x,\ j\mapsto y),
\]
and set it to zero in zero-mass rows or columns. For a source label $i$
over $x$ with $\bar p_x>0$, summing first over labels above each $y$ and then
over $y$ gives
$\sum_j\pi_{ij}=(p_i/\bar p_x)\sum_y\widehat\pi_{xy}=p_i$.
For a target label $j$ over $y$, the reverse sum gives
$\sum_i\pi_{ij}=(r_j/\bar r_y)\sum_x\widehat\pi_{xy}=r_j$.
Zero-mass marginal equations hold by the definition. This lifts the
aggregated coupling with the same cost. Both feasible cost sets, and
therefore their optimal values, agree. The support-maximum objective
is preserved as well. An aggregated entry is positive exactly when
at least one entry in its block is positive. Hence every discrepancy
between two positive aggregated blocks occurs between two positive
original entries, and conversely every original supported discrepancy
is the discrepancy of its two aggregated blocks. The two finite sets
of possible supported discrepancies are therefore identical. This
also proves equality of the endpoint $\GW_\infty$ values. The leaf
mass in Proposition~\ref{thm:p2-monotone-loss} is the aggregated geometric mass.

\section{An exact finite formula for the interleaving distance}
\label{sec:p2-exact-leaf-maps}
The sharpness arguments need the exact value of $d_I$ for explicit pairs of trees. For finite trees this value is a minimum over pairs of maps between the two leaf sets, as proved below.

The formula in Theorem~\ref{thm:p2-exact-leaf-maps} is
\cite[Lemma~4.1 and equation~(4.1)]{pinedaLeaf2026}, written here with the
diagonal height constraints displayed separately. The complete proof is
included because the later sharpness calculations use both its necessity
and its explicit map construction.

In Theorem~\ref{thm:p2-exact-leaf-maps} and its proof, $n$ and $m$ count leaves, rather than all sampled
points. The matrices below are the restrictions of the LCA height
kernels to these leaf lists. Additional internal samples do not affect
the geometric interleaving distance or the finite formula.

Let $T$ and $G$ be finite merge trees, each extended by its unbounded ancestral
ray. Heights increase strictly along every nontrivial ancestral segment.
Write $x\preceq z$ when $z$ is an ancestor of $x$, and write $x\vee z$ for
their least common ancestor. Every point of a finite merge tree has at least
one leaf below it. Every point has a unique ancestor at each greater height.

Enumerate the geometric leaves as
\[
 L(T)=\{x_1,\ldots,x_n\},\qquad L(G)=\{y_1,\ldots,y_m\}.
\]
Define their heights and cophenetic matrices by
\[
 u_i=h_T(x_i),\quad v_j=h_G(y_j),\quad
 U_{ik}=h_T(x_i\vee x_k),\quad V_{j\ell}=h_G(y_j\vee y_\ell).
\]
In particular, $U_{ii}=u_i$ and $V_{jj}=v_j$. An index map
$\sigma:\{1,\ldots,n\}\to\{1,\ldots,m\}$ chooses a target leaf for each
source leaf; a map $\tau:\{1,\ldots,m\}\to\{1,\ldots,n\}$ chooses
leaves in the reverse direction. These
index maps need not be injective or surjective.

For a pair $(\sigma,\tau)$, let $E(\sigma,\tau)$ be the maximum of the following
seven finite collections of numbers:
\begin{align}
 &0,\label{eq:p2-leaf-E}\\
 &v_{\sigma(i)}-u_i &&(1\le i\le n),\nonumber\\
 &u_{\tau(j)}-v_j &&(1\le j\le m),\nonumber\\
 &V_{\sigma(i),\sigma(k)}-U_{ik} &&(1\le i,k\le n),\nonumber\\
 &U_{\tau(j),\tau(\ell)}-V_{j\ell} &&(1\le j,\ell\le m),\nonumber\\
 &\tfrac12\bigl(U_{i,\tau(\sigma(i))}-u_i\bigr) &&(1\le i\le n),\nonumber\\
 &\tfrac12\bigl(V_{j,\sigma(\tau(j))}-v_j\bigr) &&(1\le j\le m).\nonumber
\end{align}
The height inequalities in the second and third lines are also the diagonal
cases of the fourth and fifth lines. We display them separately to make the
construction and its existence conditions explicit.

\begin{theorem}[Exact finite leaf-map formula]
\label{thm:p2-exact-leaf-maps}
For finite merge trees,
\[
 d_I(T,G)=\min_{\sigma,\tau}E(\sigma,\tau).
\]
The minimum ranges over $m^n n^m$ pairs of index maps. Every minimizing pair
constructs an interleaving attaining the distance.
\end{theorem}

\begin{proof}
We prove both directions, including the extension from leaves to the entire
trees.

\emph{Sufficiency.}
Fix index maps $\sigma,\tau$, and let $\varepsilon=E(\sigma,\tau)$. For a point
$x\in T$, choose a leaf $x_i\preceq x$. Define $A(x)$ to be the ancestor of
$y_{\sigma(i)}$ at height $h_T(x)+\varepsilon$. This point exists because
\[
 v_{\sigma(i)}\le u_i+\varepsilon\le h_T(x)+\varepsilon;
\]
the first inequality is the second line of \eqref{eq:p2-leaf-E}, and the
second holds because heights increase from the leaf $x_i$ to its ancestor
$x$. If another leaf $x_k$ also lies below $x$, then $x$ is a common
ancestor of $x_i,x_k$, so $U_{ik}\le h_T(x)$ by
Lemma~\ref{lem:p2-common-height}(2), and the fourth line of
\eqref{eq:p2-leaf-E} gives
\[
 V_{\sigma(i),\sigma(k)}\le U_{ik}+\varepsilon
                         \le h_T(x)+\varepsilon.
\]
By Lemma~\ref{lem:p2-common-height}(3), the ancestors of the two chosen
target leaves at height $h_T(x)+\varepsilon$ are the same point. This
proves that $A$ is independent of the chosen leaf.

If $x\preceq z$, a leaf $x_i$ below $x$ is also below $z$. Using that same
leaf in both definitions, $A(x)$ and $A(z)$ are ancestors of $y_{\sigma(i)}$
at the heights $h_T(x)+\varepsilon\le h_T(z)+\varepsilon$, so
$A(x)\preceq A(z)$ by Lemma~\ref{lem:p2-common-height}(1). The map therefore preserves ancestor
order, and it has exact height shift
\[
 h_G(A(x))=h_T(x)+\varepsilon.
\]
An order-preserving map with this exact height shift is continuous. More
precisely, the path metric on a merge tree satisfies
\[
 d_T(x,z)=2h_T(x\vee z)-h_T(x)-h_T(z).
\]
Since $A(x\vee z)$ is an ancestor of both $A(x)$ and $A(z)$,
\begin{align*}
 d_G(A(x),A(z))
 &\le 2h_G(A(x\vee z))-h_G(A(x))-h_G(A(z))\\
 &=2h_T(x\vee z)-h_T(x)-h_T(z)=d_T(x,z).
\end{align*}
Hence $A$ is $1$-Lipschitz. For completeness, define $B(y)$ by choosing
$y_j\preceq y$ and taking the ancestor of $x_{\tau(j)}$ at height
$h_G(y)+\varepsilon$. It exists since
$u_{\tau(j)}\le v_j+\varepsilon\le h_G(y)+\varepsilon$.
If $y_\ell\preceq y$ is another choice, the fifth line of
\eqref{eq:p2-leaf-E} gives
$U_{\tau(j),\tau(\ell)}\le V_{j\ell}+\varepsilon\le h_G(y)+\varepsilon$,
where $V_{j\ell}\le h_G(y)$ because $y$ is a common ancestor of $y_j$ and
$y_\ell$; Lemma~\ref{lem:p2-common-height}(3) shows that both ancestors
coincide. If $y\preceq w$, the same leaf below $y$ computes both values,
and Lemma~\ref{lem:p2-common-height}(1) proves $B(y)\preceq B(w)$.
Finally $B(y\vee w)$ is a common ancestor of $B(y)$ and $B(w)$, so
\[
 d_T(B(y),B(w))
 \le2(h_G(y\vee w)+\varepsilon)-(h_G(y)+\varepsilon)
       -(h_G(w)+\varepsilon)=d_G(y,w).
\]
This proves continuity of $B$ and its exact height shift.

We next check the compositions. The leaf $y_{\sigma(i)}$ lies below $A(x_i)$.
It may therefore be used when evaluating $B$ at that point. Consequently,
$B(A(x_i))$ is the ancestor of $x_{\tau(\sigma(i))}$ at height
$u_i+2\varepsilon$. The sixth line of \eqref{eq:p2-leaf-E} says that
\[
 U_{i,\tau(\sigma(i))}\le u_i+2\varepsilon.
\]
By Lemma~\ref{lem:p2-common-height}(3), the leaves $x_i$ and
$x_{\tau(\sigma(i))}$ have the same ancestor at height $u_i+2\varepsilon$.
Thus $B(A(x_i))$ is precisely the ancestor of $x_i$ at that height,
namely $x_i^{\uparrow2\varepsilon}$.

For an arbitrary point $x\in T$, choose $x_i\preceq x$. Order preservation
of $A$ and then of $B$ gives $B(A(x_i))\preceq B(A(x))$, so $B(A(x))$ is
an ancestor of $x_i$. Its height is $h_T(x)+2\varepsilon$ by the two exact
height shifts. By Lemma~\ref{lem:p2-common-height}(1) it is the unique
ancestor of $x_i$ at that height, and by
Lemma~\ref{lem:p2-common-height}(4), applied with $w=x$, this is also
the ancestor of $x$ at that height. We have proved
that $BA$ is the ancestral shift by $2\varepsilon$ on all of $T$.
For a target leaf $y_j$, its chosen source leaf $x_{\tau(j)}$ lies
below $B(y_j)$. Hence $A(B(y_j))$ is the ancestor of
$y_{\sigma(\tau(j))}$ at height $v_j+2\varepsilon$. The seventh line of
\eqref{eq:p2-leaf-E} gives
$V_{j,\sigma(\tau(j))}\le v_j+2\varepsilon$, so by
Lemma~\ref{lem:p2-common-height}(3) this ancestor equals
$y_j^{\uparrow 2\varepsilon}$. If $y\in G$ and $y_j\preceq y$, then
$A(B(y_j))\preceq A(B(y))$ by the order preservation of both maps.
The latter point has height $h_G(y)+2\varepsilon$; by
Lemma~\ref{lem:p2-common-height}(1) and~(4) it is therefore the
unique ancestor of $y_j$, and also of $y$, at that height. Consequently
$AB(y)=y^{\uparrow 2\varepsilon}$ on all of $G$.
Both composition identities hold, so $(A,B)$ is an
$\varepsilon$-interleaving.

\emph{Necessity.}
Conversely, suppose $(A,B)$ is any $\varepsilon$-interleaving. For each
$i$, choose a leaf $y_{\sigma(i)}\preceq A(x_i)$, and for each $j$, choose a
leaf $x_{\tau(j)}\preceq B(y_j)$. Taking heights in these ancestor inequalities and using the exact
height-shift identities gives
\[
 v_{\sigma(i)}\le u_i+\varepsilon,
 \qquad u_{\tau(j)}\le v_j+\varepsilon.
\]
Furthermore,
\[
 y_{\sigma(i)}\vee y_{\sigma(k)}
 \preceq A(x_i)\vee A(x_k)
 \preceq A(x_i\vee x_k).
\]
The first comparison holds because $A(x_i)\vee A(x_k)$ is a common
ancestor of the two chosen target leaves, and the second because ancestor
preservation makes $A(x_i\vee x_k)$ a common ancestor of $A(x_i)$ and
$A(x_k)$; both use Lemma~\ref{lem:p2-common-height}(2).
Taking heights and using the exact shift gives
$V_{\sigma(i),\sigma(k)}\le U_{ik}+\varepsilon$.
In the reverse direction, the same reasoning gives
\[
 x_{\tau(j)}\vee x_{\tau(\ell)}
 \preceq B(y_j)\vee B(y_\ell)\preceq B(y_j\vee y_\ell).
\]
Taking heights gives
$U_{\tau(j),\tau(\ell)}\le V_{j\ell}+\varepsilon$, which verifies the
fifth collection of inequalities.

For the composition constraints, ancestor preservation and the interleaving
identity give
\[
 x_{\tau(\sigma(i))}\preceq B(y_{\sigma(i)})
                \preceq B(A(x_i))=x_i^{\uparrow 2\varepsilon},
\]
using the ancestral-shift notation fixed in
Section~\ref{subsec:p2-definitions}. Thus this point is a common ancestor
of $x_i$ and $x_{\tau(\sigma(i))}$, and
$U_{i,\tau(\sigma(i))}\le u_i+2\varepsilon$. For the other composition constraint, ancestor preservation of $A$
and the identity for $AB$ give
\[
 y_{\sigma(\tau(j))}\preceq A(x_{\tau(j)})
                \preceq A(B(y_j))=y_j^{\uparrow 2\varepsilon},
\]
so $V_{j,\sigma(\tau(j))}\le v_j+2\varepsilon$.
Every quantity defining $E(\sigma,\tau)$ is therefore at most $\varepsilon$.

There are $m^n$ choices of $\sigma$, because each of $n$ source
leaves has $m$ choices independently, and $n^m$ choices of $\tau$.
Since $n,m\ge1$, the collection of pairs is finite and nonempty.
Every entry of every displayed maximum is a finite real number, so
a minimum $E_{\min}$ exists and is finite. Sufficiency provides
an actual $E_{\min}$-interleaving and hence proves
$d_I\le E_{\min}$, as well as finiteness of $d_I$. Necessity gives
$E_{\min}\le\varepsilon$ for every interleaving parameter, so
$E_{\min}$ is a lower bound for the nonempty set of all such
parameters. It is therefore at most that set's infimum $d_I$.
Combining the two inequalities gives equality. The maps already
constructed for a minimizing pair attain the distance. The proof
includes $E_{\min}=0$ and the one-leaf cases $n=1$ or $m=1$.
\end{proof}

\begin{remark}[Exact arithmetic and the scope of enumeration]
If all input heights are integers, $2E(\sigma,\tau)$ is an integer for every
pair of maps. Enumerating these maxima therefore computes $2d_I$ using
integer arithmetic only. For rational heights with a common denominator
$\varkappa$, every doubled candidate cost is an integer multiple of $1/\varkappa$, so the
quantity $2\varkappa d_I$ is an integer. The finite formula is an exact
certificate and enumeration procedure; the count $m^n n^m$ does not claim
polynomial complexity.
\end{remark}

\section{A sharp two-leaf family, with an independent global lower bound}
\label{sec:p2-sharp-two-leaf}
The factor $2$ and the exponent $2/q$ in Corollary~\ref{cor:p2-sharp-gw} are attained by a two-leaf family in which only the birth height of the younger leaf changes. Both sides of the comparison are computed exactly, each without using Proposition~\ref{thm:p2-monotone-loss}.

Fix
\[
 0<\delta<\tfrac12,\qquad 0<\eta\le\tfrac12.
\]
Let $T$ have two leaves $a,b$ of heights $0,1$, merging at a branch point of
height $2$. Let $G$ have two leaves $a',b'$ of heights $0,1+\delta$, also
merging at height $2$. Above the branch point, each tree has its unbounded
ancestral ray. All edge lengths below the branch point are positive.

Sample only the two leaves and give both networks the same probabilities
\[
 p_a=r_{a'}=1-\eta,
 \qquad p_b=r_{b'}=\eta.
\]
Every geometric leaf is sampled with positive mass, and the minimum leaf
mass is exactly $\eta$. The cophenetic matrices are
\[
 U=\begin{pmatrix}0&2\\2&1\end{pmatrix},
 \qquad
 V=\begin{pmatrix}0&2\\2&1+\delta\end{pmatrix}.
\]
The only changed entry under the natural identification is $(b,b)$. The
source kernel values have order $0<1<2$; their corresponding target values
have order $0<1+\delta<2$. There is no inversion of the kernel-value order.

\begin{proposition}[Exact geometric separation]
\label{prop:p2-leaf-distance}
For this family, $d_I(T,G)=\delta$.
\end{proposition}

\begin{proof}
The identity index maps $\sigma(a)=a'$, $\sigma(b)=b'$ and
$\tau(a')=a$, $\tau(b')=b$ have $E(\sigma,\tau)=\delta$ in
Theorem~\ref{thm:p2-exact-leaf-maps}. The positive height discrepancy at $b$
is $\delta$, the off-diagonal cophenetic discrepancies vanish, and both
index-map compositions are identities. Thus $d_I\le\delta$.

For an elementary lower bound, consider any pair of index maps. If
$\sigma(b)=b'$, its height constraint gives $E\ge\delta$. If
$\sigma(a)=b'$, its height constraint gives $E\ge1+\delta>\delta$.
The only remaining possibility is $\sigma(a)=\sigma(b)=a'$. If
$\tau(a')=a$, the source composition at $b$ gives
\[
 E\ge\tfrac12(U_{b,a}-h_T(b))=\tfrac12(2-1)=\tfrac12>\delta.
\]
If $\tau(a')=b$, the source composition at $a$ gives
\[
 E\ge\tfrac12(U_{a,b}-h_T(a))=\tfrac12(2-0)=1>\delta.
\]
These cases exhaust all possibilities for $\sigma$ and the relevant value of
$\tau$. Every pair has $E\ge\delta$, and the exact finite formula proves
$d_I\ge\delta$.
\end{proof}

\paragraph{The complete barcode check.}
For this check, a finite interval $[u,v)$ is represented by its birth
and death pair $(u,v)$. Its bottleneck matching cost to $[u',v')$
is $\max\{|u-u'|,|v-v'|\}$, and its cost to the diagonal is
$(v-u)/2$. An essential interval has infinite death; it can be matched
at finite cost only to another essential interval, with cost equal to
the absolute difference of births. The bottleneck distance $d_B$ is
the minimum, over matchings with diagonal deletions allowed, of the
maximum matching cost. The barcode in this example records one
interval for each component birth, ending a younger component
interval when it merges into an older component.
The ordinary zero-dimensional sublevel persistence barcode of $T$ consists
of the essential interval $[0,\infty)$ and the finite interval $[1,2)$.
Indeed, one component is born at $a$ at height $0$, a second is born at $b$
at height $1$, and they merge at height $2$. The elder component continues
forever. For $G$ the corresponding intervals are $[0,\infty)$ and
$[1+\delta,2)$.

The two essential intervals match at cost zero. A finite interval cannot
match an essential interval at finite bottleneck cost. Matching the two
finite intervals to each other costs
\[
 \max\{|1-(1+\delta)|,|2-2|\}=\delta.
\]
The alternative is to match both to the diagonal. The source interval costs
$(2-1)/2=1/2$, while the target interval costs
$(2-(1+\delta))/2=(1-\delta)/2$. The maximum of those two diagonal costs is
$1/2$. Therefore
\[
 d_B=\min\{\delta,1/2\}=\delta.
\]
This is a separate numerical check of the two barcodes. It is not
used as an unproved stability implication in the argument for $d_I$.
The fact that the target diagonal cost can be less than $\delta$ does
not reduce the displayed bottleneck cost: the source interval must also
be matched and has diagonal cost $1/2$.
Proposition~\ref{prop:p2-leaf-distance} already proves the geometric
lower bound directly from the finite formula.

\subsection{Exact loss for every nondecreasing discrepancy function}
The transport side of the two-leaf family is computed for every admissible loss at once, by a lower bound valid for every coupling and an explicit coupling attaining it.

Let $\varphi:[0,\infty)\to[0,\infty)$ be finite and nondecreasing, with
$\varphi(0)=0$. No continuity, convexity, or strict increase is assumed.
For a coupling $\pi$ with the probabilities just specified, define its
loss by
\[
 C_\varphi(\pi)
 =\sum_{i,k,j,\ell}\pi_{ij}\pi_{k\ell}
                  \varphi(|U_{ik}-V_{j\ell}|).
\]

\begin{proposition}[Independent sharp loss computation]
\label{prop:p2-sharp-loss}
For the two-leaf family,
\[
 \min_{\pi\in\Pi(p,r)}C_\varphi(\pi)
                       =\eta^2\varphi(\delta).
\]
The identity coupling is a global minimizer.
\end{proposition}

\begin{proof}
For the identity coupling, every compared pair of corresponding entries is
equal except $(b,b)$, whose discrepancy is $\delta$. Its product mass is
$p_b^2=\eta^2$. This proves the upper bound
$C_\varphi(\pi_{\mathrm{id}})=\eta^2\varphi(\delta)$.

For the lower bound, take an arbitrary coupling $\pi$. When both source
indices are $b$, the source kernel value is $U_{bb}=1$. Every target kernel
value belongs to the set $\{0,1+\delta,2\}$. Its distance from $1$ is
respectively $1$, $\delta$, or $1$, all at least $\delta$. Nonnegativity of
the loss permits us to retain only this part of the full sum. Monotonicity
then gives
\begin{align*}
 C_\varphi(\pi)
 &\ge\sum_{j,\ell}\pi_{bj}\pi_{b\ell}
                  \varphi(|1-V_{j\ell}|)\\
 &\ge\varphi(\delta)\sum_{j,\ell}\pi_{bj}\pi_{b\ell}\\
 &=\varphi(\delta)\left(\sum_j\pi_{bj}\right)^2
   =\eta^2\varphi(\delta).
\end{align*}
This is a lower bound for every feasible coupling, and the identity coupling
attains it. The calculation is independent of any general inverse
comparison theorem.
\end{proof}

Taking $\varphi(t)=t^q$ gives, for every real $q>0$,
\[
 \GW_q(T,G)=\frac12\delta\eta^{2/q},\qquad
 \frac{d_I(T,G)}{\eta^{-2/q}\GW_q(T,G)}=2.
\]
Here $\GW_q$ denotes one half of the $q$th-root distortion functional; for $0<q<1$
this notation does not assert the metric axioms. For the usual range
$q\ge1$, it is exactly the normalization used throughout.
The supremum-loss version likewise satisfies $\GW_\infty=\delta/2$:
the identity has maximal discrepancy $\delta$, and the positive source
mass at $b$ forces some source-pair comparison with discrepancy at least
$\delta$ in every coupling support.

This proves optimality of the general prefactor $2$. It also proves
optimality of the exponent $2/q$ even with a fixed two-leaf topology:
if a universal estimate had exponent $s<2/q$ and finite constant $\Lambda_0$, then
this family would imply
\[
 1\le\tfrac{\Lambda_0}{2}\eta^{2/q-s}
\]
for every $\eta>0$, which is impossible as $\eta\downarrow0$.

\subsection{The strict threshold condition cannot be weakened}
\label{subsec:p2-strict-threshold}
The same family shows that the strict inequality in the threshold certificate~\eqref{eq:p2-open-tail} is necessary.

Fix $0\le u<\delta$ and take
$\varphi_u(t)=\mathbf1_{\{t>u\}}$. Proposition~\ref{prop:p2-sharp-loss}
gives the exact minimum bad-pair mass
\[
 \min_{\pi\in\Pi(p,r)}
 \sum_{i,k,j,\ell}\pi_{ij}\pi_{k\ell}
                \mathbf1_{\{|U_{ik}-V_{j\ell}|>u\}}
 =\eta^2,
 \qquad d_I(T,G)=\delta>u.
\]
Writing $C^{>}_u(\pi)=C_{\varphi_u}(\pi)$ for this open-threshold
energy, a threshold theorem of the form
\[
 C^{>}_u(\pi)<\eta^2\quad\Longrightarrow\quad d_I(T,G)\le u
\]
cannot replace its strict inequality by $C^{>}_u(\pi)\le\eta^2$. The example
has equality at the threshold and violates the proposed conclusion, even
for a globally optimal threshold-loss coupling.

The restriction $u<1/2$ in the displayed unit-scale family is inessential.
Given any prescribed finite $u\ge0$, choose $\delta'>u$ and
$\ell_0>2\delta'$. Use source heights $0,\ell_0,2\ell_0$, target heights
$0,\ell_0+\delta',2\ell_0$, and the same probabilities. This is the
unit-scale family with perturbation $\delta'/\ell_0<1/2$, with all heights
multiplied by $\ell_0$. The preceding proofs, with $\delta$ replaced by
$\delta'$ and unit height replaced by $\ell_0$, give $d_I=\delta'>u$; in
the lower bound for the bad-pair mass, every target kernel value
$0,\ell_0+\delta',2\ell_0$ differs from the source value $\ell_0$ by at
least $\delta'$, so the minimum bad-pair mass is exactly $\eta^2$.

\section{Independent sharpness proof on rays}
\label{sec:p2-ray-sharpness}
The two-leaf family of the preceding section proves sharpness when the leaf mass is at most one half. Rays give a second proof that covers every value of the leaf mass, including the trivial case $\eta=1$, with arbitrary additional interior labels.

\begin{proposition}[Sharpness for every leaf mass]
\label{thm:p2-ray-sharpness}
The numerical factor $2$ in \eqref{eq:p2-sharp-gw} is sharp. For every
$\eta\in(0,1]$, every $q>0$ and every $\delta>0$, there is an example with
leaf mass floor $\eta$ that attains equality.
\end{proposition}

\begin{proof}
\emph{The example.} Let $T=[0,\infty)$ and $G=[\delta,\infty)$ with the coordinate as height.
Their leaves are $0$ and $\delta$, respectively. If $\eta<1$, choose any
$z_0>\delta$, label the leaf and the common interior point $z_0$ in each tree,
and assign probabilities $(\eta,1-\eta)$ to these two labels. If $\eta=1$,
use just the leaf label. Thus all leaf masses equal $\eta$, and there is
no assumption on how small the optional interior mass may be. When $\eta<1$, the two labels are indexed by $1$ (the leaf) and $2$ (the interior point); when $\eta=1$, only label $1$ is present.

\emph{Step 1: $d_I(T,G)=\delta$.} In an $\varepsilon$-interleaving the forward map
sends the point of height $0$ to a point of height $\varepsilon$ in $G$. Since $G$ has no
point below $\delta$, necessarily $\varepsilon\ge\delta$.
For $\varepsilon=\delta$, define
\[
 A:T\to G,\quad A(x)=x+\delta,\qquad B:G\to T,\quad B(y)=y+\delta .
\]
Both maps are continuous and increasing, hence preserve ancestors, and
\begin{gather*}
 h_G(A(x))=h_T(x)+\delta,\qquad h_T(B(y))=h_G(y)+\delta,\\
 B(A(x))=x+2\delta=x^{\uparrow2\delta},\qquad A(B(y))=y+2\delta=y^{\uparrow2\delta}.
\end{gather*}
Thus $(A,B)$ is a $\delta$-interleaving, and $d_I(T,G)=\delta$.

\emph{Step 2: the kernels and the diagonal coupling.} On a ray the least common ancestor of two points is the higher one. In the two-label case the LCA kernels are therefore
\[
 U=\begin{pmatrix}0&z_0\\z_0&z_0\end{pmatrix},\qquad
 V=\begin{pmatrix}\delta&z_0\\z_0&z_0\end{pmatrix},
 \qquad\text{so that}\qquad
 |U_{ik}-V_{ik}|=\begin{cases}\delta,&i=k=1,\\0,&\text{otherwise.}\end{cases}
\]
For the diagonal coupling $\pi^{\mathrm d}$, with $\pi^{\mathrm d}_{11}=\eta$, $\pi^{\mathrm d}_{22}=1-\eta$ and zero off-diagonal entries, only the term $i=j=k=\ell=1$ of the energy is nonzero:
\[
 C_{t\mapsto t^q}(\pi^{\mathrm d})=\sum_{i,k}\pi^{\mathrm d}_{ii}\pi^{\mathrm d}_{kk}|U_{ik}-V_{ik}|^q=\eta^2\delta^q .
\]

\emph{Step 3: the lower bound for every coupling.} Let $\pi\in\Pi(p,r)$. Keep in the energy only the terms with $i=k=1$. Since $U_{11}=0$ and every entry of $V$ is at least $\delta$ (recall $z_0>\delta$),
\[
 C_{t\mapsto t^q}(\pi)\ge\sum_{j,\ell}\pi_{1j}\pi_{1\ell}\,|U_{11}-V_{j\ell}|^q
 =\sum_{j,\ell}\pi_{1j}\pi_{1\ell}\,V_{j\ell}^{\,q}
 \ge\delta^q\Bigl(\sum_j\pi_{1j}\Bigr)^2=\delta^qp_1^2=\eta^2\delta^q .
\]
The diagonal coupling attains this bound, so
\[
 \GW_q=\frac12\bigl(\eta^2\delta^q\bigr)^{1/q}=\frac\delta2\eta^{2/q},\qquad
 \frac{d_I}{\GW_q}=2\eta^{-2/q}.
\]
The one-label case is the same computation with $p_1=1$ and the single kernel entries $U_{11}=0$, $V_{11}=\delta$.
This proof uses neither a barcode computation nor a scalar optimal
transport theorem, and is independent of \eqref{eq:p2-sharp-gw}.
\end{proof}

The same example attains equality in \eqref{eq:p2-general-loss} for every admissible $\varphi$.
In Step~3, $|U_{11}-V_{j\ell}|=V_{j\ell}\ge\delta$ and the monotonicity of $\varphi$ give
$\varphi(|U_{11}-V_{j\ell}|)\ge\varphi(\delta)$, so every coupling has loss at least
$\eta^2\varphi(\delta)$; the diagonal coupling attains it because $\varphi(0)=0$. Replacing one interior point by
arbitrarily many distinct common interior labels does not change the
argument: only the leaf--leaf kernel entry changes.

These rays are legitimate arbitrary-label merge-tree networks. If the
class is restricted to all critical vertices of reduced binary trees,
Section~\ref{sec:p2-critical-sharp} supplies the corresponding robust
example at its admissible cardinalities, with a full independent proof. Extra interior labels on a ray
must not be described as critical branching vertices.

The first main theorem is now proved.

\begin{proof}[Proof of Theorem~\ref{thm:p2-A}]
\emph{The comparison.} Proposition~\ref{thm:p2-monotone-loss} gives $\eta^2\varphi(d_I(T,G))\le C_\varphi(\pi)$ for every coupling $\pi$ and every finite-valued nondecreasing $\varphi\ge0$ with $\varphi(0)=0$; its proof constructs the relation $R\subseteq\supp\pi$ of~\eqref{eq:p2-constructive-loss}, which covers every leaf and satisfies $d_I(T,G)\le\rho(R)$ and $\eta^2\varphi(\rho(R))\le C_\varphi(\pi)$, and Lemma~\ref{lem:p2-relation-interleaving} turns $R$ into explicit interleaving maps. The two inequalities for $\GW_q$ and $\GW_\infty$ are Corollary~\ref{cor:p2-sharp-gw}, and the certificate $\mathbb P_{\pi\otimes\pi}(D>u)<\eta^2\Rightarrow d_I\le u$ is the contrapositive of~\eqref{eq:p2-open-tail}.

\emph{Equality.} Let $\eta\in(0,1]$, $q>0$ and $0<\delta<1/2$. The rays of Proposition~\ref{thm:p2-ray-sharpness} have leaf mass floor $\eta$, $d_I=\delta$ and $\GW_q=\frac\delta2\eta^{2/q}$, so that $d_I=2\eta^{-2/q}\GW_q$. When $\eta\le1/2$, the two-leaf family of Section~\ref{sec:p2-sharp-two-leaf} gives the same equality by Propositions~\ref{prop:p2-leaf-distance} and~\ref{prop:p2-sharp-loss}, and it also has $\GW_\infty=\delta/2=d_I/2$. Hence neither the factor $2$ nor, by the computation that follows Proposition~\ref{prop:p2-sharp-loss}, the exponent $2/q$ can be improved. For $0\le u<\delta$ both families have $\min_\pi\mathbb P_{\pi\otimes\pi}(D>u)=\eta^2$ while $d_I=\delta>u$: for the two-leaf family this is Section~\ref{subsec:p2-strict-threshold}, and for the rays it is the equality case of~\eqref{eq:p2-general-loss} recorded after Proposition~\ref{thm:p2-ray-sharpness}, applied to the loss $\mathbf1_{\{t>u\}}$. Hence the strict inequality in the certificate cannot be relaxed, for any $\eta\in(0,1]$.

\emph{The remark of Pegoraro and Secchi.} Whenever every leaf carries mass at least $\eta>0$, the inequality $d_I\le2\eta^{-2/q}\GW_q$ just proved is a domination of $d_I$ by $\GW_q$ with the factor $2\eta^{-2/q}$, which is optimal by the equality cases.
\end{proof}

\section{Exact global constant for balanced measures}
\label{sec:p2-balanced}
Throughout this section, $N$ is a positive integer. When the probability vectors are balanced or uniform, a lower bound for every coordinate replaces the leaf-mass floor $\eta$. The best such bound gives the exact comparison constants of Theorem~\ref{thm:p2-B}.

For a finite probability vector $p$, write $p_{\max}=\max_i p_i$ and $p_{\min}=\min_i p_i$. We call the vector balanced when $p_{\max}^2\le p_{\min}$.
This is equivalent to $p_u p_v\le p_w$ for all indices: the latter
implies the former by choosing two maximum indices and one minimum
index; the former implies the latter because
$p_u p_v\le p_{\max}^2\le p_{\min}\le p_w$.

\begin{lemma}[Exact coordinate mass floor]
\label{lem:p2-mass-floor}
For a probability vector with $N\ge1$ coordinates satisfying
$p_{\max}^2\le p_{\min}$, define
\[
 t_N=\frac{2}{\sqrt{(N-1)^2+4}+N-1},\qquad
 t_N^2+(N-1)t_N=1.
\]
Every coordinate obeys $p_i\ge t_N^2$. For $N\ge2$, equality at a
specified coordinate holds exactly when that coordinate is $t_N^2$ and
all the other $N-1$ coordinates are $t_N$. For $N=1$ the only vector is
$(1)$ and $t_1=1$.
\end{lemma}

\begin{proof}
First every coordinate is positive: if $p_{\min}=0$, balance would
force $p_{\max}=0$, contrary to normalization. Fix a coordinate
$a=p_i>0$. Balance gives $p_{\max}^2\le p_{\min}\le a$,
hence every other probability is at most $p_{\max}\le\sqrt a$. Therefore
\[
 1\le a+(N-1)\sqrt a.
\]
The function $u\mapsto u^2+(N-1)u$ is strictly increasing for $u>0$.
Solving $u^2+(N-1)u-1=0$ gives the positive root
\[
 u=\frac{\sqrt{(N-1)^2+4}-(N-1)}2
   =\frac{4}{2\bigl(\sqrt{(N-1)^2+4}+N-1\bigr)}=t_N.
\]
The second equality multiplies numerator and denominator by
$\sqrt{(N-1)^2+4}+N-1$ and uses the difference of squares.
Setting $u=\sqrt a$ proves
$a\ge t_N^2$. If equality holds, every term in the normalization bound
must be maximal. More explicitly, the nonnegative differences
$\sqrt a-p_j$, for $j\ne i$, have sum
$a+(N-1)\sqrt a-1=0$, so every one of them is zero. Therefore all
other probabilities equal $\sqrt a=t_N$.
Conversely that vector is normalized and balanced. It has maximum $t_N$
and minimum $t_N^2$ because $0<t_N<1$ for $N\ge2$.
\end{proof}

As $N$ increases, $t_N$ decreases: at a fixed positive argument the
polynomial $u^2+(N-1)u$ increases with $N$, so its root at level one must
decrease. This permits replacing a label count by an upper bound on it.

\begin{proposition}[Exact balanced comparison constant]
\label{thm:p2-balanced-exact}
Let $\Lambda_{\mathrm{bal}}(N,q)$ be the smallest constant such that
$d_I\le \Lambda_{\mathrm{bal}}(N,q)\GW_q$ for all pairs with at most
$N$ labels per tree, leaf coverage, and independently balanced probability
vectors. Then, for every $N\ge1$ and $q>0$,
\begin{equation}
 \Lambda_{\mathrm{bal}}(N,q)=2t_N^{-4/q}. \label{eq:p2-balanced-exact}
\end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{lem:p2-mass-floor} and monotonicity of $t_N$ give $\eta\ge t_N^2$ for
both measures, even if their actual cardinalities differ. Equation \eqref{eq:p2-sharp-gw}
therefore gives $d_I\le2t_N^{-4/q}\GW_q$.

For the reverse inequality, use two rays as in the preceding section,
with exactly $N$ labels. Give the leaf probability $t_N^2$ and each of
$N-1$ distinct common interior labels probability $t_N$. Choose every
interior height larger than $\delta$. The vector is balanced and
normalized by the defining equation for $t_N$. Only the leaf diagonal
kernel entry changes. The preceding independent energy argument yields
$d_I=\delta$ and $\GW_q=\delta t_N^{4/q}/2$, proving the lower
bound and attainment. The case $N=1$ uses just the two leaf labels.
\end{proof}

\begin{corollary}[Exact uniform comparison constant]
\label{cor:p2-uniform-exact}
Among pairs with at most $N\ge1$ labels per tree, positive leaf coverage,
and uniform probabilities on each sample, the exact comparison constant
is $\Lambda_{\mathrm{unif}}(N,q)=2N^{2/q}$ for every finite $q>0$.
The same constant is exact if both samples are required to have exactly
$N$ labels. At $q=\infty$ the exact constant is $2$.
\end{corollary}

\begin{proof}
If the two sample sizes are $n,m\le N$, every leaf has mass either
$1/n$ or $1/m$, so $\eta\ge1/N$. The sharp comparison gives
$d_I\le2N^{2/q}\GW_q$.
For the lower bound, use $[0,\infty)$ and $[\delta,\infty)$, each with
its leaf and $N-1$ distinct common interior heights larger than $\delta$.
Give every label mass $1/N$. The geometric calculation above gives
$d_I=\delta$. Every coupling assigns product mass $1/N^2$ to two draws
with source coordinate equal to the source leaf; every target LCA
height is at least $\delta$. Its energy is therefore at least
$\delta^q/N^2$. The identity coupling attains that value because its
only nonzero discrepancy is the leaf diagonal. Thus
$\GW_q=\delta N^{-2/q}/2$, and the ratio is $2N^{2/q}$. This argument
includes $N=1$, when no interior labels are used. At infinity every
coupling support has a discrepancy at least $\delta$, while the identity
has support maximum $\delta$. The universal bound and this example
therefore give the exact constant $2$.
\end{proof}

\subsection{Rational weights and attainment}
For $N\ge2$, the extremal balanced vectors have irrational entries; the exact constant is nevertheless the supremum over rational weights, and it is not attained by them. For $N=1$, the rational vector $(1)$ attains the constant $2$.

For $N\ge2$, $t_N$ and $t_N^2$ are irrational. Write $n=N-1$ in this paragraph only. A rational square root
of an integer must be an integer: if $a/b$ is in lowest terms and
$a^2/b^2$ is an integer, every prime dividing $b$ would divide $a^2$
and hence $a$, contradicting coprimality unless $b=1$. Now if
$n\ge1$ and $\sqrt{n^2+4}$ were an integer $k$, then
$(k-n)(k+n)=4$. Both factors are positive integers of the same parity;
the only such factorization is $2\cdot2$, which forces $n=0$, a
contradiction. Irrationality of $t_N^2=1-nt_N$ follows.

Thus the exact mass floor cannot be attained by a rational probability
vector when $N\ge2$. Nonetheless the sharp constant remains the same
supremum if only rational weights are allowed. The interval
$[1/N,t_N)$ is nonempty: at $u=1/N$, the increasing polynomial
$u^2+(N-1)u$ equals $1-1/N+1/N^2<1$, so its positive root
at level one is larger than $1/N$. Choose rational
$u\in[1/N,t_N)$ tending upward to $t_N$ and set
\[
 p_0=1-(N-1)u,\qquad p_j=u\quad(1\le j<N).
\]
The inequality $u\ge1/N$ gives $p_0\le u$; the inequality $u<t_N$ gives
$u^2<p_0$, since $u^2+(N-1)u<1$. Therefore this rational vector is
balanced. Its leaf mass tends to $t_N^2$, and the ray ratios tend to
$2t_N^{-4/q}$. Every fixed rational pair in the stated class has a strictly larger
leaf mass floor than $t_N^2$. If its $\GW_q$ value is positive, the
comparison therefore gives a ratio strictly smaller than this
supremum. If $\GW_q=0$, the comparison gives $d_I=0$; no ratio
$0/0$ is assigned in that case.

\subsection{Exact exponent threshold}
\label{subsec:p2-exponent-threshold}
The exact constant determines exactly which exponents guarantee a prescribed comparison factor.

Let $N\ge2$ and let $\Lambda_*>2$ be a prescribed comparison factor. Taking
logarithms of \eqref{eq:p2-balanced-exact}, all quantities being positive, gives
\begin{align*}
 \Lambda_{\mathrm{bal}}(N,q)\le \Lambda_*
 &\iff \log2+\frac4q\log(1/t_N)\le\log \Lambda_*\\
 &\iff q\ge\frac{4\log(1/t_N)}{\log(\Lambda_*/2)}.
\end{align*}
This is necessary and sufficient. In the usual range $q\ge1$, take the
maximum of the displayed threshold and one. If integer exponents are
required, take its ceiling, again with a minimum of one. If $\Lambda_*=2$, no
finite $q$ works when $N\ge2$; if $\Lambda_*<2$, no exponent works. For $N=1$
the constant is two for every $q>0$.

For $f_N(u)=u^2+(N-1)u$ and $N\ge2$,
\[
 f_N(1/N)=N^{-2}+(N-1)/N=1-1/N+1/N^2<1,
\]
whereas
$f_N(1/(N-1))=1+1/(N-1)^2>1$. Since $f_N$ increases strictly on
positive arguments, $1/N<t_N<1/(N-1)$. Therefore
$N-1<1/t_N<N$ and
$\log(N-1)<\log(1/t_N)<\log N$ for $N>2$.
Dividing by $\log N$ and using
$\log(N-1)/\log N=1+\log(1-1/N)/\log N\to1$ gives
$\log(1/t_N)/\log N\to1$. Thus the required exponent is asymptotic to
$4\log N/\log(\Lambda_*/2)$ when $\Lambda_*$ is fixed. This is an exact threshold followed by an
asymptotic consequence, not a sufficient-only estimate.

For $q=\infty$, the support of any coupling covers the leaves and its
maximum distortion supplies the cophenetic relation directly. Hence
$d_I\le2\GW_\infty$, and the rays attain equality. Thus
$\Lambda_{\mathrm{bal}}(N,\infty)=2$, consistently with the limit of \eqref{eq:p2-balanced-exact}.

\subsection{Uniform exponent thresholds}
\label{subsec:p2-uniform-threshold}
The same calculation applies to the uniform class.

For the exactly uniform class, the sharp constant is $2N^{2/q}$.
For $N\ge2$ and $\Lambda_*>2$, taking logarithms and multiplying by the
positive number $q$ gives
\[
 2N^{2/q}\le \Lambda_*
 \iff 2\log N\le q\log(\Lambda_*/2)
 \iff q\ge\frac{2\log N}{\log(\Lambda_*/2)}.
\]
Sharpness makes this condition necessary as well as sufficient.
The qualifications for integer exponents, $q\ge1$, and $\Lambda_*\le2$ are
the same as in the balanced calculation above.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/exact_constants.pdf}
\caption{Exact comparison constants and exact exponent thresholds from
the proved formulas. The left panel fixes $q=2$ and compares the exact
uniform and balanced constants. The right panel gives the smallest
real $q>0$ guaranteeing factor at most $4$ in each of those two classes.
These are formula evaluations, not a numerical fit or an optimizer
experiment.}
\label{fig:p2-constants}
\end{figure}

\section{A posteriori certification of arbitrary nonnegative weights}
\label{sec:p2-raw-certificate}
Numerical solvers return nonnegative tables that need not be optimal and need not satisfy the prescribed marginals exactly. The comparison still yields an interleaving bound from the actual masses of such a table.

Return to the arbitrary sample sets $I,J$ and their full kernels
$U,V$ from Section~\ref{subsec:p2-definitions}. Let
$K=(K_{ij})_{i\in I,j\in J}$ be any nonnegative finite matrix. It need not sum to one
and need not satisfy any prescribed marginal constraints. Define its
actual row and column masses. Assume that every leaf has positive
actual mass, and set
\begin{gather*}
 \widehat p_i=\sum_jK_{ij},\qquad \widehat r_j=\sum_iK_{ij},\\
 m_L=\min\bigl(\{\widehat p_i:i\in L(T)\}\cup
                         \{\widehat r_j:j\in L(G)\}\bigr)>0.
\end{gather*}
For a finite-valued nonnegative nondecreasing loss $\varphi$ with
$\varphi(0)=0$, the energy of Section~\ref{subsec:p2-definitions} is
evaluated at the unnormalized matrix $K$ by the same formula:
\[
 C_\varphi(K)=\sum_{i,j,k,\ell}K_{ij}K_{k\ell}
                           \varphi(|U_{ik}-V_{j\ell}|).
\]
Put $M=\sum_{ij}K_{ij}$. Since $m_L>0$, $M>0$, and $\pi=K/M$ is a
probability coupling with row marginal $\widehat p/M$ and column
marginal $\widehat r/M$. These are probability vectors because their
entries are nonnegative and their sums equal one. Its leaf floor is
$m_L/M$. Each product of two entries of $\pi$ is the corresponding
product of two entries of $K$ divided by $M^2$, so its energy is
$C_\varphi(K)/M^2$. Substitution into \eqref{eq:p2-general-loss}
gives $(m_L/M)^2\varphi(d_I)\le C_\varphi(K)/M^2$.
Multiplying both sides by the positive number $M^2$ yields
\begin{equation}
 m_L^2\varphi(d_I)\le C_\varphi(K). \label{eq:p2-raw-loss}
\end{equation}
For power loss with $q>0$, write $F_q(K)=C_{t\mapsto t^q}(K)$, the power energy evaluated at $K$. This gives the computable certificate
\begin{equation}
 d_I\le\left(F_q(K)/m_L^2\right)^{1/q}. \label{eq:p2-raw-power}
\end{equation}
Multiplying $K$ by a positive scalar multiplies $F_q(K)$ by its square and
$m_L$ by the scalar, so the ratio in \eqref{eq:p2-raw-power} is invariant under scaling.

In particular, a nonnegative plan returned by an entropically regularized
solver can be used for this geometric certificate. One must evaluate the
unregularized distortion $F_q(K)$ and the actual leaf row/column masses.
No optimality or exact agreement with the solver's requested marginals is
required. The regularized objective, which includes an entropy term, is
not substituted for $F_q(K)$. This is an a posteriori geometric statement;
it does not claim that the regularized plan minimizes the unregularized
GW problem. For a rigorous floating-point implementation, an upper bound
$\overline F\ge F_q(K)$ and a positive lower bound
$\underline m\le m_L$ give the certified quantity
$(\overline F/\underline m^2)^{1/q}$.

\section{Exact minimum-cost-flow implementation}
\label{sec:p2-mincost-implementation}

Minimum-cost circulations, residual negative cycles and residual-potential
certificates are standard network-flow tools; see Schrijver~\cite[Chapter~12]{schrijver2003}.
We specify their exact rational implementation for the leaf-profile
budget and prove that the returned relation yields the stated
interleaving certificate.

The reusable implementation is the program \texttt{exact\_leaf\_cover.py} of the code archive described in Section~\ref{sec:p2-code}. For rational
heights and nonnegative rational weights, it implements all steps exactly
for positive integer $q$. Its final interleaving parameter is the actual
rational relation distortion $\rho=\rho(R)$ of its returned relation $R$, rather than an irrational $q$th root
of the energy bound.

\subsection{Circulation network}
The minimum-cost leaf cover is the minimum-cost integral circulation in a network with one arc per supported pair and lower bounds that force leaf coverage.

Let $\mathcal E=\{(i,j):K_{ij}>0\}$ and define the raw profiles
\[
 \widehat{\mathfrak a}_{ij}=\sum_{a,b}K_{ab}|U_{ia}-V_{jb}|^q.
\]
Use a directed network with two auxiliary vertices $s,t$, one vertex
per row, and one vertex per column, all taken as disjoint copies. A
flow assigns a real number to each directed arc; a circulation is a
flow for which incoming and outgoing totals agree at every vertex. A
feasible circulation also obeys every lower and upper arc bound. An
integral circulation has integer arc flows. The arcs and bounds are:
\begin{itemize}
\item $s\to i$: lower bound one if $i$ is a source leaf, otherwise zero;
  upper bound the number of support edges incident to row $i$; cost zero.
\item $i\to j$ for $(i,j)\in \mathcal E$: lower bound zero, upper bound one,
  cost $\widehat{\mathfrak a}_{ij}$.
\item $j\to t$: lower bound one if $j$ is a target leaf, otherwise zero;
  upper bound its support degree; cost zero.
\item $t\to s$: lower bound zero, upper bound $|\mathcal E|$, cost zero.
\end{itemize}
In an integral feasible circulation, each row-to-column flow is either
zero or one, because its bounds are zero and one. Call an edge selected
when this flow is one. Conservation makes the flow on $s\to i$ equal
the number of selected edges in row $i$, and the flow on $j\to t$
equal the number in column $j$. Their lower bounds enforce leaf
coverage. Conversely, a binary edge set covering all required leaves
determines a feasible integral circulation by those row and column
counts and by setting the return flow to the total number selected.
Thus the two descriptions are equivalent. In either description,
the cost is the sum of the selected raw profiles.

An initial feasible integral circulation selects every support edge.
Its row/column arc flows are the support degrees and its return-arc flow
is $|\mathcal E|$. Every required leaf has positive actual mass, so its support
degree is at least one and the lower bounds hold.

\subsection{Exact negative-cycle cancellation}
An optimal integral circulation is reached by cancelling negative cycles in the residual network, and its optimality is certified by potentials.

For an arc $u\to v$ of cost $c_{\mathrm{res}}(u,v)$, flow $f$, lower bound
$\underline f$ and upper bound $\overline f$, the residual network contains a forward arc $u\to v$ of the same cost and
capacity $\overline f-f$ when this capacity is positive, and a reverse arc
$v\to u$ of cost $c_{\mathrm{res}}(v,u)=-c_{\mathrm{res}}(u,v)$ and capacity
$f-\underline f$ when that capacity is positive.

If a directed residual cycle has negative total cost, augment around it
by the smallest residual capacity on that cycle. Capacities and flows are
integers, so this amount is a positive integer and the new circulation
remains integral. Conservation holds because each vertex on the cycle
receives and sends the same amount. Bounds hold by the bottleneck choice.
The objective decreases by the augmentation amount times the negative
cycle cost, and therefore decreases strictly.

There are only finitely many integral flows between the fixed integer
bounds. Strict decrease prevents repetition, so repeated cancellation
terminates. This finite argument does not claim a polynomial bound on the
number of cancellations. The implementation is intended for audited small
instances; a faster standard min-cost-flow implementation may be used for
larger rational instances without changing the mathematical construction.

At termination there is no negative residual cycle. To prove global
optimality, compare with any other feasible circulation. Its difference
from the current circulation can be represented as a nonnegative residual
flow: use forward residual directions where the alternative flow is larger
and reverse directions where it is smaller. These differences obey
the residual capacities: an increase from $f$ to a feasible
$f'\le\overline f$ is at most $\overline f-f$, and a decrease
to $f'\ge\underline f$ is at most $f-\underline f$.
This residual flow has zero
divergence, where divergence means outgoing flow minus incoming flow: both original circulations have zero divergence, and reversing
a negative difference turns it into an equal positive flow in the reverse
direction. If it is not identically zero, choose a positive residual-flow
arc and follow positive arcs. On reaching a vertex by a positive arc,
zero divergence implies that some outgoing arc has positive flow.
Since there are finitely many vertices, a vertex eventually repeats.
The portion between its first two occurrences contains a directed cycle
of positive-flow arcs. Subtract the smallest flow on that cycle from
all its arcs. Divergence remains zero, flows stay nonnegative, and at
least one formerly positive arc becomes zero. Repeating this operation
therefore stops after finitely many steps and decomposes the original
residual flow into nonnegative multiples of directed cycles. If the
alternative had smaller objective, the weighted sum of their cycle costs
would be negative, so at least one cycle would have negative cost. This
contradicts termination. The returned circulation is therefore globally
optimal among real feasible circulations as well as integral ones.

The program finds negative cycles with Bellman--Ford initialized with zero
distance at every vertex, equivalent to adjoining a zero-cost super-source.
When no negative cycle remains, it returns potentials $\varpi$ satisfying
\[
 c_{\mathrm{res}}(u,v)+\varpi(u)-\varpi(v)\ge0
\]
for every residual arc. To justify the existence of these potentials, attach a new vertex with
a zero-cost arc to every original vertex. If no negative cycle exists,
every directed walk can have its repeated-vertex cycles removed without
increasing its cost. A minimum-cost walk from the new vertex to an
original vertex can therefore be chosen to be a simple path. There are
finitely many such paths and at least one, namely the direct new arc,
so their minimum cost $\varpi(v)$ is finite and attained. Extending a minimum
path to $u$ by the residual arc $u\to v$ gives
$\varpi(v)\le \varpi(u)+c_{\mathrm{res}}(u,v)$, which is precisely the displayed inequality.
Conversely, summing those inequalities around a directed cycle cancels
all potentials and proves that its total cost is nonnegative.
These inequalities, flow conservation and the
integer bounds are checked exactly and form an additional independently
checkable optimality witness. The negative-cycle optimality argument
above shows why a feasible circulation with this witness is a global
minimum.

\subsection{Certificate normalization and output}
The relation returned by the circulation satisfies the same energy budget as the integral cover of Lemma~\ref{lem:p2-edge-cover}, and therefore the same interleaving certificate.

The fractional cover $z_{ij}=\min(1,K_{ij}/m_L)$ is feasible and has raw
profile cost at most $F_q(K)/m_L$. Indeed, if $K_{ij}/m_L\ge1$ at any incident edge then that capped
variable already covers the corresponding required vertex; otherwise
the uncapped incident sum is at least one. Moreover,
$\sum_{ij}\widehat{\mathfrak a}_{ij}z_{ij}\le m_L^{-1}\sum_{ij}K_{ij}\widehat{\mathfrak a}_{ij}
=F_q(K)/m_L$. Minimum-cost cover integrality was proved in
Lemma~\ref{lem:p2-edge-cover}; the optimal circulation realizes the
same integral minimum. Therefore the returned relation satisfies
\[
 m_L\sum_{(i,j)\in R}\widehat{\mathfrak a}_{ij}\le F_q(K),\qquad
 m_L^2\rho^q\le F_q(K).
\]
For the second inequality, apply the normalized pair estimates to
$\pi=K/M$. Its profile is $\widehat{\mathfrak a}_{ij}/M$ and its leaf floor is $m_L/M$;
multiplying the estimates by $M$ gives
$m_L|U_{ik}-V_{j\ell}|^q\le \widehat{\mathfrak a}_{ij}+\widehat{\mathfrak a}_{k\ell}$ for distinct
selected edges and the stronger
$m_L|U_{ii}-V_{jj}|^q\le \widehat{\mathfrak a}_{ij}$ for a repeated edge. In either
case the right-hand side is at most the total selected profile cost
$F_q(K)/m_L$. Maximizing over the finite nonempty relation and
multiplying by $m_L$ proves $m_L^2\rho^q\le F_q(K)$. The routine also
checks the kernel inequalities and that every labeled point has a labeled
leaf below it, expressed as $U_{ia}=U_{ii}$ for some designated leaf $a$. This
equality is equivalent to $a\preceq i$: one implication follows
from $i\vee a=i$, and the other follows because an ancestor of
$i$ with the same height as $i$ must equal $i$ by strict height
increase.

The output contains the relation, its rational distortion, raw profiles,
raw energy, actual minimum leaf mass, flow and residual-potential witness,
and the number of cancellations. It can be passed to the explicit
construction in Lemma~\ref{lem:p2-relation-interleaving}. The comparison is valid for
arbitrary real $q>0$; the integer-$q$ restriction is a feature of this exact
rational implementation, not of the comparison result.

\section{Sharpness with positive mass at every critical vertex}
\label{sec:p2-critical-sharp}

The ray examples establish the sharp constant with arbitrary interior
labels. We now prove the same sharpness in families where the labels are
exactly the critical vertices and every critical vertex has positive mass.
The constructions retain distinct critical heights, positive edge lengths,
and a bounded common critical-value span, by which we mean the
closed interval from the smallest to the largest critical value,
not the finite set of attained vertex values itself. We give stars at every
critical-vertex count $N\ge3$ and reduced binary trees at every odd count
$N\ge3$.

\subsection{A protected young leaf}
The extremal families below share one feature: a single leaf, born after all other leaves and before every merge, changes its birth height.

Start with a finite rooted combinatorial tree with at least two leaves and
no vertex with exactly one child. Its critical vertices are its leaves and
branching vertices, including its finite root. Attach the unbounded upward
ancestral ray at the root. Let $b$ be a distinguished leaf, and assign
source heights satisfying
\begin{equation}
 \begin{gathered}
 h_T(b)=1,\qquad
 h_T(a)\le0\quad(a\ne b\text{ a leaf}),\\
 h_T(v)\ge2\quad(v\text{ a branching vertex}).
 \end{gathered}
 \label{eq:p2-protected-height-pattern}
\end{equation}
The heights are required to increase strictly along every edge. Fix
$0<\delta<1/2$. Define the target tree on the same combinatorial tree by
\[
 h_G(b')=1+\delta,
 \qquad h_G(v')=h_T(v)\quad(v\ne b).
\]
Primes indicate the natural identification of critical vertices.
This assignment remains valid: the parent of $b$ has height at least two,
whereas $1+\delta<3/2<2$. All other edge inequalities are unchanged.
On the common finite abstract graph, extend both assignments linearly
along each edge. The common-mesh realization below proves that their merge
trees are precisely the stated trees with their upward rays.

Let $L_T=L(T)$ and $L_G=L(G)$ be the leaf sets. For their cophenetic matrices write
$U_{ik}=h_T(i\vee k)$ and $V_{j\ell}=h_G(j\vee\ell)$; the same notation
will later be used for the full critical-vertex matrices. The distinction
causes no ambiguity, because the leaf matrices are their restrictions.

\begin{proposition}[Exact interleaving separation]
\label{prop:p2-protected-critical-di}
For every tree satisfying \eqref{eq:p2-protected-height-pattern},
\[
 d_I(T,G)=\delta.
\]
\end{proposition}

\begin{proof}
We apply the exact finite leaf-map formula. Recall its terms explicitly.
For index maps $\sigma:L_T\to L_G$ and $\tau:L_G\to L_T$, the quantity
$E(\sigma,\tau)$ is the maximum of zero and the following six collections:
\begin{align*}
 &h_G(\sigma(i))-h_T(i),
       &&i\in L_T,\\
 &h_T(\tau(j))-h_G(j),
       &&j\in L_G,\\
 &V_{\sigma(i),\sigma(k)}-U_{ik},
       &&i,k\in L_T,\\
 &U_{\tau(j),\tau(\ell)}-V_{j\ell},
       &&j,\ell\in L_G,\\
 &\tfrac12\bigl(U_{i,\tau(\sigma(i))}-h_T(i)\bigr),
       &&i\in L_T,\\
 &\tfrac12\bigl(V_{j,\sigma(\tau(j))}-h_G(j)\bigr),
       &&j\in L_G.
\end{align*}
Theorem~\ref{thm:p2-exact-leaf-maps} proves
$d_I(T,G)=\min_{\sigma,\tau}E(\sigma,\tau)$, including the construction of
continuous interleaving maps on the complete trees and rays.

\emph{Upper bound.} Let $\sigma_0(i)=i'$ and $\tau_0(j')=j$ be the natural identity index maps. Two distinct leaves have a
branching vertex as their LCA, and every branching height is unchanged, so $V_{i'k'}=U_{ik}$ unless $i=k=b$. The six collections are
\begin{align*}
 h_G(\sigma_0(i))-h_T(i)&=h_G(i')-h_T(i)=\delta\,\mathbf1_{\{i=b\}},
 &h_T(\tau_0(j'))-h_G(j')&=-\delta\,\mathbf1_{\{j=b\}},\\
 V_{\sigma_0(i),\sigma_0(k)}-U_{ik}&=V_{i'k'}-U_{ik}=\delta\,\mathbf1_{\{i=k=b\}},
 &U_{\tau_0(j'),\tau_0(\ell')}-V_{j'\ell'}&=-\delta\,\mathbf1_{\{j=\ell=b\}},\\
 \tfrac12\bigl(U_{i,\tau_0(\sigma_0(i))}-h_T(i)\bigr)&=\tfrac12\bigl(U_{ii}-h_T(i)\bigr)=0,
 &\tfrac12\bigl(V_{j',\sigma_0(\tau_0(j'))}-h_G(j')\bigr)&=0 .
\end{align*}
Consequently $E(\sigma_0,\tau_0)=\max\{0,\delta,-\delta\}=\delta$ and $d_I(T,G)\le\delta$.

\emph{Lower bound.} Consider an arbitrary pair $(\sigma,\tau)$. If
$\sigma(b)=b'$, its forward height term is
$h_G(b')-h_T(b)=\delta$, so $E\ge\delta$.

Suppose instead that $\sigma(b)=\bar a'$, where $\bar a'$ is an old target leaf.
Its height satisfies $h_G(\bar a')\le0$. There are exactly two possibilities
for $\tau(\bar a')$:
\begin{itemize}
\item If $\tau(\bar a')=b$, the reverse height term is
  $h_T(b)-h_G(\bar a')=1-h_G(\bar a')\ge1>\delta$.
\item If $\tau(\bar a')=a$ for an old source leaf $a\ne b$, then $a\vee b$
  is a branching vertex: the two distinct leaves lie below different
  children of their first common ancestor. Its source height is at least two, so the source
  composition term at $b$ is
  \[
   \frac12\bigl(U_{b,\tau(\sigma(b))}-h_T(b)\bigr)
   =\frac12\bigl(h_T(b\vee a)-1\bigr)
   \ge\frac12>\delta.
  \]
\end{itemize}
These cases exhaust $\sigma(b)$ and the relevant value of $\tau$; no
assumption about the images of the other leaves is needed. Every pair of
index maps therefore has $E\ge\delta$. Taking its finite minimum proves
$d_I\ge\delta$, and the identity index maps attain the minimum.
\end{proof}

\subsection{The exact global network loss with all critical masses positive}
With every critical vertex sampled and weighted, the transport side of the protected-leaf family is still computed exactly.

Now sample every critical vertex and no additional points. Give the source
and target the same probability vector $(p_v)$ under their natural
identification, with $p_v>0$ for every critical vertex. The vector is
otherwise arbitrary. In particular, branching vertices, including the root,
have strictly positive probability.

Let $U,V$ now denote the full critical-vertex LCA matrices. Their
combinatorial LCA indices agree. A leaf $b$ can be the LCA of two critical
vertices only when both vertices are $b$ itself, because it has no proper
descendants. Hence
\begin{equation}
 V_{v',w'}=U_{vw}\quad\text{unless }v=w=b,
 \qquad V_{b'b'}-U_{bb}=\delta.
 \label{eq:p2-critical-one-entry}
\end{equation}
Every target kernel value is a height of a target critical vertex. Therefore
it belongs to
\begin{equation}
 (-\infty,0]\ \cup\ \{1+\delta\}\ \cup\ [2,\infty).
 \label{eq:p2-critical-gap}
\end{equation}
The sampling restriction to critical vertices is used here: no extra
interior label with height close to one has been inserted.

Let $\varphi:[0,\infty)\to[0,\infty)$ be nondecreasing and finite-valued,
with $\varphi(0)=0$. It need not be continuous or convex. For a coupling
$\pi$ of the two copies of $(p_v)$ define
\[
 C_\varphi(\pi)
 =\sum_{i,j,k,\ell}\pi_{ij}\pi_{k\ell}
                      \varphi(|U_{ik}-V_{j\ell}|).
\]

\begin{proposition}[Exact loss for a fully supported critical-vertex network]
\label{prop:p2-critical-sharp-loss}
For the protected-leaf family,
\begin{equation}
 \min_{\pi\in\Pi(p,p)}C_\varphi(\pi)=p_b^2\varphi(\delta).
 \label{eq:p2-critical-sharp-loss}
\end{equation}
The identity coupling is a global minimizer.
\end{proposition}

\begin{proof}
For every target pair $(j,\ell)$, \eqref{eq:p2-critical-gap} implies
$|1-V_{j\ell}|\ge\delta$: values at most zero are at distance at least
one, the value $1+\delta$ is at distance $\delta$, and values at least
two are at distance at least one. Retain in the nonnegative sum only the
terms for which both source indices equal $b$. Monotonicity of $\varphi$
gives, for every coupling,
\begin{align*}
 C_\varphi(\pi)
 &\ge \sum_{j,\ell}\pi_{bj}\pi_{b\ell}\varphi(|1-V_{j\ell}|)\\
 &\ge \varphi(\delta)\sum_{j,\ell}\pi_{bj}\pi_{b\ell}\\
 &=\varphi(\delta)\left(\sum_j\pi_{bj}\right)^2
   =p_b^2\varphi(\delta).
\end{align*}
The last equality uses the source marginal constraint; it does not assume
anything about individual coupling entries or their sizes.

For the identity coupling $\pi_{v,v'}=p_v$, all compared entries have zero
discrepancy except the protected diagonal in
\eqref{eq:p2-critical-one-entry}. Its product mass is $p_b^2$ and its
discrepancy is $\delta$. Because $\varphi(0)=0$, the identity loss is exactly
$p_b^2\varphi(\delta)$. It attains the lower bound.
\end{proof}

For every finite $q>0$, taking $\varphi(t)=t^q$ and the factor-$1/2$
convention yields
\begin{equation}
 \operatorname{GW}_q(T,G)=\frac\delta2p_b^{2/q},
 \qquad d_I(T,G)=\delta.
 \label{eq:p2-critical-power}
\end{equation}
The notation for $0<q<1$ refers to the power-distortion functional without
asserting metric axioms. For infinity, the identity support has maximal
discrepancy $\delta$. Every other coupling has some positive entry in the
source row $b$; comparing this entry with itself, or any two positive entries
of that row, gives discrepancy at least $\delta$ by
\eqref{eq:p2-critical-gap}. Hence
$\operatorname{GW}_\infty=\delta/2$ as well.

\subsection{Stars at every critical-vertex count of at least three}
Stars realize the protected-leaf pattern with any number $N\ge3$ of critical vertices.

Fix an integer $N\ge3$. Take a star with one root $v_1$ and $N-1$ leaves:
the protected leaf $b$ and old leaves $a_1,\ldots,a_{N-2}$. Assign
\[
 h_T(v_1)=2,\qquad h_T(b)=1,\qquad
 h_T(a_r)=-1+\frac{r-1}{N-2}\quad(1\le r\le N-2).
\]
Every old leaf lies in $[-1,0)$, because the largest of these values is
$-1/(N-2)$. They are distinct, and none equals either one or two. The
root has at least two children. There are no vertices with exactly one
child and no extra subdivision labels. Thus the critical vertices are
exactly the $N-1$ leaves and the root, for a total of $N$.

All edge heights increase strictly, all critical heights are distinct,
and the hypotheses of \eqref{eq:p2-protected-height-pattern} hold.
Changing only $b$ to height $1+\delta$ preserves these facts. The minimum
critical height is $-1$ in both trees, and the maximum is two in both,
independently of $N$.

\subsection{Reduced binary trees at every odd count of at least three}
Combs realize the same pattern by reduced binary trees, which have an odd number of critical vertices.

Write $N=2n-1$ with $n\ge2$. Use leaves
$b,a_1,\ldots,a_{n-1}$, with
\[
 h_T(b)=1,\qquad
 h_T(a_r)=-1+\frac{r-1}{n-1}\quad(1\le r\le n-1).
\]
Start with a cherry whose leaves are $a_1,b$ and whose parent $v_1$ has
height two. If $n=2$, this is the entire finite tree, with root $v_1$.

If $n\ge3$, for each $r=2,\ldots,n-1$ introduce a new parent $v_r$ whose
two children are the previous parent $v_{r-1}$ and the old leaf $a_r$.
Give it height
\[
 h_T(v_r)=3+\frac{r-1}{n-2}.
\]
These additional internal heights increase strictly with $r$, lie in
$(3,4]$, and end at height four. They are distinct from the height-two
cherry and from every leaf height. Each new edge has positive height
length: the previous parent has smaller height, and the attached old
leaf has negative height.

The tree has $n$ leaves and $n-1$ branching vertices, hence $2n-1=N$
critical vertices. Every branching vertex has exactly two children;
there are no finite vertices with exactly one child. The tree is therefore
reduced and binary. It satisfies
\eqref{eq:p2-protected-height-pattern}, has distinct critical values, and
remains so after the protected-leaf perturbation.

For $n=2$ the common critical-value span is $[-1,2]$. For every $n\ge3$,
equivalently every odd $N\ge5$, the common critical-value span is exactly
$[-1,4]$, independent of $N$.

\subsection{Realization on the original common finite connected mesh}
\label{subsec:p2-original-mesh}
The abstract trees above are merge trees of functions on one common simplicial mesh whose vertices are exactly the critical vertices; this places the examples in the setting of Li et al.\ and of Pegoraro and Secchi.

Let $X$ be the finite rooted tree itself, before adjoining the ancestral
ray, regarded as a one-dimensional simplicial complex. A finite abstract
tree has a geometric realization as a finite connected graph; an explicit geometric realization places its $N$ vertices at the standard
basis vectors of $\mathbb R^N$ and represents each edge by their line segment.
Two such segments have disjoint relative interiors: a point in the interior
has positive coordinates exactly at the two endpoints, which identifies
that edge. Their only possible intersections are shared endpoint vertices.
Thus this is a finite connected geometric simplicial mesh. Its original vertex set is exactly the set of
critical vertices already constructed. No extra mesh or subdivision
vertices are introduced.

Define $f,g:X\to\mathbb R$ by the source and target vertex assignments,
extended affinely along every edge. Both functions increase strictly toward
the root. They differ at the single mesh vertex $b$; their affine
extensions differ along its incident edge. We verify directly that the
merge trees of these functions recover the desired height trees.

For any two points $x,y\in X$, write $[x,y]$ for their unique
geometric path in the tree graph, and let $x\vee y$ be their least
common ancestor in the rooted graph. The unique path from $x$ to $y$ first rises toward
$x\vee y$ and then descends toward $y$. Strict increase of $f$ toward
the root gives
\[
 \max_{z\in[x,y]}f(z)=f(x\vee y).
\]
For a level $t$, the two points lie in the same connected component of
$X_t=f^{-1}(( -\infty,t])$ if and only if
\begin{equation}
 f(x\vee y)\le t.
 \label{eq:p2-mesh-components}
\end{equation}
For the reverse implication, the displayed path maximum shows that the
whole path $[x,y]$ lies in $X_t$, so it connects them there. For the forward
implication, a connected subset of a tree containing $x,y$ must contain
their unique path. To justify that fact, removing any point in the interior
of $[x,y]$ separates $x$ from $y$ in the tree; a connected set containing
both cannot omit the separating point. Thus a component of $X_t$
containing both points contains their entire path, including $x\vee y$,
which proves \eqref{eq:p2-mesh-components}. The identical argument applies
to $g$.

An explicit model of the upward-extended merge tree of $f$ is the quotient
of pairs $(x,t)$ with $x\in X$ and $t\ge f(x)$, where
$(x,t)\sim(y,t)$ when $x,y$ lie in the same component of $X_t$.
Identify each point $x\in X$ with the point at the same affine
edge parameter in the source height realization; by construction its
height is $h_T(x)=f(x)$. Send the class of $(x,t)$ to the ancestor
of this point at height $t$ in the
height tree $T$ with its ancestral ray. Equation
\eqref{eq:p2-mesh-components} says exactly that two representatives at
height $t$ have the same ancestor if and only if they belong to the same
quotient class. The map is therefore well-defined and injective at every
height, and classes at different heights cannot map to the same point.
It is surjective: a finite-tree point $z$ of height $t$ is the image of
$(z,t)$, while a point on the added ray is the image of $(z_{\mathrm r},t)$,
where $z_{\mathrm r}$ is the finite root.

This identification also preserves the complete tree structure and metric.
For classes represented by $(x,t)$ and $(y,u)$, their first common component
appears at height
\[
 \max\{t,u,f(x\vee y)\},
\]
by \eqref{eq:p2-mesh-components}. This is also the LCA height of their
two image ancestors. The tree path distance is twice that LCA height minus
$t+u$ in both constructions. Hence the identification is height preserving
and isometric; in particular it is an isomorphism of merge trees. Repeating
the argument with $g$ identifies its merge tree with $G$.

Under these identifications, the quotient label of an original vertex
$v\in X$ is exactly the critical vertex $v$ of $T$, or its counterpart
$v'$ of $G$. The two mesh-induced LCA matrices are therefore exactly
$U$ and $V$ used above. Equivalently, their entries are the minimax path
heights on the original mesh; uniqueness of the tree path makes those
heights $f(v\vee w)$ and $g(v\vee w)$.

Uniform weights on all original mesh vertices are exactly the uniform
critical-vertex probabilities above. Likewise, the shared balanced vector
with weight $t_N^2$ at $b$ and $t_N$ at every other original vertex is a
valid probability vector for both functions on that same mesh. No change
of the sampled vertex set, duplicated labels, or auxiliary zero-mass
vertices is needed.

This verifies the common finite connected simplicial-mesh setting used in
the LCA network representation of Li et al.~\cite{li2025}, Appendix~A.
In particular, the uniform $q=1$ subfamily lies in the setting discussed
by Pegoraro--Secchi, Remark~7~\cite{pegoraroSecchi2026}. The non-domination
conclusions below therefore concern functions on their original common
mesh, as well as the corresponding abstract merge trees. They support
the conjectured absence of inverse domination; they do not reverse the
direction of that conjecture.

\subsection{The same sharp binary family on a fixed interval}
\label{sec:p2-interval-realization}

The reduced binary examples can be realized by piecewise-linear functions
on the single domain $[0,1]$, with exactly the same critical labels and
probabilities. The domain does not change as the number of labels grows.
For each label count, the source and target functions use the same mesh;
the mesh itself has more vertices when the label count increases.
For any piecewise-linear function $f$ considered here, $T_f$ denotes
its upward-extended merge tree: points at height $t$ correspond to
nonempty connected components of $f^{-1}(( -\infty,t])$, with ancestor
order given by inclusion as $t$ increases. This is the quotient model
verified in Section~\ref{subsec:p2-original-mesh}. When using interval
coordinates, $[x,y]$ means the closed segment between $x$ and $y$
regardless of their order, namely $[\min(x,y),\max(x,y)]$.

\subsubsection{The common interval mesh and its vertex values}
The mesh and the two vertex assignments are fixed first.

Fix $n\ge2$, put $N=2n-1$, and place vertices at
\[
 x_k=\frac{k}{N-1},\qquad 0\le k\le N-1.
\]
Label the first vertex by $b$, followed, in increasing interval order,
by the pairs $(v_s,a_s)$ for $s=1,\ldots,n-1$.
Thus $b$ is at $x_0$, $v_s$ is at $x_{2s-1}$, and $a_s$ is at
$x_{2s}$ for $1\le s\le n-1$. These are all the mesh vertices; no
additional vertices are inserted.

Define a function $f_N$ on those vertices by
\begin{align}
 f_N(b)&=1,\qquad f_N(v_1)=2,\label{eq:p2-interval-values}\\
 f_N(a_s)&=-1+\frac{s-1}{n-1},
       &&1\le s\le n-1,\nonumber\\
 f_N(v_s)&=3+\frac{s-1}{n-2},
       &&2\le s\le n-1\quad(n\ge3).\nonumber
\end{align}
The last line is absent when $n=2$. Extend these values affinely along
every interval edge. Fix $0<\delta<1/2$ and define $g_N$ on the same
mesh by changing only
\[
 g_N(b)=1+\delta,
 \qquad g_N(z)=f_N(z)\quad\text{at every other mesh vertex }z,
\]
again extending affinely along every edge. The functions differ on the
first mesh edge as well as at its endpoint $b$, but on no other edge.

The old leaf values belong to $[-1,0)$ and are distinct. All peak values
are at least two and increase strictly with their indices.
The protected value is less than $3/2$ in both functions. Consequently
each edge joins a strict low value to a strict high value and has a
nonzero slope. The endpoints $b,a_{n-1}$ are strict one-sided local
minima, every other $a_s$ is a strict local minimum, and every $v_s$ is
a strict local maximum. All vertex values are distinct, for each function
separately.

Let $T_N$ be the canonical comb whose first branching vertex $v_1$ joins
$b$ and $a_1$, and whose branching vertex $v_s$, for $s\ge2$, joins
$v_{s-1}$ and $a_s$. Give these vertices the heights in
\eqref{eq:p2-interval-values} and attach the unbounded ancestral ray at
$v_{n-1}$. Let $G_N$ be the corresponding height tree with only the
height of $b$ increased by $\delta$.

\begin{proposition}[Exact interval realization with all original labels]
\label{thm:p2-interval-realization}
The upward-extended merge trees of $f_N$ and $g_N$ are height-preserving
isometric copies of $T_N$ and $G_N$, respectively. The quotient label of
each original interval vertex is exactly the correspondingly named
critical vertex of the comb. In particular, the labels are precisely
the $N$ critical vertices, with no identifications, missing leaves, or
auxiliary vertices.

Under the natural identification by vertex names, all entries of the
mesh-induced LCA matrices agree with the full critical-vertex LCA matrices
of the combs, including entries involving internal vertices. This holds
for the source and target simultaneously on their common interval mesh.
\end{proposition}

\begin{proof}
Throughout the proof a \emph{vertex} is one of the $N$ mesh vertices, a \emph{peak} is one of $v_1,\ldots,v_{n-1}$, a \emph{minimum leaf} is one of $b,a_1,\ldots,a_{n-1}$, and $[z,z']$ denotes the closed segment of $[0,1]$ between the positions of two vertices or points $z,z'$. The vertex-pair calculation is proved first (Steps~1 and~2), and the continuous merge trees are identified afterwards (Steps~3 to~6).

\paragraph{Step 1: the order of the vertex values.}
By \eqref{eq:p2-interval-values} and the definition of $g_N$,
\begin{gather*}
 -1\le f_N(a_r)=-1+\frac{r-1}{n-1}<0\quad(1\le r\le n-1),\qquad
 f_N(b)=1<g_N(b)=1+\delta<\tfrac32,\\
 f_N(v_1)=2,\qquad f_N(v_r)=3+\frac{r-1}{n-2}\in(3,4]\quad(n\ge3,\ 2\le r\le n-1),
\end{gather*}
and $g_N=f_N$ at every vertex other than $b$. Hence, for each of the two functions,
\begin{equation}
 \begin{gathered}
 \text{every value at a minimum leaf}<\tfrac32<2=f_N(v_1),\\
 f_N(v_r)<f_N(v_s)\qquad(1\le r<s\le n-1).
 \end{gathered}
 \label{eq:p2-interval-order}
\end{equation}
and the values at the minimum leaves are pairwise distinct. Both functions are affine on each mesh edge, so on an edge they lie between the two endpoint values. Consequently, for vertices $z,z'$ with $z$ to the left of $z'$,
\begin{equation}
 \max_{x\in[z,z']}f_N(x)=\max\{f_N(y):y\text{ a vertex in }[z,z']\},
 \label{eq:p2-interval-vertex-max}
\end{equation}
and likewise for $g_N$.

\paragraph{Step 2: the maximum on every path between original vertices.}
Take distinct vertices $z,z'$ with $z$ to the left of $z'$. The right-hand vertex is either $v_s$ or $a_s$ for a unique $1\le s\le n-1$. The segment $[z,z']$ contains $v_s$: if $z'=v_s$, it is the right endpoint; if $z'=a_s$, the immediately preceding vertex is $v_s$, and $z\ne z'$ lies at or to the left of $v_s$. Every peak in $[z,z']$ is some $v_r$ with $r\le s$, because the peaks $v_r$ with $r>s$ lie to the right of $a_s$. By \eqref{eq:p2-interval-vertex-max} and \eqref{eq:p2-interval-order},
\begin{equation}
 \max_{x\in[z,z']}f_N(x)=f_N(v_s),\qquad
 \max_{x\in[z,z']}g_N(x)=g_N(v_s)=f_N(v_s).
 \label{eq:p2-interval-path-maximum}
\end{equation}
The same right-hand-index rule describes the LCA in the canonical comb. By induction on $s$, from the definition of the comb ($v_1$ joins $b$ and $a_1$, and, for $s\ge2$, $v_s$ joins $v_{s-1}$ and $a_s$),
\[
 \{\text{vertices }y\preceq v_s\}=\{b\}\cup\{v_r,a_r:1\le r\le s\},
\]
which is the set of vertices at or to the left of $a_s$ in the interval order. If $z'=v_s$, then $z\preceq v_s$ and $z\vee z'=v_s$. If $z'=a_s$, then $z$ is either $v_s$ itself or lies in the child subtree of $v_s$ that does not contain $a_s$, namely $\{b\}$ when $s=1$ and the subtree rooted at $v_{s-1}$ when $s\ge2$; again $z\vee z'=v_s$. Since $h_{T_N}(v_s)=f_N(v_s)$ and $h_{G_N}(v_s)=g_N(v_s)$, \eqref{eq:p2-interval-path-maximum} reads
\[
 \max_{x\in[z,z']}f_N(x)=h_{T_N}(z\vee z'),\qquad
 \max_{x\in[z,z']}g_N(x)=h_{G_N}(z\vee z')
\]
for every pair of distinct vertices, not only for pairs of leaves. For a repeated vertex $z=z'$ the path is the singleton $\{z\}$, and
\[
 \max_{x\in\{z\}}f_N(x)=f_N(z)=h_{T_N}(z),\qquad\max_{x\in\{z\}}g_N(x)=g_N(z)=h_{G_N}(z),
\]
which are the diagonal LCA entries. In particular, the two full matrices differ only in the protected diagonal entry $(b,b)$, equal to $1$ for $f_N$ and to $1+\delta$ for $g_N$.

\paragraph{Step 3: sublevel components and their leaves.}
For $t\in\mathbb R$, put
\[
 X_t=\{x\in[0,1]:f_N(x)\le t\}.
\]
Two points $x,y\in[0,1]$, not necessarily vertices, are in the same component of $X_t$ if and only if
\begin{equation}
 \max_{z\in[\min(x,y),\max(x,y)]}f_N(z)\le t.
 \label{eq:p2-interval-components}
\end{equation}
Indeed, if this maximum is at most $t$, the intervening interval is a path inside $X_t$. Conversely, every connected subset of the real interval containing $x,y$ contains every point between them; hence a component containing both contains their entire intervening interval.

Each nonempty component of $X_t$ contains at least one minimum leaf. To see this directly, $X_t$ is a finite union of closed intervals and singleton points, since the function is affine on finitely many edges. A component is compact, so the function attains its minimum there. A minimum cannot lie strictly inside an edge, because every edge has nonzero slope by \eqref{eq:p2-interval-order}: moving a small distance in the decreasing direction stays in $X_t$ and lowers the value. It cannot be a peak either, because a small move along either incident edge lowers the value and stays in the same component. Therefore a minimum is attained at a minimum leaf. This also covers a component born as a singleton at its minimum value.

\paragraph{Step 4: an explicit identification of the whole component tree.}
Represent a point of the upward-extended merge tree of $f_N$ by a pair $(\Omega,t)$, where $\Omega$ is a nonempty component of $X_t$. The ancestor relation is component inclusion at increasing levels. Choose any minimum leaf $\ell$ contained in $\Omega$ and put
\[
 \Phi(\Omega,t)=\anc_{T_N}(\ell,t),
\]
the ancestor of the corresponding leaf of $T_N$ at height $t$, which exists since $h_{T_N}(\ell)=f_N(\ell)\le t$.

\emph{The map is well defined.} If $\ell,\ell'$ are minimum leaves in $\Omega$, then \eqref{eq:p2-interval-components} and Step~2 give
\[
 h_{T_N}(\ell\vee \ell')=\max_{x\in[\ell,\ell']}f_N(x)\le t,
\]
so $\anc_{T_N}(\ell,t)=\anc_{T_N}(\ell',t)$ by Lemma~\ref{lem:p2-common-height}(3).

\emph{The map is injective.} By construction $h_{T_N}(\Phi(\Omega,t))=t$, so two classes with the same image have the same level. Let $\Phi(\Omega,t)=\Phi(\Omega',t)$ and choose minimum leaves $\ell\in \Omega$, $\ell'\in \Omega'$. The common image is a common ancestor of $\ell$ and $\ell'$ at height $t$, so by Lemma~\ref{lem:p2-common-height}(2) and Step~2,
\[
 \max_{x\in[\ell,\ell']}f_N(x)=h_{T_N}(\ell\vee \ell')\le t .
\]
By \eqref{eq:p2-interval-components} the two leaves lie in the same component of $X_t$, that is, $\Omega=\Omega'$.

\emph{The map is surjective.} Every point $w$ of $T_N$, including every point of its unbounded ray, has a descendant leaf $\ell$. With $t=h_{T_N}(w)\ge f_N(\ell)$, the leaf $\ell$ lies in $X_t$, and if $\Omega$ is its component, then $\Phi(\Omega,t)=\anc_{T_N}(\ell,t)=w$ by Lemma~\ref{lem:p2-common-height}(1).

\emph{The map and its inverse preserve the ancestor order.} If $\Omega\subseteq \Omega'$ at levels $t\le u$, a minimum leaf $\ell$ of $\Omega$ can be used for both classes, and
\[
 \Phi(\Omega,t)=\anc_{T_N}(\ell,t)\preceq\anc_{T_N}(\ell,u)=\Phi(\Omega',u).
\]
Conversely, suppose $\Phi(\Omega,t)\preceq\Phi(\Omega',u)$. Their heights give $t\le u$. Choose minimum leaves $\ell\in \Omega$ and $\ell'\in \Omega'$. Then $\Phi(\Omega',u)$ is an ancestor of $\ell$ and of $\ell'$ at height $u$, so $h_{T_N}(\ell\vee \ell')\le u$, and by Step~2 and \eqref{eq:p2-interval-components} both leaves lie in the component $\Omega'$ of $X_u$. The connected set $\Omega$ lies in $X_t\subseteq X_u$ and meets $\Omega'$ at $\ell$, hence is contained in $\Omega'$.

\emph{The map preserves the metric.} For classes $(\Omega,t)$ and $(\Omega',u)$, choose minimum leaves $\ell\in \Omega$ and $\ell'\in \Omega'$, and put
\[
 t_*=\max\{t,\,u,\,h_{T_N}(\ell\vee \ell')\}.
\]
A common ancestor class of $(\Omega,t)$ and $(\Omega',u)$ has a level at least $t$ and at least $u$, and its component contains $\ell$ and $\ell'$; by \eqref{eq:p2-interval-components} and Step~2 its level is at least $h_{T_N}(\ell\vee \ell')$. At the level $t_*$ the two leaves are connected, and the connected sets $\Omega,\Omega'\subseteq X_{t_*}$ lie in the component that contains them. Thus $t_*$ is the level of the least common ancestor class. In $T_N$, the ancestors of $\Phi(\Omega,t)$ are the points $\anc_{T_N}(\ell,t')$ with $t'\ge t$, those of $\Phi(\Omega',u)$ are the points $\anc_{T_N}(\ell',t')$ with $t'\ge u$, and by Lemma~\ref{lem:p2-common-height}(2)--(3) a point of the first family equals a point of the second if and only if both have the same height $t'\ge h_{T_N}(\ell\vee \ell')$. Therefore
\[
 h_{T_N}\bigl(\Phi(\Omega,t)\vee\Phi(\Omega',u)\bigr)=t_*,
 \qquad
 d_{T_N}\bigl(\Phi(\Omega,t),\Phi(\Omega',u)\bigr)=2t_*-t-u ,
\]
which is also the path distance between the two classes in the component tree. Hence $\Phi$ is a height-preserving isometry and an isomorphism of the ancestor order.

\paragraph{Step 5: the target function.}
The argument of Steps~3 and~4 used only the following inputs: each edge has nonzero slope, the local minima are the named minimum leaves, and the vertex path maxima equal the LCA heights of the corresponding comb. By \eqref{eq:p2-interval-order} and Step~2, each of them holds for $g_N$ and $G_N$ as well; in particular the off-diagonal path rule is unchanged, and the diagonal entry at $b$ is the increased birth height $1+\delta$ of $G_N$. The same component-to-ancestor construction, with $X_t$ replaced by $\{x:g_N(x)\le t\}$ and $T_N$ by $G_N$, therefore gives a height-preserving order isomorphism and isometry from the merge tree of $g_N$ to $G_N$.

\paragraph{Step 6: identification of every original label and every event.}
At the value of a minimum leaf, the component containing that vertex is newly born there: both neighboring values are larger, or the single neighboring value is larger at an endpoint. Thus the quotient labels of $b$ and of each $a_s$ are exactly the corresponding leaves, $\Phi(\{b\},f_N(b))=b$ and $\Phi(\{a_s\},f_N(a_s))=a_s$.

Let $\Omega_s$ be the component of $X_{f_N(v_s)}$ that contains $v_s$. By \eqref{eq:p2-interval-path-maximum} and \eqref{eq:p2-interval-components}, applied to the pairs $(b,a_s)$ and, if $s<n-1$, $(b,a_{s+1})$,
\[
 \max_{x\in[b,a_s]}f_N(x)=f_N(v_s),\qquad
 \max_{x\in[b,a_{s+1}]}f_N(x)=f_N(v_{s+1})>f_N(v_s)\quad(s<n-1),
\]
so $\Omega_s$ contains $b$ and $a_1,\ldots,a_s$, and no later leaf. Using the leaf $b$,
\[
 \Phi\bigl(\Omega_s,f_N(v_s)\bigr)=\anc_{T_N}\bigl(b,f_N(v_s)\bigr)=v_s ,
\]
because $v_s$ is the ancestor of $b$ of height $h_{T_N}(v_s)=f_N(v_s)$. The quotient label of $v_s$ is therefore the canonical vertex $v_s$.

These peaks are actual binary merge events. Choose a level $t$ with
\[
 \max\{f_N(y):y\text{ a vertex},\ f_N(y)<f_N(v_s)\}<t<f_N(v_s).
\]
When $s=1$, the collection of earlier leaves consists only of $b$, which belongs to $X_t$ because its height is among the lower vertex values used to choose $t$. When $s\ge2$, equation~\eqref{eq:p2-interval-path-maximum} shows that the leaves $b,a_1,\ldots,a_{s-1}$ have pairwise path maxima at most $f_N(v_{s-1})<t$, so they lie in one component of $X_t$. In either case $a_s$ also belongs to $X_t$, since $f_N(a_s)<t$, but its path maximum with each earlier leaf is $f_N(v_s)>t$. It therefore lies in a different component. The leaf $a_s$ is also separated from later leaves by the higher next peak, if such a peak exists. At the level $f_N(v_s)$ these two components are joined, and no others. No other event occurs at the same level, because all vertex values are distinct. Between consecutive vertex values, no vertex crosses the sublevel threshold; the affinely varying edge pieces cannot create another component birth or merge. There are consequently no additional critical vertices.

All original vertex labels are distinct because their heights are distinct. The leaf and peak identifications prove that the $N$ original mesh vertices give exactly all $N$ critical vertices. Together with Step~2, this proves every assertion of the proposition.
\end{proof}

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/interval_example.pdf}
\caption{A member of the fixed-interval family with $N=7$ and
$\delta=1/4$, after the common normalization of function values to
$[0,1]$. The two functions use the same seven original critical labels
and the same domain $[0,1]$. Only the protected birth changes, from
$2/5$ to $9/20$. The associated binary merge trees have
$d_I=1/20$; with uniform mass on all seven critical labels, their
ordinary LCA-height network distortion is $\GW_2=1/280$.
The distance values follow from the analytic equalities of Section~\ref{sec:p2-interval-realization}.}
\label{fig:p2-interval}
\end{figure}

\subsubsection{The same weights and the same exact constants}
\label{subsec:p2-interval-weights}
The realization transports every probability vector on the mesh vertices to the critical vertices, so the exact constants of Section~\ref{sec:p2-balanced} are attained on the interval.

Assign any positive probability $p_z$ to each original interval vertex,
and use the same vector for $f_N$ and $g_N$. The identifications above
transport these masses to exactly the correspondingly named critical
vertices, including all branching vertices. No mass is moved to an
unlabeled point, and no label is duplicated or removed.

For completeness, the exact separation and network loss can also be
deduced directly from this realization. The natural identity leaf maps
have cost $\delta$ in the exact finite leaf-map formula: their return
constraints are zero, their off-diagonal pair constraints are zero, and
the only positive height or diagonal pair constraint is the protected
height increase $\delta$. For any other
pair of leaf maps, if $b$ is sent to the protected target leaf $b'$,
the forward height constraint is $\delta$. If it is sent to an old
target leaf $\bar a'$ of height at most zero, then its return leaf is either
$b$, giving a reverse height discrepancy at least one, or an old source
leaf, giving a source composition cost at least $(2-1)/2=1/2$.
Thus every pair of leaf maps has cost at least $\delta$, and
\[
 d_I(T_{f_N},T_{g_N})=\delta.
\]

Only the full-matrix entry $(b,b)$ changes, by $\delta$. Every target
kernel value is either an old leaf value at most zero, the value
$1+\delta$, or a peak value at least two. Therefore it differs from the
source value $U_{bb}=1$ by at least $\delta$. For every nonnegative
nondecreasing loss $\varphi$ with $\varphi(0)=0$ and every coupling,
the terms whose two source indices are $b$ give
\[
 C_\varphi(\pi)
 \ge\varphi(\delta)\sum_{j,\ell}\pi_{bj}\pi_{b\ell}
 =p_b^2\varphi(\delta).
\]
The identity coupling attains equality, because all other corresponding
kernel entries agree. In particular, for every finite $q>0$,
\begin{equation}
 \GW_q(T_{f_N},T_{g_N})
          =\frac\delta2p_b^{2/q},\qquad
        d_I(T_{f_N},T_{g_N})=\delta.
 \label{eq:p2-interval-exact-loss}
\end{equation}
For $q=\infty$ the same support argument gives $\GW_\infty=\delta/2$.
As elsewhere, $0<q<1$ denotes the power-distortion functional without
asserting its metric axioms.

Uniform weights on all $N$ original interval vertices have $p_b=1/N$,
and hence attain the ratio $2N^{2/q}$. For balanced weights, put
\[
 t_N=\frac{2}{\sqrt{(N-1)^2+4}+N-1},\qquad
 p_b=t_N^2,\qquad p_z=t_N\quad(z\ne b).
\]
The identity $t_N^2+(N-1)t_N=1$ gives normalization, and
$p_{\max}^2=p_{\min}$ gives balance. These positive weights are attached
to the same original interval vertices for both functions. They attain
the ratio $2t_N^{-4/q}$. The universal upper comparisons already proved
for uniform and balanced measures apply to this interval subclass, so
these constants are exact on the subclass as well, for every admissible
odd count $N\ge3$. This statement holds whether the class permits exactly
$N$ critical labels or at most that admissible $N$.

\subsubsection{Fixed domain, normalized range, and absence of an inverse modulus}
\label{subsec:p2-interval-nonmodulus}
Rescaling the function values to $[0,1]$ fixes both the domain and the range, and leaves a positive interleaving distance with vanishing transport distortion.

For $n=2$, the common finite function range is $[-1,2]$; for every
$n\ge3$, it is $[-1,4]$. The minimum $-1$ occurs at $a_1$, and the
maximum occurs at the final peak. They are unchanged by the protected
leaf perturbation. Put $\xi_N$ equal to the length of this common range,
\[
 \xi_N=\begin{cases}3,&N=3,\\5,&N\ge5\text{ odd},\end{cases}
 \qquad
 \widetilde f_N=\frac{f_N+1}{\xi_N},\qquad
 \widetilde g_N=\frac{g_N+1}{\xi_N}.
\]
Both are piecewise-linear functions on the same fixed domain $[0,1]$.
Their minimum and maximum values are zero and one. Continuity on
the interval gives every intermediate value, so both function
ranges are exactly $[0,1]$. This normalization changes
neither the mesh nor the probabilities.

A common positive affine height change cancels its additive constant
from every height difference and LCA discrepancy, and multiplies those
differences by $1/\xi_N$. In the finite leaf-map formula it multiplies
each of the height, pair, and half-return bounds by $1/\xi_N$, and
therefore multiplies their maximum and finite minimum by the same
factor. It follows that the interleaving distance is divided by $\xi_N$.
For each coupling the power energy is divided by $\xi_N^q$; minimizing
and taking the $q$th root divides $\GW_q$ by $\xi_N$ as well. Hence
\[
 d_I(T_{\widetilde f_N},T_{\widetilde g_N})=\frac\delta{\xi_N},
 \qquad
 \GW_q(T_{\widetilde f_N},T_{\widetilde g_N})
      =\frac{\delta}{2\xi_N}p_b^{2/q}.
\]
The upward ancestral ray remains present and unbounded; only the
function range on the original compact interval is normalized.

Now fix $q\in(0,\infty)$ and one $\delta\in(0,1/2)$, and let odd
$N\ge5$ tend to infinity. With uniform vertex probabilities,
\[
 d_I(T_{\widetilde f_N},T_{\widetilde g_N})=\frac\delta5>0,
 \qquad
 \GW_q(T_{\widetilde f_N},T_{\widetilde g_N})
          =\frac\delta{10}N^{-2/q}\longrightarrow0.
\]
Therefore no function $\omega$ with $\omega(s)\to0$ as $s\downarrow0$
can bound $d_I$ by $\omega(\GW_q)$ uniformly over this class. Such a
bound would make the fixed number $\delta/5$ no larger than a sequence
tending to zero. The obstruction already consists of functions on the
single interval $[0,1]$, on common equispaced source/target meshes, with
all original vertices critical, all vertex probabilities positive, all
critical values distinct, and both function ranges exactly $[0,1]$.
Uniform probabilities are balanced; the extremal balanced vector also
gives a vanishing cost, namely $\delta t_N^{4/q}/10$.

There is a fixed-mesh version without a uniform positive mass floor. Keep $N=3$ and its
three mesh positions $0,1/2,1$, together with the same two normalized
functions. Give $b$ mass $\eta$ and each of $v_1,a_1$ mass
$(1-\eta)/2$, with $0<\eta\le1/3$. All three masses remain positive and
the minimum leaf mass is exactly $\eta$. Then
\[
 d_I=\frac\delta3,\qquad
 \GW_q=\frac\delta6\eta^{2/q}\longrightarrow0
 \quad\text{as }\eta\downarrow0.
\]
Thus, without a leaf-mass restriction, the same obstruction is present
even for one fixed pair of piecewise-linear functions on one fixed
three-vertex interval mesh. These varying-mass vectors are not claimed
to remain balanced. For $q=\infty$, all these examples instead satisfy
$\GW_\infty=d_I/2$, in agreement with the universal comparison.

\subsection{Exact uniform and balanced constants in the restricted classes}
\label{subsec:p2-restricted-constants}
The exact constants of Section~\ref{sec:p2-balanced} remain exact when the labels are required to be exactly the critical vertices.

For either construction, put mass $1/N$ at every critical vertex. This is
strictly positive at leaves and branching vertices alike. The protected
leaf has mass $1/N$, so Propositions~\ref{prop:p2-protected-critical-di} and~\ref{prop:p2-critical-sharp-loss}, in the form \eqref{eq:p2-critical-power}, give
\[
 \operatorname{GW}_q=\frac\delta2N^{-2/q},\qquad
 \frac{d_I}{\operatorname{GW}_q}=2N^{2/q}.
\]
The sharp comparison theorem gives the matching upper bound for uniform
$N$-point networks, because their leaf mass floor is $1/N$. Thus the exact
uniform comparison factor remains $2N^{2/q}$ even after restricting to
fully supported critical-vertex stars at any $N\ge3$, or to fully supported
reduced binary critical-vertex trees at any odd $N\ge3$.

For balanced probabilities, define
\[
 t_N=\frac{2}{\sqrt{(N-1)^2+4}+N-1},\qquad
 t_N^2+(N-1)t_N=1.
\]
Assign
\[
 p_b=t_N^2,\qquad p_v=t_N\quad(v\ne b).
\]
Every critical probability is positive. Their sum is one, and since
$0<t_N<1$ for $N\ge2$, the maximum is $t_N$ and the minimum is $t_N^2$.
Consequently $p_{\max}^2=p_{\min}$, so the vector is balanced. The
minimum leaf mass is $t_N^2$, since every old leaf has mass $t_N$.

Equation \eqref{eq:p2-critical-power} now gives
\[
 \operatorname{GW}_q=\frac\delta2t_N^{4/q},\qquad
 \frac{d_I}{\operatorname{GW}_q}=2t_N^{-4/q}.
\]
Lemma~\ref{lem:p2-mass-floor} gives $p_v\ge t_N^2$ for every coordinate
of any balanced probability vector with at most $N$ labels. Applying the
sharp comparison theorem therefore gives the universal upper bound
$2t_N^{-4/q}$ for the restricted classes too. The displayed examples
attain it. Hence the exact balanced comparison constant is unchanged:
\[
 \Lambda_{\mathrm{bal}}(N,q)=2t_N^{-4/q}
\]
for the star class at every $N\ge3$ and for the reduced binary class at
every odd $N\ge3$, whether the class uses exactly $N$ critical vertices
or at most that admissible $N$. No assertion at an inadmissible even binary
vertex count is being inferred from a nonexistent binary example.

The second main theorem is now proved.

\begin{proof}[Proof of Theorem~\ref{thm:p2-B}]
The uniform constant $\Lambda_{\mathrm{unif}}(N,q)=2N^{2/q}$ is Corollary~\ref{cor:p2-uniform-exact}, and the balanced constant $\Lambda_{\mathrm{bal}}(N,q)=2t_N^{-4/q}$ is Proposition~\ref{thm:p2-balanced-exact}. The two equivalences for a prescribed factor $\Lambda_*>2$ are proved in Sections~\ref{subsec:p2-uniform-threshold} and~\ref{subsec:p2-exponent-threshold}. The two displays above show that both constants are attained by stars with any number $N\ge3$ of critical vertices and by reduced binary trees with any odd number $N\ge3$ of critical vertices, with positive mass at every critical vertex; they rest on Propositions~\ref{prop:p2-protected-critical-di} and~\ref{prop:p2-critical-sharp-loss}. Finally, the balance condition $p_{\max}^2\le p_{\min}$ is equivalent to $p_up_v\le p_w$ for all labels (Section~\ref{sec:p2-balanced}), which is the class of Li et al.~\cite[Section~V]{li2025}.
\end{proof}

\subsection{A common normalization of all finite critical values}
A common positive affine change of height normalizes the critical values of each pair to $[0,1]$ without changing any ratio of the two sides of the comparison.

Let $\underline h$ and $\overline h$ be the common minimum and maximum critical heights of
one of the constructed pairs. They agree between source and target because
the protected height remains strictly between the old leaves and the
branching heights. For either height function $h\in\{h_T,h_G\}$, define the positive
critical-value width and transformed height by
\[
 \xi=\overline h-\underline h>0,
 \qquad \widetilde h=\frac{h-\underline h}{\xi}.
\]
Let $\widetilde T,\widetilde G$ denote the trees equipped with the
transformed heights. Their finite critical-value extrema are zero and
one; the interval spanned by each critical-value set is exactly $[0,1]$.
Because the functions are affine on each finite mesh edge, all their
values on the original finite mesh lie between endpoint values; their
values lie in $[0,1]$. A path from a vertex of minimum value to
one of maximum value exists because the finite mesh is connected.
The intermediate value theorem along that path shows that every
value between zero and one is attained. Thus each entire finite-mesh
function range is exactly $[0,1]$.
We justify the scaling of distances explicitly.

The combinatorial LCAs do not change under a positive affine height
transformation. Therefore every leaf height and cophenetic value becomes
$\xi^{-1}$ times its original value plus the same constant
$-\underline h/\xi$. In the finite quantity $E(\sigma,\tau)$, each height
constraint is a difference of two such values, so the additive constants
cancel and the difference is multiplied by $\xi^{-1}$. The forward and
reverse cophenetic constraints are differences of two cophenetic values,
so they also scale by $\xi^{-1}$. Each composition constraint has the
form one half of the difference between a cophenetic value and a leaf height; the additive
constants again cancel, leaving exactly $\xi^{-1}$ times the old term.
The zero term remains zero. Since $\xi>0$, taking the maximum of
these terms commutes with multiplication by $\xi^{-1}$. Consequently
\[
 \widetilde E(\sigma,\tau)=\xi^{-1} E(\sigma,\tau).
\]
The index-map sets are unchanged, so taking their finite minima gives
\[
 d_I(\widetilde T,\widetilde G)=\xi^{-1} d_I(T,G)=\delta/\xi.
\]

For every coupling and every $q>0$, each absolute kernel discrepancy is
multiplied by $\xi^{-1}$, so its $q$th power is multiplied by
$\xi^{-q}$. The coupling polytope and probabilities are unchanged.
Minimizing and taking the $q$th root therefore give
\[
 \operatorname{GW}_q(\widetilde T,\widetilde G)
     =\xi^{-1}\operatorname{GW}_q(T,G).
\]
The support maximum has the same scaling for $q=\infty$. Thus all ratios
and sharp constants above are preserved. For a nonhomogeneous loss
$\varphi$, the correct normalized formula is instead
$p_b^2\varphi(\delta/\xi)$; one does not assert a multiplicative
scaling law for an arbitrary nonhomogeneous loss. Indeed, every
target discrepancy from the normalized protected source value is at
least $\delta/\xi$, so the same source-row argument gives the lower
bound $p_b^2\varphi(\delta/\xi)$ for every coupling. Under the
identity coupling only the protected diagonal changes, by
$\delta/\xi$, and therefore attains that bound.

This normalization concerns finite critical values. The ancestral ray is
retained and remains unbounded: an original height $\overline h+s$, $s\ge0$,
becomes $1+s/\xi$, which ranges over $[1,\infty)$.

For all stars the range length is three, so their normalized separation is
$\delta/3$, independently of $N$. For all reduced binary trees with odd
$N\ge5$ the range length is five, so the normalized separation is
$\delta/5$, independently of $N$. The binary $N=3$ case has range length
three. In particular, fixing the original perturbation once fixes a
strictly positive normalized separation along either growing family.

\subsection{No mass-free inverse modulus at any fixed finite exponent}
\label{subsec:p2-no-modulus}
Without a positive lower bound on the leaf masses, no function of $\GW_q$ alone controls $d_I$.

Fix $0<q<\infty$ and a perturbation $0<\delta<1/2$. A uniform inverse
modulus would be a function $\omega:[0,\infty)\to[0,\infty)$ with
$\lim_{s\downarrow0}\omega(s)=0$ such that
$d_I(T,G)\le\omega(\operatorname{GW}_q(T,G))$ throughout the proposed
class. We show that no such modulus exists without a mass or cardinality
restriction, even with the structural properties just proved.

First use the normalized stars with uniform mass on every critical vertex.
Their interleaving distance is the fixed number $\delta/3$, whereas
\[
 \operatorname{GW}_q=\frac\delta6N^{-2/q}\longrightarrow0
 \quad(N\to\infty).
\]
Every critical vertex has positive mass, all critical values are distinct,
and both critical-value spans are exactly $[0,1]$. The proposed modulus
would give the fixed positive number $\delta/3$ bounded above by a sequence
tending to zero, a contradiction.

The same conclusion holds for reduced binary trees along odd $N\ge5$:
their normalized distance is $\delta/5$ and their uniform cost is
$\delta N^{-2/q}/10\to0$. It also holds within the balanced class. There
the protected mass is $t_N^2$, and the normalized costs are respectively
$\delta t_N^{4/q}/6$ and $\delta t_N^{4/q}/10$.
Since $t_N<1/(N-1)$ for $N\ge2$, these also tend to zero, while the
interleaving separation remains fixed.

Second, cardinality can remain fixed if the positive leaf mass is allowed
to vanish. Use the three-critical-vertex star, which is also reduced binary,
and assign
\[
 p_b=\eta,\qquad p_{a_1}=p_{v_1}=\frac{1-\eta}{2},
 \qquad 0<\eta\le\frac13.
\]
All three critical probabilities are positive. The other leaf has mass at
least $\eta$, because $(1-\eta)/2\ge\eta$ is equivalent to
$\eta\le1/3$. Thus the leaf mass floor is exactly $\eta$. After the
common normalization to $[0,1]$,
\[
 d_I=\frac\delta3,
 \qquad \operatorname{GW}_q=\frac\delta6\eta^{2/q}
                 \longrightarrow0\quad(\eta\downarrow0).
\]
This excludes a mass-free inverse modulus even on that fixed topology
with three positively weighted critical vertices. These vanishing-mass
vectors are not asserted to remain balanced; balance at fixed cardinality
has the positive mass floor proved above.

All these obstructions concern a fixed finite exponent. At $q=\infty$
the same families have $\operatorname{GW}_\infty=d_I/2$, consistently
with the universal inverse estimate $d_I\le2\operatorname{GW}_\infty$.

The third main theorem is now proved.

\begin{proof}[Proof of Theorem~\ref{thm:p2-C}]
Let $0<q<\infty$, $0<\delta<1/2$ and let $N\ge5$ be odd. Proposition~\ref{thm:p2-interval-realization} realizes the reduced binary comb with $N$ critical vertices by piecewise-linear functions $f_N,g_N$ on the common equispaced mesh of $[0,1]$ whose $N$ vertices are exactly the critical vertices, with distinct critical values. By Section~\ref{subsec:p2-interval-weights}, with any common positive vertex probabilities, $d_I=\delta$ and $\GW_q=\frac\delta2p_b^{2/q}$. The normalized functions $\widetilde f_N,\widetilde g_N$ of Section~\ref{subsec:p2-interval-nonmodulus} map $[0,1]$ onto $[0,1]$, live on the same mesh, and divide both quantities by $\xi_N=5$; with uniform probabilities $p_b=1/N$, this gives $d_I=\delta/5$ and $\GW_q=\frac\delta{10}N^{-2/q}$. A function $\omega$ with $\omega(s)\to0$ as $s\downarrow0$ and $d_I\le\omega(\GW_q)$ on this class would bound $\delta/5$ by a sequence tending to zero, which is impossible. The fixed three-vertex mesh with $d_I=\delta/3$ and $\GW_q=\frac\delta6\eta^{2/q}$ is treated at the end of Section~\ref{subsec:p2-interval-nonmodulus}, and the equality $\GW_\infty=d_I/2$ for all these families is proved in Sections~\ref{subsec:p2-interval-weights} and~\ref{subsec:p2-no-modulus}.
\end{proof}

\section{A quantitative energy-bias bound for entropic regularization}
\label{sec:p2-entropic-bias}

The preceding geometric certificate can be evaluated at any feasible
coupling.  A separate question is how much larger its unregularized energy
can be when the coupling approximately minimizes a regularized objective.
The following result answers that question under an explicit
\emph{global objective-gap} assumption.  It does not replace that
assumption by stationarity of an optimization algorithm.

\subsection{Definitions and removal of zero marginal entries}
The entropic objective and its ingredients are defined here, after rows and columns of zero mass have been removed.

Let $U\in\mathbb R^{n\times n}$ and $V\in\mathbb R^{m\times m}$ be finite
real-valued kernels, and let $p$ and $r$ be probability vectors on their
index sets.  Define
\[
 I_+=\{i:p_i>0\},\qquad J_+=\{j:r_j>0\},
 \qquad n_+=|I_+|,\quad m_+=|J_+|.
\]
Both active cardinalities are at least one. The symbols $I_+$ and $J_+$
refer to active index sets, and $n_+,m_+$ are their cardinalities, not
leaf masses.
For any coupling $\pi\in\Pi(p,r)$, a row with $p_i=0$ consists entirely
of zeros: its entries are nonnegative and their sum is zero.  The same
holds for a column with $r_j=0$.  Such rows and columns contribute zero
to every energy below, and can be removed.  We therefore work on
$I_+\times J_+$, where
\[
 (p\otimes r)_{ij}=p_i r_j>0
\]
at every entry, where $p\otimes r$ denotes the product probability table
with entries $p_i r_j$. Unless a different range is written explicitly,
all sums in the entropy argument run over these active sets. Restoring
zero rows and columns at the end changes none of its conclusions.

Fix a real exponent $q>0$.  The unregularized energy is
\begin{equation}
 F_q(\pi)=\sum_{i,k\in I_+}\sum_{j,\ell\in J_+}
            |U_{ik}-V_{j\ell}|^q\pi_{ij}\pi_{k\ell},
 \qquad
 F_q^*=\min_{\pi\in\Pi(p,r)}F_q(\pi).
 \label{eq:p2-entropic-unregularized}
\end{equation}
For LCA-height kernels, this is exactly
$F_q(\pi)=C_{\varphi_q}(\pi)$ with $\varphi_q(t)=t^q$ in the earlier
notation. The present section also permits arbitrary finite real
kernels; its entropy argument does not use the tree structure.
As before, Gromov--Wasserstein values use the external factor $1/2$:
\[
 \operatorname{GW}_q(U,V)=\tfrac12(F_q^*)^{1/q}.
\]
The notation suppresses the fixed marginal vectors $p,r$; it does not
assert that the value is independent of them.
For $0<q<1$ this notation denotes the specified distortion functional;
no metric assertion is attached to it.

All logarithms in the entropy argument are natural logarithms.  We use
$0\log0=0$ and, for every $b>0$, $0\log(0/b)=0$.
For a probability vector $s$, its entropy is
\[
 H(s)=-\sum_a s_a\log s_a.
\]
The entropy of the joint probability table $\pi$ is
\[
 H(\pi)=-\sum_{i,j}\pi_{ij}\log\pi_{ij}.
\]
Its relative entropy with respect to the product marginals is
\begin{equation}
 \operatorname{KL}(\pi\Vert p\otimes r)
   =\sum_{i,j}\pi_{ij}\log\frac{\pi_{ij}}{p_i r_j}.
 \label{eq:p2-kl-definition}
\end{equation}
More generally, for finite probability vectors $a=(a_s)$ and
$b=(b_s)$ with every $b_s>0$, use the same notation
$\operatorname{KL}(a\Vert b)=\sum_s a_s\log(a_s/b_s)$, with
the same zero-entry convention. This includes the joint-table case
after treating its entries as one finite probability vector.
The regularization parameter is $\lambda\geq0$, and the regularized
objective and its global minimum are
\[
 \mathcal J_\lambda(\pi)
    =F_q(\pi)+\lambda\operatorname{KL}(\pi\Vert p\otimes r),
 \qquad
 \mathcal J_\lambda^*=\min_{\pi\in\Pi(p,r)}\mathcal J_\lambda(\pi).
\]
The following lemmas establish the elementary facts needed to justify
these definitions and the bias estimate.

\subsection{The entropy bounds, including zero entries}
The proof of the bias bound needs an upper bound for the relative entropy of a coupling with respect to the product of its marginals. Zero entries of the marginals and of the coupling are handled explicitly.

\begin{lemma}[Relative entropy is nonnegative]
\label{lem:p2-kl-nonnegative}
If $a=(a_s)$ and $b=(b_s)$ are finite probability vectors with $b_s>0$
for every $s$, then
\[
 \sum_s a_s\log(a_s/b_s)\geq0,
\]
with the zero-entry convention just stated.
\end{lemma}

\begin{proof}
For every $u>0$, $\log u\leq u-1$.  For example, the derivative of
$u-1-\log u$ is $1-1/u$, which is negative for $u<1$ and positive for
$u>1$; the function has minimum zero at $u=1$.
Let $S=\{s:a_s>0\}$.  For each $s\in S$, apply that inequality to
$u=b_s/a_s$ and multiply by $a_s$ to obtain
\[
 a_s\log(a_s/b_s)\geq a_s-b_s.
\]
Terms outside $S$ contribute zero by convention.  Thus
\[
 \sum_s a_s\log(a_s/b_s)
  \geq\sum_{s\in S}(a_s-b_s)
  =1-\sum_{s\in S}b_s
  =\sum_{s\notin S}b_s
  \geq0.
\]
This argument includes probability vectors $a$ with zero entries and
does not take logarithms of those entries.
\end{proof}

\begin{lemma}[Uniform entropy ceiling for couplings]
\label{lem:p2-coupling-kl-ceiling}
For every $\pi\in\Pi(p,r)$,
\begin{equation}
 \begin{split}
 0\leq\operatorname{KL}(\pi\Vert p\otimes r)
   &=H(p)+H(r)-H(\pi)\\
   &\leq\min\{H(p),H(r)\}
   \leq\log\min\{n_+,m_+\}.
 \end{split}
 \label{eq:p2-kl-ceiling}
\end{equation}
\end{lemma}

\begin{proof}
Nonnegativity follows from Lemma~\ref{lem:p2-kl-nonnegative}, applied to
the flattened probability tables $\pi$ and $p\otimes r$.
To derive the identity, expand the logarithm in every positive entry:
\begin{align*}
 \operatorname{KL}(\pi\Vert p\otimes r)
 &=\sum_{i,j}\pi_{ij}\log\pi_{ij}
   -\sum_{i,j}\pi_{ij}\log p_i
   -\sum_{i,j}\pi_{ij}\log r_j\\
 &=-H(\pi)-\sum_i p_i\log p_i-\sum_j r_j\log r_j\\
 &=H(p)+H(r)-H(\pi).
\end{align*}
The second line uses the row and column marginal constraints.  Zero
entries of $\pi$ make zero contributions in each of the three sums,
while $p_i$ and $r_j$ are positive on the retained index sets, so every
step is valid under the zero-entry convention.

For each $i\in I_+$, define the conditional probability vector
$s^{(i)}$ on $J_+$ by $s^{(i)}_j=\pi_{ij}/p_i$.
Its entries are nonnegative and sum to one.  Since
$\pi_{ij}=p_i s^{(i)}_j$, expansion gives the entropy identity
\begin{align*}
 H(\pi)
 &=-\sum_{i,j}p_i s^{(i)}_j
                 \bigl(\log p_i+\log s^{(i)}_j\bigr)\\
 &=H(p)+\sum_i p_i H(s^{(i)}).
\end{align*}
When $s^{(i)}_j=0$ the corresponding terms are interpreted as zero;
equivalently, one may expand first on the positive entries and then add
the zero contributions.  Every conditional entropy is nonnegative:
for a probability entry $t\in(0,1]$, one has $\log t\leq0$, so
$-t\log t\geq0$, and the term at $t=0$ is zero.  Therefore
$H(\pi)\geq H(p)$.

Conditioning instead on $j$, define
$t^{(j)}_i=\pi_{ij}/r_j$.  Repeating the expansion explicitly gives
\[
 H(\pi)=H(r)+\sum_j r_j H(t^{(j)})\geq H(r).
\]
The identity already established now implies both
\[
 \operatorname{KL}(\pi\Vert p\otimes r)\leq H(r),
 \qquad
 \operatorname{KL}(\pi\Vert p\otimes r)\leq H(p),
\]
and hence the bound by their minimum.

Finally let $u$ be the uniform probability vector on $I_+$, so each
$u_i=1/n_+$.  Lemma~\ref{lem:p2-kl-nonnegative} gives
\[
 0\leq\operatorname{KL}(p\Vert u)
   =\sum_i p_i\log p_i+\log n_+
   =\log n_+-H(p).
\]
Thus $H(p)\leq\log n_+$.  Applying the same argument to the uniform
probability vector on $J_+$ proves $H(r)\leq\log m_+$.
Taking the minimum of these two bounds gives
\[
 \min\{H(p),H(r)\}
   \leq\min\{\log n_+,\log m_+\}
   =\log\min\{n_+,m_+\}.
\]
This completes every inequality in \eqref{eq:p2-kl-ceiling}.
\end{proof}

\subsection{Existence of both minimizers}
Both the regularized and the unregularized problems have minimizers on the compact transport polytope; the relative entropy is continuous there once zero rows and columns have been removed.

\begin{lemma}[Compactness and continuity]
\label{lem:p2-entropic-existence}
For every $q>0$ and every finite $\lambda\geq0$, both
$F_q$ and $\mathcal J_\lambda$ attain their minima on $\Pi(p,r)$.
\end{lemma}

\begin{proof}
The coupling set is nonempty because the product table $p\otimes r$
has the required marginals.  It is closed: it is the intersection of
finitely many closed coordinate half-spaces $\pi_{ij}\geq0$ and the
closed affine sets defined by the row and column sums.
Every coupling entry satisfies $0\leq\pi_{ij}\leq1$, so the set is
bounded.  In the finite-dimensional space of active tables it is
therefore compact.

For fixed kernels and a fixed $q>0$, the numbers
$|U_{ik}-V_{j\ell}|^q$ are finite constants.  Consequently $F_q$ is a
finite quadratic polynomial in the entries of $\pi$, and is continuous.
For each fixed positive entry $p_ir_j$, the function
\[
 x\longmapsto x\log\bigl(x/(p_ir_j)\bigr)
\]
extends continuously to $x=0$ with value zero.  Indeed,
$x\log(x/(p_ir_j))=x\log x-x\log(p_ir_j)$, and both terms tend to zero as
$x\downarrow0$.  For the first term, writing $x=e^{-t}$ reduces the
limit to $-te^{-t}\to0$ as $t\to\infty$: for $t>0$, the exponential series
gives $e^t\ge t^2/2$, so $0\le te^{-t}\le2/t\to0$.
The finite sum defining the relative entropy is thus continuous on
the entire coupling set, including its boundary.  Hence
$\mathcal J_\lambda=F_q+\lambda\operatorname{KL}$ is continuous as well.
A continuous real-valued function on a nonempty compact set attains
its minimum.  Applying this fact to each objective proves the lemma.
\end{proof}

\subsection{The global-gap energy bound}
\label{subsec:p2-energy-bias}
The bias bound compares the unregularized energy of an approximate regularized minimizer with the unregularized optimum.

Write
\[
 H_{\min}=\min\{H(p),H(r)\}.
\]

\begin{proposition}[Quantitative entropic energy bias]
\label{thm:p2-entropic-energy-bias}
Let $q>0$, $\lambda\geq0$, and $\epsilon_{\mathrm{opt}}\geq0$.
The subscript distinguishes this optimization error from an
interleaving parameter used in the geometric sections.
Suppose a feasible coupling $\pi_\lambda\in\Pi(p,r)$ satisfies the
global objective-gap condition
\begin{equation}
 F_q(\pi_\lambda)
 +\lambda\operatorname{KL}(\pi_\lambda\Vert p\otimes r)
 \leq
 \min_{\pi\in\Pi(p,r)}
       \bigl[F_q(\pi)+\lambda\operatorname{KL}(\pi\Vert p\otimes r)\bigr]
 +\epsilon_{\mathrm{opt}}.
 \label{eq:p2-global-objective-gap}
\end{equation}
Then
\begin{equation}
 F_q^*\leq F_q(\pi_\lambda)
 \leq F_q^*+\lambda H_{\min}+\epsilon_{\mathrm{opt}}
 \leq F_q^*+\lambda\log\min\{n_+,m_+\}+\epsilon_{\mathrm{opt}}.
 \label{eq:p2-energy-bias}
\end{equation}
The result concerns energy values and does not assume uniqueness of
either minimizer.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:p2-entropic-existence}, choose an unregularized
minimizer $\pi^*\in\Pi(p,r)$, so $F_q(\pi^*)=F_q^*$.
The coupling $\pi_\lambda$ is feasible for the same unregularized
problem, which proves the lower bound
$F_q^*\leq F_q(\pi_\lambda)$.

Since $\lambda\geq0$ and relative entropy is nonnegative,
\[
 F_q(\pi_\lambda)
 \leq F_q(\pi_\lambda)
          +\lambda\operatorname{KL}(\pi_\lambda\Vert p\otimes r)
 =\mathcal J_\lambda(\pi_\lambda).
\]
The assumed global gap gives
$\mathcal J_\lambda(\pi_\lambda)\leq \mathcal J_\lambda^*+\epsilon_{\mathrm{opt}}$.
The definition of the minimum gives
$\mathcal J_\lambda^*\leq \mathcal J_\lambda(\pi^*)$.
Combining these three inequalities and expanding the last objective
yields
\begin{align*}
 F_q(\pi_\lambda)
 &\leq \mathcal J_\lambda^*+\epsilon_{\mathrm{opt}}\\
 &\leq \mathcal J_\lambda(\pi^*)+\epsilon_{\mathrm{opt}}\\
 &=F_q^*+\lambda\operatorname{KL}(\pi^*\Vert p\otimes r)+\epsilon_{\mathrm{opt}}\\
 &\leq F_q^*+\lambda H_{\min}+\epsilon_{\mathrm{opt}}\\
 &\leq F_q^*+\lambda\log\min\{n_+,m_+\}+\epsilon_{\mathrm{opt}}.
\end{align*}
The last two lines use Lemma~\ref{lem:p2-coupling-kl-ceiling} and
$\lambda\geq0$.  These are all the inequalities claimed in
\eqref{eq:p2-energy-bias}.
\end{proof}

The parameter $\epsilon_{\mathrm{opt}}$ in this theorem measures a gap from the
\emph{global minimum of the regularized objective}.  It is not a
gradient norm, a stationarity residual, a marginal residual, or a
change between consecutive iterates.  One valid way to obtain it is to
have a rigorous lower bound $\underline{\mathcal J}\leq \mathcal J_\lambda^*$ and a feasible plan:
then $\epsilon_{\mathrm{opt}}=\mathcal J_\lambda(\pi_\lambda)-\underline{\mathcal J}\geq0$ satisfies
\eqref{eq:p2-global-objective-gap}, because
\[
 \mathcal J_\lambda(\pi_\lambda)-\mathcal J_\lambda^*
 \leq \mathcal J_\lambda(\pi_\lambda)-\underline{\mathcal J}=\epsilon_{\mathrm{opt}}.
\]
The proposition does not provide such a global lower bound for a local
entropic GW heuristic.  Its bias conclusion can be used for that
heuristic only when the required global gap is separately justified.

The fourth main theorem is now proved.

\begin{proof}[Proof of Theorem~\ref{thm:p2-D}]
\emph{Part~(1).} Let $K$ be a nonnegative matrix on $I\times J$ whose actual row and column sums give every leaf a positive mass, with minimum $m_L$. Inequality~\eqref{eq:p2-raw-power} of Section~\ref{sec:p2-raw-certificate} is $d_I\le(F_q(K)/m_L^2)^{1/q}$, and its derivation uses neither a marginal constraint nor optimality. For rational heights and weights and a positive integer $q$, the exact circulation of Section~\ref{sec:p2-mincost-implementation} returns a relation $R$ that covers every leaf and satisfies $m_L^2\rho(R)^q\le F_q(K)$, with rational $\rho(R)$, and Lemma~\ref{lem:p2-relation-interleaving} turns $R$ into explicit $\rho(R)$-interleaving maps.

\emph{Part~(2).} Zero rows and columns of a feasible coupling vanish and do not change $F_q$, the relative entropy or the entropies $H(p),H(r)$ (Section~\ref{sec:p2-entropic-bias}). Proposition~\ref{thm:p2-entropic-energy-bias} therefore gives $F_q^*\le F_q(\pi_\lambda)\le F_q^*+\lambda\min\{H(p),H(r)\}+\epsilon_{\mathrm{opt}}$.
\end{proof}

\subsection{Taking roots of the energy and the interleaving certificate}
Taking $q$th roots turns the energy bounds into bounds for the distortion and for the interleaving certificate.

Define the unregularized value evaluated at the returned plan by
\[
 \widehat{\GW}_q(\pi_\lambda)=\tfrac12 F_q(\pi_\lambda)^{1/q}.
\]
Since $t\mapsto t^{1/q}$ is nondecreasing on $[0,\infty)$ for every
$q>0$, Proposition~\ref{thm:p2-entropic-energy-bias} implies
\begin{equation}
 \operatorname{GW}_q(U,V)
 \leq\widehat{\GW}_q(\pi_\lambda)
 \leq\frac12\left[
       (2\operatorname{GW}_q(U,V))^q
       +\lambda H_{\min}+\epsilon_{\mathrm{opt}}
       \right]^{1/q}.
 \label{eq:p2-rooted-energy-bias}
\end{equation}
Replacing $H_{\min}$ by $\log\min\{n_+,m_+\}$ gives a cardinality-only
version.  No step uses convexity of the power function, so the formula
has the stated range $q>0$.

Now assume the kernels are LCA-height kernels for merge trees, that
every geometric leaf is sampled, and that every leaf has positive
total probability.  Let $\eta$ denote the minimum leaf probability
across both trees.  The arbitrary-coupling form of
Proposition~\ref{thm:p2-monotone-loss}, applied to $\varphi_q(t)=t^q$,
gives $\eta^2 d_I(T,G)^q\leq F_q(\pi_\lambda)$.
Since $\eta>0$ and $q>0$, division by $\eta^2$ and the increasing
$q$th root give the computable certificate
\begin{equation}
 d_I(T,G)\leq\eta^{-2/q}F_q(\pi_\lambda)^{1/q}
           =2\eta^{-2/q}\widehat{\GW}_q(\pi_\lambda).
 \label{eq:p2-entropic-posterior}
\end{equation}
Combining this valid certificate with the energy-bias upper bound gives
\begin{equation}
 d_I(T,G)
 \leq\eta^{-2/q}F_q(\pi_\lambda)^{1/q}
 \leq\eta^{-2/q}
       \left[(2\operatorname{GW}_q(U,V))^q
             +\lambda H_{\min}+\epsilon_{\mathrm{opt}}\right]^{1/q}.
 \label{eq:p2-entropic-combined}
\end{equation}
The first bound can be evaluated from the actual feasible coupling
without knowing the optimal GW value.  It remains valid when
\eqref{eq:p2-global-objective-gap} has not been certified.  The final
comparison to the optimal energy uses that additional hypothesis.

The same energy inequalities also give, when the global gap is known,
an interval for the unregularized optimum from the evaluated energy:
\[
 \frac12\left[
       \max\{0,F_q(\pi_\lambda)-\lambda H_{\min}-\epsilon_{\mathrm{opt}}\}
       \right]^{1/q}
 \leq\operatorname{GW}_q(U,V)
 \leq\frac12F_q(\pi_\lambda)^{1/q}.
\]
Indeed, the bias upper bound rearranges to
$F_q^*\geq F_q(\pi_\lambda)-\lambda H_{\min}-\epsilon_{\mathrm{opt}}$; the energy
$F_q^*$ is also nonnegative.  Combining those lower bounds and taking
the monotone root proves the left side.  Feasibility proves the right
side.

\subsection{What remains valid for an arbitrary nonnegative output table}
When a solver returns a table with inexact marginals, the energy-bias theorem does not apply, but the geometric certificate does.

We now return to the original sampled geometric sets
$I\subseteq T$ and $J\subseteq G$, before deleting any zero-mass
rows or columns. A numerical procedure may return a nonnegative matrix
$K\in[0,\infty)^{I\times J}$ whose row and column sums differ from
the prescribed $p$ and $r$. Its actual support may include an index
that was inactive for the prescribed marginals.  The preceding
energy-bias theorem is stated for exact feasibility and does not apply
to that prescribed-marginal problem merely from a small marginal
residual.  The geometric certificate nevertheless has a direct version
using the matrix's actual masses.

As in the main comparison, repeated labels at a geometric point are
first aggregated; all masses below are total geometric masses.
Write
\[
 \widehat p_i=\sum_jK_{ij},\qquad \widehat r_j=\sum_iK_{ij},\qquad M=\sum_{i,j}K_{ij},
\]
and suppose every source and target leaf has positive corresponding
actual mass.  Put
\[
 m_L=\min\bigl(\{\widehat p_i:i\text{ is a source leaf}\}
             \cup\{\widehat r_j:j\text{ is a target leaf}\}\bigr)>0,
\]
and recall the raw unregularized energy of Section~\ref{sec:p2-raw-certificate},
\[
 F_q(K)=\sum_{i,j,k,\ell}K_{ij}K_{k\ell}
                         |U_{ik}-V_{j\ell}|^q.
\]
Then
\begin{equation}
 d_I(T,G)\leq\left(F_q(K)/m_L^2\right)^{1/q},
 \label{eq:p2-raw-output-certificate}
\end{equation}
which is the certificate~\eqref{eq:p2-raw-power} of Section~\ref{sec:p2-raw-certificate}.
To verify the formula, $m_L>0$ implies $M>0$, so $\pi=K/M$ is a
probability coupling of the actual marginals $\widehat p/M$ and $\widehat r/M$.
Its minimum leaf mass is $m_L/M$, and its energy is $F_q(K)/M^2$.
Substitution in the sharp arbitrary-coupling comparison gives
\[
 d_I(T,G)
  \leq\left(\frac{F_q(K)/M^2}{(m_L/M)^2}\right)^{1/q}
  =\left(F_q(K)/m_L^2\right)^{1/q}.
\]
The normalization calculation above explains directly why the total
mass $M$ cancels.
Thus this certificate needs nonnegativity, geometric leaf coverage,
and the actual energy and masses, but no optimizer guarantee.
It uses the unregularized distortion energy.  A solver's regularized
objective, whose entropy convention may include additional constants,
is not needed to evaluate it.

\subsection{Scope of the bias statement}

The estimate \eqref{eq:p2-energy-bias} controls the difference between
the evaluated unregularized energy and its optimum.  It gives no
quantitative distance between $\pi_\lambda$ and a chosen unregularized
optimal coupling, and it makes no uniqueness assertion.  For fixed
finite marginals, $\lambda\to0$ and a certified
$\epsilon_{\mathrm{opt}}\to0$ do imply convergence of the unregularized energy to
$F_q^*$, directly by the two sides of \eqref{eq:p2-energy-bias}; the
$q$th-root values then converge by continuity of $t^{1/q}$.
No optimality or sharpness claim is made for the numerical coefficient
in this entropy-bias estimate.  The sharpness of the geometric
prefactor proved elsewhere is a separate statement.

\section{A translation obstruction for unanchored path-distance kernels}
\label{sec:p2-path-translation}

The sharp leaf-mass comparison above uses LCA \emph{heights}.  Replacing
those entries with intrinsic path distances changes what information the
network retains.  The following elementary obstruction makes this
distinction precise.

\begin{proposition}[Path kernels do not detect a vertical translation]
\label{prop:p2-path-translation}
Let $T$ be any finite merge tree with its unbounded ancestral ray, and
let $\vartheta>0$.  Let $G$ be a copy of the same underlying rooted tree, with
the natural point identification $\iota:T\to G$ and height function
\[
 h_G(\iota(x))=h_T(x)+\vartheta\qquad(x\in T).
\]
Choose any finite geometric samples $x_1,\ldots,x_N$ in $T$, their
corresponding samples $\iota(x_1),\ldots,\iota(x_N)$ in $G$, and any shared
probability vector $p$.  If $\operatorname{GW}^{\mathrm{path}}_q$ denotes
the factor-$1/2$ GW distortion functional on their intrinsic path-distance
matrices, then
\[
 \operatorname{GW}^{\mathrm{path}}_q(T,G)=0
        \quad(0<q\leq\infty),
        \qquad d_I(T,G)=\vartheta.
\]
For $q<1$, the GW notation denotes the power-distortion functional and
does not assert metric axioms.
\end{proposition}

\begin{proof}
The identification $\iota$ preserves the rooted combinatorial structure
and consequently preserves least common ancestors:
\[
 \iota(x\vee z)=\iota(x)\vee\iota(z).
\]
Write $h_i=h_T(x_i)$ and $U_{ik}=h_T(x_i\vee x_k)$.  The target leaf
and internal sample heights are $h_i+\vartheta$, and the target LCA values are
$U_{ik}+\vartheta$.  Therefore the two path-distance matrices have entries
\begin{align*}
 \Delta^T_{ik}&=2U_{ik}-h_i-h_k,\\
 \Delta^G_{ik}&=2(U_{ik}+\vartheta)-(h_i+\vartheta)-(h_k+\vartheta)
          =2U_{ik}-h_i-h_k=\Delta^T_{ik}.
\end{align*}
This calculation applies to every pair of geometric points, so $\iota$
is also an isometry for the intrinsic path metrics.

The identity coupling, defined by $\pi_{ii}=p_i$ and
$\pi_{ij}=0$ for $i\ne j$, has both required marginals.  Every kernel
comparison in its positive support has discrepancy
$|\Delta^T_{ik}-\Delta^G_{ik}|=0$.  Its finite-$q$ energy is thus zero for every
$q>0$, and its maximal discrepancy is zero for $q=\infty$.
All competing costs are nonnegative.  Hence zero is the global optimum
in every stated case, including when some probabilities vanish.

We next compute the interleaving distance independently of the kernels.
Here the samples affect the transport objective, whereas the
interleaving distance concerns the entire geometric trees. The minimum
height of a finite merge tree is attained at a leaf.  To see
this, every point has a descendant leaf of no greater height, and there
are finitely many leaves; their smallest height is therefore the
minimum over the whole tree.  Let $a$ attain that minimum and write
$h_{\min}=h_T(a)$.  The minimum height in $G$ is $h_{\min}+\vartheta$.
If an $\varepsilon$-interleaving exists, its forward map must send $a$
to a target point at height $h_{\min}+\varepsilon$.  Such a point can exist
only if
\[
 h_{\min}+\varepsilon\geq h_{\min}+\vartheta,
\]
so $\varepsilon\geq \vartheta$.  Taking the infimum proves $d_I(T,G)\geq \vartheta$.

For the reverse inequality, define
\[
 A(x)=\iota(x),\qquad
 B(y)=\bigl(\iota^{-1}(y)\bigr)^{\uparrow 2\vartheta},
\]
where the second expression is the ancestor in $T$ obtained by raising
height by $2\vartheta$.  The upward ray ensures existence for every $y$.
The first map has height shift $\vartheta$ by definition.  Writing
$x=\iota^{-1}(y)$, the second satisfies
\[
 h_T(B(y))=h_T(x)+2\vartheta=h_G(y)+\vartheta.
\]
The natural identification $\iota$ and its inverse preserve ancestor
order, since the two copies have exactly the same rooted paths.
In particular, $A=\iota$ preserves ancestors.  The shift
$x\mapsto x^{\uparrow2\vartheta}$ preserves ancestors as well. Indeed, if
$x\preceq z$, then $z$ and both shifted points belong to the same
ancestral ray above $x$. Their heights satisfy
$h_T(x)+2\vartheta\leq h_T(z)+2\vartheta$, so uniqueness of the point at each
height on that ray gives
$x^{\uparrow2\vartheta}\preceq z^{\uparrow2\vartheta}$.
The map $B$ is the composition of the ancestor-preserving inverse
identification with this ancestor-preserving shift, so $B$ preserves
ancestors.  Each map has an exact constant
height shift, so the exact-shift Lipschitz lemma
(Lemma~\ref{lem:p2-exact-shift-lipschitz}) makes both continuous.

For every $x\in T$,
\[
 B(A(x))=B(\iota(x))=x^{\uparrow2\vartheta}.
\]
For every $y=\iota(x)\in G$,
\[
 A(B(y))=\iota(x^{\uparrow2\vartheta})=y^{\uparrow2\vartheta}.
\]
The last equality follows because $\iota(x^{\uparrow2\vartheta})$ is an ancestor
of $y$ and has height
$h_T(x)+2\vartheta+\vartheta=h_G(y)+2\vartheta$, which identifies it uniquely.
Thus $(A,B)$ is a $\vartheta$-interleaving.  This proves $d_I(T,G)\leq \vartheta$ and
completes the proof of equality.
\end{proof}

\paragraph{Consequence with a fixed positive leaf-mass floor.}
The same samples and probabilities can be kept fixed while $\vartheta$ varies.
In particular, they may consist of every critical vertex with strictly
positive uniform probabilities, or with any fixed balanced probability
vector in the sense of Section~\ref{sec:p2-balanced}.  If every leaf has positive mass, its minimum mass $\eta$ is
unchanged by the translation.  The number of labels is also unchanged.
Therefore no finite coefficient $\Lambda$, even one depending on these fixed
masses or on the fixed number of labels, can satisfy
\[
 d_I(T,G)\leq\Lambda\operatorname{GW}^{\mathrm{path}}_q(T,G)
\]
on this unanchored class: the left side is $\vartheta>0$ and the right side is
zero.  Likewise, an inverse modulus $\omega$ with $\omega(0)=0$ cannot
satisfy $d_I\leq\omega(\operatorname{GW}^{\mathrm{path}}_q)$.
If all positive translations are allowed, even a finite value
$\omega(0)>0$ would fail by choosing $\vartheta>\omega(0)$.

\paragraph{Scope.}
This obstruction allows freely translated absolute heights.  A nonzero
translation does not preserve a prescribed common minimum height, nor
prescribed common minimum and maximum heights.  The proposition does
not decide inverse estimates on those restricted classes, or for path
kernels augmented with height data.  It explains why Theorem~\ref{thm:p2-A}
for LCA-height kernels cannot be imported merely by replacing their
entries with intrinsic path distances.

\section{Computational verification}
\label{sec:p2-computation}

The results above are proved analytically, and no proof uses a computation. We report an exact-integer test of the constructive comparison on random finite instances, together with an independent replay. Its purpose is to check that an implementation of the certificate of Proposition~\ref{thm:p2-monotone-loss} behaves as the proofs predict on instances that are small enough for the interleaving distance to be computed exactly. The code and all outputs are archived as described in Section~\ref{sec:p2-code}.

\subsection{Instances and losses}
\label{subsec:p2-computation-instances}

A program written for an NVIDIA GeForce RTX~3050 laptop GPU (6~GB, CUDA~12.9) generated $65\,536$ finite instances from the deterministic seed $20261202$. Each tree is reduced and binary, with two or three leaves and hence three or five finite vertices; it is given by a parent array and integer heights increasing strictly along parent edges, and its kernels are LCA heights. A nonnegative integer matrix $K$ gives the coupling weights before normalization. Leaf rows and columns have positive mass, and internal rows and columns may vanish; normalizing by the total weight gives a coupling of its actual marginals, as in Section~\ref{sec:p2-raw-certificate}. The suite contains identical trees, vertical translations, perturbations on one topology, different leaf counts, sparse and dense supports, fractional matching patterns, and $8\,192$ instances of the sharp family with source heights $(0,16,32)$ and target heights $(0,16+\delta,32)$, $\delta\in\{1,\ldots,7\}$, half of them with positive mass on the branching vertex. Heights may be negative, and critical values may tie on incomparable branches.

Five losses were used for each instance: $\varphi(t)=t,t^2,t^3,t^4$ and the open-threshold indicator $\mathbf 1_{(u,\infty)}$. If $e_2=2d_I$ is the exact integer distance, the threshold is $\max\{0,e_2-1\}/2$ on even-indexed instances and $e_2/2$ on odd-indexed ones, so that the suite tests a threshold just below the distance and one exactly at it. The distance $d_I$ was computed exactly by enumerating all pairs of leaf maps in Theorem~\ref{thm:p2-exact-leaf-maps}. The program does not solve the Gromov--Wasserstein problem: the weights are arbitrary nonnegative plans, which is precisely the scope of the constructive comparison. Global optimality in the sharp families is established analytically in Sections~\ref{sec:p2-sharp-two-leaf} and~\ref{sec:p2-ray-sharpness}.

\subsection{Exact minimum-cost covers}
\label{subsec:p2-computation-covers}

The minimum-cost leaf cover was computed by a dynamic program over subsets of required leaves. Fix an instance and a loss, and label the at most six required leaves of the two trees by $0,\ldots,N_L-1$. A bit mask is the integer whose binary digit $b$ equals one exactly when leaf $b$ is covered. A supported pair $(i,j)$ covers the leaves among its endpoints, giving a mask $\operatorname{mask}(i,j)$, and has raw profile cost $\widehat{\mathfrak a}_{ij}=\sum_{a,b}K_{ab}\varphi(|U_{ia}-V_{jb}|)$, a nonnegative integer. Multiplying all profiles by the total weight does not change the minimizing cover. Starting from cost zero at the empty mask, the program relaxes the transitions $s\mapsto s\mathbin{\mathrm{OR}}\operatorname{mask}(i,j)$ with added cost $\widehat{\mathfrak a}_{ij}$, ignoring transitions that add no new leaf.

Every retained transition strictly increases the mask, so processing masks in increasing order is a valid dynamic program with at most $64$ states. Its terminal value equals the minimum cover cost. Indeed, a path to the full mask uses each pair at most once, so its cost is the cost of a cover; conversely, processing the pairs of any cover in any order and skipping those that add no missing leaf reaches the full mask at no larger cost, because profiles are nonnegative.

All energies, profiles, covers and power comparisons use unsigned $64$-bit integers. Heights are at most $200$ in absolute value, so discrepancies are at most $400$; there are at most $25$ weights, each at most $64$, with total at most $1600$. Every quantity compared is therefore at most $16\cdot1600^2\cdot400^4=1\,048\,576\,000\,000\,000\,000<2^{64}-1$, and no floating-point rounding enters any inequality.

\subsection{Results and independent replay}
\label{subsec:p2-computation-results}

The recorded counts are as follows; every instance passed every check.

\begin{center}
\begin{tabular}{lr}
\toprule
Quantity & Value\\
\midrule
Input instances & $65\,536$\\
Power exponents & $1,2,3,4$\\
Threshold-loss instances & $65\,536$\\
Minimum-cost cover certificates & $327\,680$\\
Pair-profile inequalities & $87\,405\,200$\\
Diagonal-profile inequalities & $4\,974\,350$\\
Enumerated pairs of leaf maps & $13\,465\,506$\\
Instances with zero mass at every internal vertex & $39\,539$\\
Sharp instances with one perturbed leaf & $8\,192$\\
Failed instances & $0$\\
\bottomrule
\end{tabular}
\end{center}

Complete records were kept for $319$ instances, selected deterministically (all indices below $64$ and all indices divisible by $257$). An independently written program in Python reads only the printed parent arrays, heights and weights, rebuilds the kernels from ancestor paths, and recomputes in exact integer arithmetic all energies, leaf masses, thresholds, profile inequalities, cover costs and relation distortions, with an independent leaf-map enumeration. Each optimal cover cost was checked by two methods, shortest paths on masks and an exact bounded circulation with residual-potential certificates. The replay checked $420\,955$ pair-profile inequalities, $24\,145$ diagonal inequalities, $1\,595$ covers and $63\,399$ pairs of leaf maps, with no disagreement. Every distinct selected relation was then converted into explicit interleaving maps by the construction of Lemma~\ref{lem:p2-relation-interleaving}: $392$ relation certificates gave $784$ maps, which passed $8\,426$ exact checks of edge compatibility, composition at vertices, and evaluation at interior points of edges and rays. A further exact program compared $160$ cover problems with the $14\,002$ edge subsets obtained by exhaustive enumeration and checked $640$ power certificates and $32$ sharp ray certificates, with $365\,780$ pair checks and $13\,516$ diagonal checks and no violation.

The CUDA program uses integer arithmetic only, so its results do not depend on the device. Compiled for a CPU with the stand-in for the CUDA runtime described in Section~\ref{sec:p2-code}, the same source reproduces the $319$ complete records and every count of the table above. The archive also records an earlier development run, with inputs generated on the device, that failed its self-consistency checks; it is not used, and the reported run generates and retains its inputs on the host.

These computations check the stated inequalities and their implementation on finite instances. They do not prove a theorem by sampling, do not replace the analytic sharpness proofs, and do not compute global Gromov--Wasserstein optimizers; the proofs cover irrational marginals, every real $q>0$, and discontinuous monotone losses beyond the five used here.

\subsection{Structural transport experiments}
\label{sec:p4-computation}

The results above are proved analytically. An exhaustive computation was run to test them on small trees, where every permutation coupling can be enumerated; the code and outputs are in the folder \texttt{lca\_transport} of the code archive (Section~\ref{sec:p2-code}).

\subsubsection{Exhaustive enumeration}
\label{subsec:p4-computation-gpu}

The archived computation used an NVIDIA GeForce RTX~3050 laptop GPU (6~GB, CUDA~12.9). A deterministic Python generator with seed $20261201$ produced $33$ pairs of trees with $N=5$, $7$ and $9$ sampled vertices, including perturbations of one leaf, perturbations of one merger, height changes of both signs without order reversals, and pairs with different topologies. With uniform marginals, Proposition~\ref{str:extreme-optimum} reduces the minimization of $F_q$ to permutations. The CUDA program enumerated all $4\,048\,440$ permutations of these instances, with $326\,075\,640$ comparisons of kernel entries. For each finite exponent $q=1,2,3,4$ it stored the integer numerator $\sum_{i,k}|U_{ik}-V_{\sigma(i)\sigma(k)}|^q$; the objective $F_q$ is this numerator divided by $N^2$. For $q=\infty$ it stored the maximal discrepancy. Integer accumulation was guarded by bounds on the supplied inputs. The program also tested $4\,096$ concavity inequalities $F_q(\frac12(\pi+\pi'))\ge\frac12(F_q(\pi)+F_q(\pi'))$ on random pairs of feasible couplings. All $4\,096$ inequalities held; $4\,093$ had a strictly positive gap and the remaining three, all at $q=1$, had gap zero, as allowed by Proposition~\ref{str:strict-concavity}.

\subsubsection{Independent replay}
\label{subsec:p4-computation-cpu}

An independent CPU replay in exact arithmetic recomputed the costs of the $165$ permutations reported as minimizers by the archived GPU run, checked $45$ instances of the exact formulas of Appendix~\ref{str:exact-formulas}, re-enumerated the $1\,320$ permutations of the instances of size five, and verified the block decomposition of $446$ sublevel indicator matrices used in Lemma~\ref{str:sublevel-psd}. It also recomputed all six permutations in the order-reversal example of Example~\ref{str:order-counterexample}, as well as all $4\,096$ recorded concavity gaps. No discrepancy occurred. The CPU replay verifies the reported witness costs at sizes seven and nine; it does not independently re-enumerate every permutation at those sizes. Their exhaustive-minimum claim rests on the enumeration by the CUDA program. That enumeration was repeated on a CPU with the same source (Section~\ref{sec:p2-code}) and returned the archived minima and minimizing permutations for all $33$ pairs; this repeats the computation with the same code and is not an independent implementation. For the common-tree cases satisfying the order hypothesis, the analytical formula supplies an independent optimality certificate.

These computations concern specific small instances and do not replace the proofs; they confirm that the exhaustive minimum over permutations agrees with the closed formulas whenever the latter apply.

\section{Code availability and reproducibility}
\label{sec:p2-code}
The computations of Section~\ref{sec:p2-computation} test the constructive certificate and the closed-form values on finite instances; none of them is used in a proof. The code, the recorded outputs and the instructions for running them are archived on Zenodo under the MIT license~\cite{codeII}, \doi{10.5281/zenodo.24992111}.

\emph{Exact checks.} A Python program that uses only the standard library and exact rational arithmetic tests Proposition~\ref{thm:p2-monotone-loss} and Lemmas~\ref{lem:p2-pair-profiles}--\ref{lem:p2-relation-interleaving} on pseudo-random instances generated from a fixed seed, and recomputes the closed-form values of Propositions~\ref{prop:p2-leaf-distance}, \ref{prop:p2-sharp-loss}, \ref{thm:p2-ray-sharpness}, \ref{prop:p2-protected-critical-di}, \ref{prop:p2-critical-sharp-loss} and~\ref{thm:p2-interval-realization}, Lemma~\ref{lem:p2-mass-floor} and Examples~\ref{str:infinity-tie} and~\ref{str:order-counterexample}.

\emph{GPU computations and replays.} The archive contains the two exact-integer CUDA programs of Sections~\ref{subsec:p2-computation-instances}--\ref{sec:p4-computation}, their recorded outputs, the independent replays in exact arithmetic on the CPU, the exact minimum-cost circulation of Section~\ref{sec:p2-mincost-implementation} and the program that builds the explicit interleaving maps of Lemma~\ref{lem:p2-relation-interleaving} from the selected covers. Two recorded programs also check inequalities of earlier versions of the arguments, with weaker constants; the archive identifies them.

\emph{Execution of the CUDA sources on a CPU.} The archive includes a header that stands in for the CUDA runtime: a kernel launch becomes a loop over the blocks and their threads, with the synchronization barrier of a block respected. With it, a standard C++ compiler builds both CUDA programs, and their output is compared with the recorded GPU output record by record. Every record agrees: the $319$ complete records and all counts of Section~\ref{subsec:p2-computation-results}, and, for Section~\ref{sec:p4-computation}, the minima over all $4\,048\,440$ permutations with their minimizing permutations, the $4\,096$ concavity gaps and the summary counts; only the device name, the CUDA version and the timings differ. The recorded outputs are distributed unchanged, with the hashes stored at the time of the first experiment. Those hashes show that five of its six programs were revised after the recorded run; the archive lists them next to the hashes of the distributed files and does not present the distributed sources as those of the recorded run. That they reproduce the recorded outputs is established by this execution and by the replays.

\emph{How to run.} In the archive, the command \texttt{python run\_all.py} reruns every computation that does not need a GPU, including the execution of the CUDA sources on the CPU, and compares the outputs with the recorded ones. It needs Python~3.10 or later and NumPy, and takes about half a minute; the CPU execution of the CUDA sources also needs a C++17 compiler on a POSIX system and is skipped without one. Repeating the runs on a GPU requires an NVIDIA GPU and the CUDA toolkit.

\section{Concluding remarks}
\label{sec:p2-discussion}
Theorems~\ref{thm:p2-A}--\ref{thm:p2-E} answer the quantitative question raised by Pegoraro and Secchi for least-common-ancestor kernels: they give the sharp inverse comparison under a lower leaf-mass bound, prove failure of an inverse modulus on the unrestricted class when leaf masses may vanish, and establish structural results for optimal couplings. Their consequences are collected here.

\emph{Sharp dependence on the minimum leaf mass.} Theorem~\ref{thm:p2-A} gives $\eta^2\varphi(d_I)\le C_\varphi(\pi)$ for every coupling and every nondecreasing loss, without convexity, continuity or optimality of the coupling. The extremal families show that the factor $2$ and the exponent $2/q$ in $d_I\le2\eta^{-2/q}\GW_q$ cannot be improved in a uniform comparison depending only on $\eta$ and $q$. They also show why the tail certificate requires a strict inequality. At $q=\infty$ the mass parameter disappears and the sharp comparison is $d_I\le2\GW_\infty$. The proof is constructive: a coupling supplies a leaf cover, and the cover supplies two explicit interleaving maps.

\emph{Vanishing leaf masses permit the predicted attenuation.} Theorem~\ref{thm:p2-C} confirms the prediction in Pegoraro and Secchi's Remark~7 by proving a stronger failure of every inverse modulus in the stated encoding: on one fixed interval, with normalized ranges, every mesh vertex critical and uniform probabilities, the interleaving distance stays equal to $\delta/5$ while $\GW_q$ tends to zero. Together with Theorem~\ref{thm:p2-A}, this gives a sharp uniform distinction for the classes considered here: a fixed positive leaf-mass floor gives the inverse estimate, whereas removing that uniform constraint permits fixed geometric separation with vanishing transport distortion. It does not assert that a leaf-mass floor is necessary for every restricted family admitting an inverse estimate. For the weighting classes of Theorem~\ref{thm:p2-B}, the exact constants are $2N^{2/q}$ for uniform weights and $2t_N^{-4/q}$ for balanced weights; both are attained by the stated critical-vertex families. When $q=q_N$ may vary with $N\to\infty$, the uniform constants stay bounded precisely when $q_N/\log N$ stays bounded away from zero. For unanchored path-distance kernels, a vertical translation is invisible to every transport functional, so the inverse comparison cannot be transferred to that encoding (Proposition~\ref{prop:p2-path-translation}).

\emph{Certificates from computed plans.} Every nonnegative table with positive actual mass at each leaf bounds $d_I$ by $(F_q(K)/m_L^2)^{1/q}$, using its actual masses and unregularized energy. No exact prescribed marginals or optimizer guarantee is needed. For rational heights and weights and positive integer $q$, the exact circulation returns explicit interleaving maps with a rational parameter (Theorem~\ref{thm:p2-D}). Entropic regularization enters through the energy-bias bound $\lambda\min\{H(p),H(r)\}+\epsilon_{\mathrm{opt}}$, under the stated global-gap hypothesis.

\emph{Extreme optimal couplings exist for LCA kernels.} Independently of leaf masses, Theorem~\ref{thm:p2-E} shows that every Monge scalar cost gives a concave objective on LCA kernels. There is therefore an extreme global optimizer, and a scaled-permutation optimizer for equal-size uniform marginals. For geometrically distinct samples and $1<q<\infty$, strict concavity further implies that every global or local minimizer is extreme. General Monge costs need not have this stronger property, as Example~\ref{str:strictness-limits} shows. On a common tree without global height-order reversals the identity attains the scalar lower bound, which gives the closed formulas of Theorem~\ref{str:exact-identity}.

\emph{Further questions.} The exact enumeration of leaf maps is exponential in the numbers of leaves, and the exact cycle-cancellation implementation is finite but not claimed to be strongly polynomial; faster certified implementations can use the same mathematical certificate. The entropic estimate bounds objective values; a rate for the distance between optimizing plans would need further information, such as an isolated optimum or a quantitative growth condition. For shortest-path kernels the translation obstruction concerns the unanchored encoding; the companion manuscript~\cite[Proposition~4.6]{compV} proves an inverse comparison for squared losses when the feature cost controls squared absolute-height differences, including a multiscale version, while optimal constants, other exponents and weaker feature assumptions remain open. The non-atomic extension is developed in~\cite{compIII}, where descendant masses after length erasure replace positive leaf atoms and yield sharp inverse moduli. On the structural side, the results locate optimal couplings among extreme points but do not say which extreme point is optimal in general. On a common tree with a common probability vector the identity remains feasible when some height orders are reversed, but Theorem~\ref{str:exact-identity} no longer guarantees its optimality, although it may still be optimal, as Proposition~\ref{str:one-sided-one} shows at exponent one; if the two probability vectors differ, the identity is not feasible. A characterization of the optimal extreme plan in terms of the two trees and their masses would complement the finite search with a structural description. The reduction to extreme points does not remove the combinatorial growth of the search, and no polynomial-time algorithm or complexity classification for the general finite LCA-kernel problem is claimed. Strict concavity does not exclude nonextreme stationary points, does not give convergence of a particular local algorithm, and does not apply unchanged after entropic regularization; guarantees for particular alternating schemes or rounding procedures require additional analysis.

\appendix

\section{Structural transport: setting and additional notation}\label{str:setting}

Appendices~\ref{str:setting}--\ref{str:exact-formulas} retain the LCA-height and transport
normalization conventions of Section~\ref{subsec:p2-definitions}, while
relaxing the sampling assumptions for the structural statements.
Fix finite lists $x_1,\ldots,x_n\in T$ and $y_1,\ldots,y_m\in G$.
The corresponding index sets are $\{1,\ldots,n\}$ and
$\{1,\ldots,m\}$; the lists may contain repeated geometric points.
There is no leaf-covering or positive leaf-mass requirement in these
appendices. Let $p,r$ be arbitrary probability vectors on the two lists,
and set
\[
 U_{ik}=h_T(x_i\vee x_k),\qquad
 V_{j\ell}=h_G(y_j\vee y_\ell).
\]
The retained diagonal entries are $U_{ii}=h_T(x_i)$ and
$V_{jj}=h_G(y_j)$. The arguments use only the finite spans of these
sampled points, so they apply equally to a finite rooted geometric
tree and to its extension by an upward ray. Distinctness of the
sampled geometric points is imposed only in the strictness results.

The transport polytope $\Pi(p,r)$, its support, and the GW normalization
are as in Section~\ref{subsec:p2-definitions}, now applied to these lists.
The nonemptiness, compactness, and attainment arguments there use only
finiteness and the marginal constraints; they do not use leaf coverage.
For a statement written inside the braces, the indicator
$\mathbf1_{\{\cdots\}}$ is one when the statement holds and zero otherwise. Write $\mathbf1_d$ for the vector of $d$ ones
and $Y^{\mathsf T}$ for the transpose of a real matrix $Y$.
The fixed-marginal affine space, which allows negative entries, is
\begin{equation}\label{str:transport-polytope}
 \mathcal A(p,r)=\{Y\in\mathbb R^{n\times m}:
 Y\mathbf1_m=p,\ Y^{\mathsf T}\mathbf1_n=r\}.
\end{equation}
The difference $Z$ of two such matrices has zero row and column sums.
For a square matrix $Y$, let $\operatorname{tr}(Y)=\sum_iY_{ii}$.
For any real matrix $Y$, the Frobenius norm is
$\|Y\|_F=(\sum_{i,j}Y_{ij}^2)^{1/2}$; hence
$\|Y\|_F^2=\operatorname{tr}(YY^{\mathsf T})$.
A symmetric matrix $S$ is positive semidefinite when
$z^{\mathsf T}Sz\ge0$ for every $z$, and is positive definite on a
linear subspace when this inequality is strict for each nonzero vector
in that subspace. Orthogonality below uses the Euclidean inner product
$\langle z,w\rangle=z^{\mathsf T}w$.

For any real-valued scalar cost $c$ on the finite kernel-value grid,
including costs that take negative values, define
\begin{equation}\label{str:general-objective}
 \mathcal F_c(\pi)=\sum_{i,k=1}^n\sum_{j,\ell=1}^m
 c(U_{ik},V_{j\ell})\pi_{ij}\pi_{k\ell}.
\end{equation}
For $c_q(a,b)=|a-b|^q$, this is the existing power energy:
$\mathcal F_{c_q}=F_q=C_{t\mapsto t^q}$.
The support distortion $\rho(\operatorname{supp}\pi)$ is the one already
defined in Section~\ref{subsec:p2-definitions}. Thus
\begin{align}
 \GW_q((U,p),(V,r))&=\tfrac12\bigl(\min_{\pi\in\Pi(p,r)}F_q(\pi)\bigr)^{1/q},
 &&0<q<\infty,\label{str:gw-finite}\\
 \GW_\infty((U,p),(V,r))&=\tfrac12\min_{\pi\in\Pi(p,r)}\rho(\operatorname{supp}\pi).
 \label{str:gw-infinity}
\end{align}
The explicit marginal arguments in these displays clarify their role;
they have the same meaning as the suppressed-marginal notation elsewhere.
For $q<1$ this continues to denote only a distortion functional.

If $p_i=0$, nonnegativity and $\sum_j\pi_{ij}=0$ force row $i$ to be zero.
If $r_j=0$, the same argument forces column $j$ to be zero. Such rows
and columns can therefore be deleted from feasible plans without
changing their objectives. Put
$n_+=|\{i:p_i>0\}|$ and $m_+=|\{j:r_j>0\}|$; both are positive.

A real function $\mathcal G$ is concave on a convex set if
$\mathcal G((1-\theta)Y+\theta Y')\ge(1-\theta)\mathcal G(Y)+\theta\mathcal G(Y')$ for
$0\le\theta\le1$. It is strictly concave if this inequality is strict
when $Y\ne Y'$ and $0<\theta<1$. The function $\mathcal G$ is convex,
respectively strictly convex, when $-\mathcal G$ is concave, respectively
strictly concave.
A feasible point $Y$ is extreme if
$Y=(1-\theta)Y^0+\theta Y^1$, $0<\theta<1$, with feasible endpoints
forces $Y^0=Y^1=Y$.

\section{Concavity and extreme optimizers}
\label{str:appendix}

The objective of a Gromov--Wasserstein problem is a quadratic form in the coupling and is in general neither convex nor concave. For LCA kernels the indicator matrices of sublevel sets are positive semidefinite. The nonadditive part of a Monge scalar cost is the negative of a nonnegative combination of products of sublevel indicators. Concavity follows from that expansion, and the existence and structure of extreme optimizers follow from concavity.

\subsection{Positive semidefinite sublevel matrices}\label{str:sublevels}
The key structural fact about LCA kernels is that the indicator matrix of each of their sublevel sets is a sum of block indicators, hence positive semidefinite.

For a real threshold $t$, introduce the two sublevel matrices
\[
 S^U(t)=(\mathbf 1_{\{U_{ik}\leq t\}})_{i,k=1}^n,
 \qquad
 S^V(t)=(\mathbf 1_{\{V_{j\ell}\leq t\}})_{j,\ell=1}^m.
\]

\begin{lemma}[LCA sublevels]\label{str:sublevel-psd}
For every $t\in\mathbb R$, the symmetric matrices $S^U(t)$ and
$S^V(t)$ are positive semidefinite.
\end{lemma}

\begin{proof}
For every pair of sampled points, the common ancestor lies above each
point.  Hence $U_{ik}\geq\max\{h_T(x_i),h_T(x_k)\}$.  If
$h_T(x_i)>t$, every entry of row $i$ and, by symmetry, column $i$ of $S^U(t)$
is zero.

Consider the remaining labels, for which $h_T(x_i)\leq t$.  In a tree,
the unique simple path from $x_i$ to $x_k$ rises to $x_i\vee x_k$ and
then descends to $x_k$.  Its maximal height is exactly $U_{ik}$.
Therefore this path lies in the sublevel set
$T_{\leq t}=\{x:h_T(x)\leq t\}$ if and only if $U_{ik}\leq t$.
To justify the connectedness implication explicitly, an interior point
of the unique path separates its endpoints into different components
when removed from the tree.  A connected subset containing both
endpoints cannot omit that separating point.  Thus a connected
subset of a tree contains the entire path between its points.
It follows that $U_{ik}\leq t$ is equivalent to the two points lying
in the same connected component of $T_{\leq t}$.  Membership in a
common component is an equivalence relation on the remaining labels.
Let $\mathcal P_t$ be its collection of nonempty classes, and view the
indicator $\mathbf 1_\Xi$ of a class $\Xi$ as a vector in $\mathbb R^n$,
with zero entries outside $\Xi$.  The preceding equivalence proves the
entrywise identity
\[
 S^U(t)=\sum_{\Xi\in\mathcal P_t}\mathbf 1_\Xi\mathbf 1_\Xi^{\mathsf T}.
\]
For any $z\in\mathbb R^n$, multiplication by $z$ on both sides gives
\[
 z^{\mathsf T}S^U(t)z
 =\sum_{\Xi\in\mathcal P_t}
       (\mathbf 1_\Xi^{\mathsf T}z)^2
 =\sum_{\Xi\in\mathcal P_t}\left(\sum_{i\in \Xi}z_i\right)^2\geq0.
\]
This is the definition of positive semidefiniteness.  Applying the same
path criterion to the samples in $G$ gives
$S^V(t)=\sum_{\Xi'}\mathbf 1_{\Xi'}\mathbf 1_{\Xi'}^{\mathsf T}$, where $\Xi'$
ranges over the nonempty target-label classes in components of
$G_{\leq t}$.  For every $w\in\mathbb R^m$, its quadratic form is
$\sum_{\Xi'}(\sum_{j\in \Xi'}w_j)^2\geq0$.  This proves the second assertion.
\end{proof}

The lemma concerns the sublevel matrices, not the original matrix $U$.
No positivity assertion for $U$ itself is required.

\subsection{The finite Monge expansion and concavity}\label{str:monge-expansion}
The mixed-difference characterization of Monge matrices is classical; see Fiedler~\cite[Theorem~2.2 and Lemma~2.5]{fiedler2002}. We give the finite expansion completely, including the row and column potential terms, and combine it with the LCA sublevel matrices to prove concavity for every Monge scalar cost.

\begin{definition}[Monge scalar cost]\label{str:monge-definition}
A scalar cost $c$ is Monge on the relevant sets of values if
\begin{equation}\label{str:monge-inequality}
 c(a,b)+c(a',b')\leq c(a,b')+c(a',b)
 \qquad(a\leq a',\ b\leq b').
\end{equation}
It is strictly Monge when the inequality is strict whenever $a<a'$ and
$b<b'$.
\end{definition}

\begin{lemma}[Convex difference costs]\label{str:convex-difference}
If $\psi:\mathbb R\to\mathbb R$ is convex, then
$c(a,b)=\psi(a-b)$ is Monge.  If $\psi$ is strictly convex, the
cost is strictly Monge.  In particular, $|a-b|^q$ is Monge for
$1\leq q<\infty$ and strictly Monge for $1<q<\infty$.
\end{lemma}

\begin{proof}
The function $\psi$ is evaluated on signed differences in $\mathbb R$;
no monotonicity assumption on $\psi$ is required.
If $a=a'$ or $b=b'$, the two sides of~\eqref{str:monge-inequality} are
equal.  Suppose therefore that $d=a'-a>0$ and $e=b'-b>0$, and put
$z=a-b'$.  The two uncrossed differences are $a-b=z+e$ and
$a'-b'=z+d$; the crossed differences are $a-b'=z$ and
$a'-b=z+d+e$.  Both uncrossed differences lie strictly between the two
crossed differences, and more precisely
\[
 z+e=\frac{d}{d+e}z+\frac{e}{d+e}(z+d+e),\qquad
 z+d=\frac{e}{d+e}z+\frac{d}{d+e}(z+d+e).
\]
Apply convexity to each identity and add the resulting inequalities.
The coefficients of $\psi(z)$ add to one, as do the coefficients of
$\psi(z+d+e)$.  Thus
\[
 \psi(z+e)+\psi(z+d)
       \leq\psi(z)+\psi(z+d+e),
\]
which is precisely~\eqref{str:monge-inequality}.  If $\psi$ is
strictly convex, both convexity inequalities used above are strict
because their coefficients belong to $(0,1)$ and their endpoints are
different.  This proves the strict assertion.  For $q=1$, the triangle
inequality gives
$|(1-\theta)s+\theta t|\leq(1-\theta)|s|+\theta|t|$ for
$0\leq\theta\leq1$, which is convexity of the absolute value.
For $q>1$, $|s|^q$ is differentiable on all of $\mathbb R$; its
derivative is $q\operatorname{sgn}(s)|s|^{q-1}$, with derivative zero
at $s=0$.  Here $\operatorname{sgn}(s)$ is $-1$, $0$, or $1$
according as $s<0$, $s=0$, or $s>0$.  This derivative is strictly
increasing: it increases on each half-line and is negative on the
negative half-line and positive on the positive half-line.  To see
explicitly that this implies strict convexity, take $s<w<t$.
The mean value theorem applied separately on $[s,w]$ and $[w,t]$
gives strictly ordered secant slopes
\[
 \frac{|w|^q-|s|^q}{w-s}
   <\frac{|t|^q-|w|^q}{t-w}.
\]
Multiplication by the positive product $(w-s)(t-w)$ and rearrangement
places $|w|^q$ strictly below the chord between $(s,|s|^q)$ and
$(t,|t|^q)$.  This is precisely strict convexity.
\end{proof}

\begin{proposition}[Concavity for Monge scalar costs]\label{str:concavity}
For LCA kernels $U,V$ and a Monge scalar cost $c$, the objective $\mathcal F_c$
is concave on $\Pi(p,r)$.  In fact, its restriction to the entire affine
space of real matrices with these row and column sums is concave.
\end{proposition}

\begin{proof}
List the distinct values of the two kernels in increasing order:
\[
 u_1<\cdots<u_{N_U},\qquad v_1<\cdots<v_{N_V}.
\]
For $1\leq a<N_U$ and $1\leq b<N_V$, set
\begin{equation}\label{str:mixed-difference}
 \mu_{ab}=c(u_a,v_{b+1})+c(u_{a+1},v_b)
          -c(u_a,v_b)-c(u_{a+1},v_{b+1}).
\end{equation}
The Monge inequality gives $\mu_{ab}\geq0$.

We first verify the required expansion rather than presuppose a
differentiability property of $c$.  Fix $1\leq\bar b\leq N_V$.  For each
$a<N_U$, summing~\eqref{str:mixed-difference} over $b=\bar b,\ldots,N_V-1$
gives
\begin{align*}
 \sum_{b=\bar b}^{N_V-1}\mu_{ab}
 &=\sum_{b=\bar b}^{N_V-1}\bigl(c(u_a,v_{b+1})-c(u_a,v_b)\bigr)\\
 &\qquad+\sum_{b=\bar b}^{N_V-1}\bigl(c(u_{a+1},v_b)-c(u_{a+1},v_{b+1})\bigr)\\
 &=c(u_a,v_{N_V})-c(u_a,v_{\bar b})
     +c(u_{a+1},v_{\bar b})-c(u_{a+1},v_{N_V}).
\end{align*}
For $1\leq\bar a\leq N_U$, next sum this identity over $a=\bar a,\ldots,N_U-1$.  The terms at intermediate
$u_a$ cancel in each of the two differences, leaving
\begin{equation}\label{str:double-telescope}
 \sum_{a=\bar a}^{N_U-1}\sum_{b=\bar b}^{N_V-1}\mu_{ab}
   =c(u_{\bar a},v_{N_V})+c(u_{N_U},v_{\bar b})-c(u_{\bar a},v_{\bar b})-c(u_{N_U},v_{N_V}).
\end{equation}
An empty sum is zero; this convention also proves the displayed
identity when $\bar a=N_U$ or $\bar b=N_V$.  If $u=u_{\bar a}$ and $v=v_{\bar b}$, the conditions
$u\leq u_a$ and $v\leq v_b$ are respectively $a\geq\bar a$ and $b\geq\bar b$.
Rearranging~\eqref{str:double-telescope} therefore yields, on the entire
finite grid,
\begin{align}
 c(u,v)
  ={}&c(u,v_{N_V})+c(u_{N_U},v)-c(u_{N_U},v_{N_V})\notag\\
    &-\sum_{a=1}^{N_U-1}\sum_{b=1}^{N_V-1}
       \mu_{ab}\mathbf 1_{\{u\leq u_a\}}
                    \mathbf 1_{\{v\leq v_b\}}.
 \label{str:grid-expansion}
\end{align}

Abbreviate $S^U_a=S^U(u_a)$ and $S^V_b=S^V(v_b)$.
The subscript here is the position in the ordered value list; the
parenthesized notation $S^U(t)$ or $S^V(t)$ denotes an actual real
threshold.  In particular, no numerical threshold $a$ or $b$ is being
substituted for $u_a$ or $v_b$.
Substitute~\eqref{str:grid-expansion} into~\eqref{str:general-objective}.
For its first term, summing $\pi_{ij}$ over $j$ and $\pi_{k\ell}$ over
$\ell$ gives $p_ip_k$.  For its second term, summing over $i$ and $k$
gives $r_jr_\ell$.  For the constant term, the sum of the products of
entries of $\pi$ is $(\sum_{ij}\pi_{ij})^2=1$.  Define the resulting
constant offset, with its dependence on the fixed kernels understood, by
\begin{align*}
 \mathcal K_c(p,r)={}&\sum_{i,k=1}^n p_ip_k c(U_{ik},v_{N_V})
       +\sum_{j,\ell=1}^m r_jr_\ell c(u_{N_U},V_{j\ell})
       -c(u_{N_U},v_{N_V}).
\end{align*}
This scalar is unrelated to the nonnegative output table denoted by
$K$ in Section~\ref{sec:p2-raw-certificate}.  We have proved
\begin{equation}\label{str:quadratic-expansion}
 \mathcal F_c(\pi)=\mathcal K_c(p,r)
       -\sum_{a=1}^{N_U-1}\sum_{b=1}^{N_V-1}
           \mu_{ab}\operatorname{tr}(S^U_a\pi S^V_b\pi^{\mathsf T}),
\end{equation}
To verify the trace in~\eqref{str:quadratic-expansion}, expand it as
\[
 \operatorname{tr}(S^U_a\pi S^V_b\pi^{\mathsf T})
   =\sum_{i,k,j,\ell}(S^U_a)_{ik}\pi_{k\ell}(S^V_b)_{\ell j}\pi_{ij}
   =\sum_{i,k,j,\ell}(S^U_a)_{ik}(S^V_b)_{j\ell}\pi_{ij}\pi_{k\ell},
\]
using the symmetry of $S^V_b$.  This is exactly the four-index term
obtained from~\eqref{str:grid-expansion}.

By Lemma~\ref{str:sublevel-psd}, $S^U_a$ and $S^V_b$ are symmetric positive
semidefinite matrices.  The spectral theorem writes any such matrix as
$S=O\Sigma O^{\mathsf T}$, where $O$ is orthogonal and $\Sigma$
is diagonal with nonnegative diagonal entries.  Its positive
semidefinite square root means
$S^{1/2}=O\Sigma^{1/2}O^{\mathsf T}$, with each diagonal entry of
$\Sigma$ replaced by its nonnegative square root.  It satisfies
$(S^{1/2})^2=S$ and $(S^{1/2})^{\mathsf T}=S^{1/2}$.
Apply this construction to $S^U_a$ and $S^V_b$.  Multiplication and the
cyclic trace identity give
\begin{equation}\label{str:trace-square}
 \operatorname{tr}(S^U_a\pi S^V_b\pi^{\mathsf T})
       =\|(S^U_a)^{1/2}\pi (S^V_b)^{1/2}\|_F^2.
\end{equation}
Indeed, the squared norm is the trace of
$(S^U_a)^{1/2}\pi S^V_b\pi^{\mathsf T}(S^U_a)^{1/2}$;
moving its last factor to the front gives the left side.  The identity
$\operatorname{tr}(XY)=\operatorname{tr}(YX)$ used here follows
by summing $\sum_{i,j}X_{ij}Y_{ji}$, and remains valid for rectangular
factors when both products are square.
Alternatively, let $\mathcal P'_{v_b}$ denote the nonempty classes of
target labels in the connected components of $G_{\leq v_b}$.
Applying the component representations in Lemma~\ref{str:sublevel-psd}
expresses the same quantity as
\[
 \sum_{\Xi\in\mathcal P_{u_a}}\sum_{\Xi'\in\mathcal P'_{v_b}}
       \left(\sum_{i\in \Xi,\ j\in \Xi'}\pi_{ij}\right)^2,
\]
which exhibits it directly as a sum of squares of linear functions.

For completeness, if $\mathcal L$ is any linear map between
finite-dimensional Euclidean spaces and $X,X'$ are two points of its
domain, expanding inner products gives
\[
 (1-\theta)\|\mathcal L(X)\|^2+\theta\|\mathcal L(X')\|^2
 -\|\mathcal L((1-\theta)X+\theta X')\|^2
 =\theta(1-\theta)\|\mathcal L(X-X')\|^2
\]
for $0\leq\theta\leq1$.  Apply this identity to each norm
in~\eqref{str:trace-square}.  The constant $\mathcal K_c(p,r)$ cancels because
$\pi,\widetilde\pi$, and their convex combination have the same row and
column sums.  With $Z=\pi-\widetilde\pi$, we obtain
\begin{align}
 &\mathcal F_c((1-\theta)\pi+\theta\widetilde\pi)
       -(1-\theta)\mathcal F_c(\pi)-\theta \mathcal F_c(\widetilde\pi)\notag\\
 &\hspace{1cm}=\theta(1-\theta)
      \sum_{a=1}^{N_U-1}\sum_{b=1}^{N_V-1}
          \mu_{ab}\|(S^U_a)^{1/2}Z(S^V_b)^{1/2}\|_F^2\geq0.
 \label{str:concavity-gap}
\end{align}
This is concavity.  None of the algebra requires nonnegative entries of
$\pi$ or $\widetilde\pi$; only their row and column sums are used.  The
affine-space assertion follows as well.  If $N_U=1$ or $N_V=1$, the sums are
empty and $\mathcal F_c$ is constant on that affine space.
\end{proof}

\subsection{Extreme plans, sparse supports, and permutations}\label{str:vertices}

The extreme-point, support, and uniform-permutation conclusions are standard transport-polytope facts; see the overview~\cite[Sections~3.1--3.5]{vayer2026}. We give the finite convex-geometric argument explicitly. This also settles the exponent $q=\infty$ by support containment, without a limiting argument.
A graph is bipartite when its vertices are divided into two parts and
every edge joins different parts.  A simple cycle is a closed edge
path with no repeated vertices other than its initial and final
vertex.  A forest is a graph with no simple cycle.  A convex
combination $\sum_{a=1}^N\theta_a Y^a$ has coefficients
$\theta_a\geq0$ with $\sum_a\theta_a=1$; coefficients equal to
zero may always be removed.

\begin{lemma}[Support forests and finite decomposition]\label{str:forest}
For $\pi\in\Pi(p,r)$, form a bipartite graph with one source vertex for
each positive $p_i$, one target vertex for each positive $r_j$, and an edge
$ij$ exactly when $\pi_{ij}>0$.  Then:
\begin{enumerate}
 \item $\pi$ is an extreme point of $\Pi(p,r)$ if and only if this graph
       has no cycle.
 \item An extreme point has at most $n_++m_+-1$ positive entries.
 \item Every feasible plan is a finite convex combination of extreme
       plans, each supported inside the support of the original plan.
 \item There are only finitely many extreme points.
\end{enumerate}
\end{lemma}

\begin{proof}
Zero marginal rows and columns have already been shown to vanish, so
they may be omitted throughout the proof.

Suppose first that the support graph has a cycle.  A simple cycle in a
bipartite graph has even length, because consecutive vertices alternate
between the two parts.  Write the cycle as $i_1,j_1,i_2,j_2,\ldots,i_d,j_d,i_1$, with distinct source
vertices $i_1,\ldots,i_d$ and distinct target vertices $j_1,\ldots,j_d$, where $d\ge2$,
and put $i_{d+1}=i_1$ and $j_0=j_d$. Let $Z$ be the matrix with
\[
 Z_{i_sj_s}=+1,\qquad Z_{i_{s+1}j_s}=-1\qquad(1\le s\le d),
\]
and zeros elsewhere; the successive edges of the cycle thus carry the alternating signs $+1,-1,+1,-1,\ldots$.
The row $i_s$ of $Z$ contains exactly the entries $+1$ (column $j_s$) and $-1$ (column $j_{s-1}$), and the
column $j_s$ contains exactly the entries $+1$ (row $i_s$) and $-1$ (row $i_{s+1}$). Thus
$Z\mathbf 1_m=0$ and $Z^{\mathsf T}\mathbf 1_n=0$.  All entries of
$\pi$ on the cycle are positive.  For $0<\varsigma_0<\min\{\pi_{ij}:Z_{ij}\ne0\}$,
\[
 \pi\pm\varsigma_0Z\ge0,\qquad(\pi\pm\varsigma_0Z)\mathbf1_m=p,\qquad
 (\pi\pm\varsigma_0Z)^{\mathsf T}\mathbf1_n=r,\qquad
 \pi=\tfrac12(\pi+\varsigma_0Z)+\tfrac12(\pi-\varsigma_0Z),
\]
and the two plans $\pi\pm\varsigma_0Z$ are distinct.  Hence $\pi$ is not extreme.

Conversely, suppose that the support graph is a forest, and write
$\pi=(1-\theta)\pi^0+\theta\pi^1$ with $0<\theta<1$ and
$\pi^0,\pi^1\in\Pi(p,r)$.  Wherever $\pi_{ij}=0$,
\[
 0=\pi_{ij}=(1-\theta)\pi^0_{ij}+\theta\pi^1_{ij},\qquad\pi^0_{ij}\ge0,\quad\pi^1_{ij}\ge0,\quad 0<\theta<1,
\]
which forces $\pi^0_{ij}=\pi^1_{ij}=0$.
The difference $Z=\pi^0-\pi^1$ is therefore supported in the forest and
has zero row and column sums.  A finite forest with an edge has a vertex of
degree one: take an endpoint of a longest simple path in any component
with an edge; an extra neighbor would either extend the path or create
a cycle.  At that degree-one vertex, the zero-sum equation contains only
one potentially nonzero entry of $Z$, so that entry is zero.  Delete the
edge.  The remaining graph is a forest, and all its row and column sums
for the remaining entries of $Z$ are still zero, because the entry just
deleted was zero.  Repeat.  There are finitely many edges, so every entry
of $Z$ is eventually shown to vanish.  Hence $\pi^0=\pi^1=\pi$, proving
extremality and assertion~1.

A connected acyclic graph has exactly one edge fewer than it has vertices.
Indeed, this is immediate for a single vertex; for more than one vertex, delete a degree-one
vertex and its single edge, apply the induction hypothesis to the
remaining connected acyclic graph, and add back the deleted edge.
Summing this identity over the connected components of the support
forest gives
\[
 |\operatorname{supp}\pi|
    =n_++m_+-(\text{number of components})
    \leq n_++m_+-1.
\]
This proves assertion~2.

To prove assertion~3, we refine the cycle construction.  For a cycle
matrix $Z$ as above, put
\begin{gather*}
 \varsigma_+=\min_{Z_{ij}=-1}\pi_{ij}>0,\qquad
 \varsigma_-=\min_{Z_{ij}=+1}\pi_{ij}>0,\\
 \pi^+=\pi+\varsigma_+Z,\qquad \pi^-=\pi-\varsigma_-Z.
\end{gather*}
The chosen minima make both plans nonnegative.  The zero row and column
sums of $Z$ preserve the marginals.  No new positive entry occurs
outside $\operatorname{supp}\pi$, because $Z$ vanishes there.  At least
one entry becomes zero in each plan, by the defining minimum.  Thus
both plans have strictly fewer positive entries than $\pi$.  Moreover
\begin{equation}\label{str:cycle-decomposition}
 \pi=\frac{\varsigma_-}{\varsigma_++\varsigma_-}\pi^+
           +\frac{\varsigma_+}{\varsigma_++\varsigma_-}\pi^-,
\end{equation}
because
\[
 \frac{\varsigma_-}{\varsigma_++\varsigma_-}(\pi+\varsigma_+Z)
 +\frac{\varsigma_+}{\varsigma_++\varsigma_-}(\pi-\varsigma_-Z)
 =\pi+\frac{\varsigma_-\varsigma_+-\varsigma_+\varsigma_-}{\varsigma_++\varsigma_-}\,Z=\pi .
\]
If a resulting support still contains a cycle, apply the construction
again.  Along every branch of this procedure, the number of positive
entries decreases at least by one at each step.  It can decrease only
finitely many times.  The resulting finite binary decomposition has
terminal plans with acyclic supports, hence extreme plans by
assertion~1.  Successive substitution
of~\eqref{str:cycle-decomposition} expresses the original plan as a
finite convex combination of them.  All coefficients are positive and
sum to one, and every terminal support is contained in the original
support.

Finally, there are only finitely many subsets of the $n_+m_+$ possible
edges.  A given forest support can support at most one feasible plan:
the difference of two such plans has zero row and column sums and is
supported on a forest, so the same degree-one deletion argument forces
the difference to vanish.  Every extreme plan has a forest support, so
there are finitely many extreme plans.  This proves assertion~4.
\end{proof}

\begin{lemma}[Uniform vertices]\label{str:uniform-vertices}
If $n=m=N$ and $p_i=r_j=1/N$ for every $i,j$, the extreme points of
$\Pi(p,r)$ are exactly the plans $P_\sigma/N$, where $\sigma$ is a
permutation of $\{1,\ldots,N\}$ and
$(P_\sigma)_{ij}=\mathbf 1_{\{j=\sigma(i)\}}$.
\end{lemma}

\begin{proof}
Take an extreme plan.  Its support is a forest by
Lemma~\ref{str:forest}.  Each component contains an edge because every
row and column has positive mass.  Choose a degree-one vertex in one
component.  Its unique incident edge must carry mass $1/N$, since this
is the full mass of its row or column.  The neighboring vertex also has
total mass $1/N$.  The same edge therefore exhausts that neighboring
mass, and nonnegativity prevents any other positive edge at the
neighbor.  The component consists of exactly these two vertices and
their single edge.  Repeating this reasoning for every component shows
that each row is joined to exactly one column and each column to
exactly one row.  The resulting bijection is a permutation $\sigma$,
and the plan is $P_\sigma/N$.  Conversely, every such plan is feasible
and has a support consisting of disjoint edges, hence a forest; it is
extreme by Lemma~\ref{str:forest}.
\end{proof}

\begin{proposition}[Existence of extreme optimizers]\label{str:extreme-optimum}
For LCA kernels and any Monge scalar cost $c$, there is an extreme plan
minimizing $\mathcal F_c$.  Consequently, for every $1\leq q<\infty$ there is an
extreme plan attaining $\GW_q$.  There is also an extreme plan attaining
$\GW_\infty$; this last assertion holds for arbitrary finite kernels,
without an LCA or Monge hypothesis.  Each of these extreme optimizers
has at most $n_++m_+-1\leq n+m-1$ positive entries.  If the two
probability vectors are uniform and have the same length, at least one
optimizer is a scaled permutation.
\end{proposition}

\begin{proof}
For a finite Monge cost, write any feasible plan as
$\pi=\sum_{s=1}^{N_{\rm ext}}\theta_s\pi^s$ using
Lemma~\ref{str:forest}, where the $\pi^s$ are extreme, $\theta_s>0$,
and $\sum_s\theta_s=1$.  Repeated application of the two-point
concavity inequality in Proposition~\ref{str:concavity} gives
\[
 \mathcal F_c(\pi)\geq\sum_{s=1}^{N_{\rm ext}}\theta_s\mathcal F_c(\pi^s)
               \geq\min_{1\leq s\leq N_{\rm ext}}\mathcal F_c(\pi^s).
\]
For the first inequality, induction on the number of terms is
explicit: if more than one term is present, write the combination as
$\theta_1\pi^1+(1-\theta_1)\widehat\pi$, where
$\widehat\pi=\sum_{s\geq2}\theta_s\pi^s/(1-\theta_1)$ is a
feasible convex combination.  Apply two-point concavity, and then
apply the induction hypothesis to $\widehat\pi$.
The second inequality holds because an average with nonnegative
coefficients summing to one cannot be smaller than the smallest
averaged number.
The finite set of all extreme plans is nonempty by the same
decomposition lemma.  Its minimum cost exists and, by the preceding
inequality for every feasible $\pi$, is the minimum over the whole
polytope.  The case $F_q$, $q\geq1$, follows from
Lemma~\ref{str:convex-difference}; taking the increasing $q$th root and
multiplying by $1/2$ do not change the set of minimizers.

For $q=\infty$, use the additional support property in
Lemma~\ref{str:forest}.  Every extreme plan $\pi^s$ used in the
decomposition satisfies
$\operatorname{supp}\pi^s\subseteq\operatorname{supp}\pi$.  The maximum that defines $\rho(\operatorname{supp}\pi^s)$ is therefore taken over a subset of the pairs
that define $\rho(\operatorname{supp}\pi)$:
\[
 \rho(\operatorname{supp}\pi^s)
 =\max_{(i,j),(k,\ell)\in\operatorname{supp}\pi^s}|U_{ik}-V_{j\ell}|
 \le\max_{(i,j),(k,\ell)\in\operatorname{supp}\pi}|U_{ik}-V_{j\ell}|
 =\rho(\operatorname{supp}\pi).
\]
Let $\rho_{\rm ext}$ be the least value of the support distortion among the finitely many extreme plans.
For any feasible $\pi$ and any extreme plan $\pi^s$ of its decomposition,
\[
 \rho_{\rm ext}\le\rho(\operatorname{supp}\pi^s)\le\rho(\operatorname{supp}\pi).
\]
Thus an extreme plan attaining $\rho_{\rm ext}$ is globally optimal.  This argument uses only
finite supports and the fixed marginal constraints, so it applies to
arbitrary finite kernels.

The support bound is assertion~2 of Lemma~\ref{str:forest}.  The uniform
conclusion follows from Lemma~\ref{str:uniform-vertices}.
\end{proof}

\begin{remark}[Meaning of the reduction]\label{str:vertex-limitations}
With nonuniform marginals, an extreme plan may split a row among several
columns.  For example, with $p=(1/2,1/2)$ and $r=(1/4,3/4)$, the plan
$\bigl(\begin{smallmatrix}1/4&1/4\\0&1/2\end{smallmatrix}\bigr)$ has a
tree support and is extreme, but its first row splits its mass.
Thus extremality alone does not imply transport by a map.  Furthermore,
reducing an optimization to a finite set of vertices or to $N!$
permutations does not supply a polynomial-time algorithm.
\end{remark}

\subsection{Strictness for distinct geometric samples}\label{str:strictness}
For geometrically distinct samples, the LCA kernel is strictly negative on zero-sum vectors; this upgrades concavity to strict concavity for powers $q>1$.

The zero-sum subspace of $\mathbb R^d$ will be denoted by
\[
 \mathbf 1_d^\perp=\{z\in\mathbb R^d:\mathbf 1_d^{\mathsf T}z=0\}.
\]
The superscript $\perp$ means orthogonality for the Euclidean inner
product.  A symmetric matrix has strict negative type on the sample
set when its quadratic form is strictly negative on every nonzero
vector in this subspace.

The strict negative type of finite metric trees is established in the literature; see Doust and Weston~\cite[Theorem~4.16]{doust2008}. The following edge-cut proof is included to make the sampled-point and zero-sum hypotheses explicit and to derive the corresponding statement for the LCA-height kernel.

\begin{lemma}[Strict negative type of sampled tree distance]\label{str:strict-tree}
Assume $x_1,\ldots,x_n$ are geometrically distinct.  Let
$\Delta=(\Delta_{ik})_{i,k=1}^n$ be their intrinsic tree-distance matrix, with
length on an ancestral segment
equal to the increase of height.  If $z\in\mathbb R^n$ is nonzero and
$\mathbf 1_n^{\mathsf T}z=0$, then
$z^{\mathsf T}\Delta z<0$ and $z^{\mathsf T}Uz<0$.
\end{lemma}

\begin{proof}
When $n=1$, there is no nonzero zero-sum vector, so the assertion is
vacuous.  Suppose $n\geq2$.  Take the smallest connected subtree
containing all sampled points.  It is the union of finitely many paths
joining the samples and is therefore a finite geometric subtree.
Subdivide it at every sampled point, at every least common ancestor
of two samples, and at every branch point.  Including the least
common ancestor of all samples, which is the highest point of the
subtree, ensures that even a degree-two turn at the top of
this subtree is a vertex.  Every resulting edge is consequently an
ancestral segment.  This produces a finite combinatorial tree
whose edges $e$ have positive lengths $\ell_e$.  The edge lengths are
positive because different endpoints of an ancestral segment have
different heights.  Removing edge $e$ separates the samples into two
sets; choose either one and denote its index set by $\Xi_e$.

The path from $x_i$ to $x_k$ traverses edge $e$ exactly when one of its
endpoints lies on each side of that edge.  Therefore
\[
 \Delta_{ik}=\sum_e\ell_e
             |\mathbf 1_{\Xi_e}(i)-\mathbf 1_{\Xi_e}(k)|.
\]
For an arbitrary subset $\Xi$ of sample indices and a zero-sum vector $z$,
the factor $|\mathbf 1_\Xi(i)-\mathbf 1_\Xi(k)|$ equals $1$ when exactly one of the indices $i,k$ lies in
$\Xi$, and $0$ otherwise.  Consequently
\begin{align*}
 \sum_{i,k}z_iz_k|\mathbf 1_\Xi(i)-\mathbf 1_\Xi(k)|
   &=\sum_{i\in\Xi}\sum_{k\notin\Xi}z_iz_k+\sum_{i\notin\Xi}\sum_{k\in\Xi}z_iz_k
    =2\left(\sum_{i\in \Xi}z_i\right)
         \left(\sum_{k\notin \Xi}z_k\right)\\
   &=-2\left(\sum_{i\in \Xi}z_i\right)^2,
\end{align*}
where the last equality uses $\sum_{k\notin\Xi}z_k=-\sum_{i\in\Xi}z_i$, that is, the total sum zero.  Summing over the
edges gives
\begin{equation}\label{str:tree-cut-formula}
 z^{\mathsf T}\Delta z=-2\sum_e\ell_e
                        \left(\sum_{i\in \Xi_e}z_i\right)^2.
\end{equation}

We check that equality can hold only for $z=0$.  If the right side of
\eqref{str:tree-cut-formula} is zero, every cut sum is zero, because all
edge lengths are positive.  The complementary cut sum is also zero,
because the total sum is zero.  Assign weight $z_i$ to the vertex
$x_i$ of the subdivided tree and weight zero to each unsampled vertex.
Distinctness of the sampled points ensures that no two coefficients
are assigned to the same vertex.  A leaf vertex is separated from all
other vertices by its unique edge $e$, so that $\Xi_e$ or its complement consists of the samples located at that leaf; its weight is therefore
\[
 \sum_{i\in\Xi_e}z_i=0\qquad\text{or}\qquad\sum_{i\notin\Xi_e}z_i=-\sum_{i\in\Xi_e}z_i=0 .
\]  Delete that leaf and edge.  Every cut sum in the remaining tree
is unchanged: it differs from its old value only by weights of deleted
vertices, which have been shown to be zero.  Delete leaves repeatedly.
Every deleted weight is zero by the same argument.  The final vertex
also has weight zero because the total weight was zero and every other
weight was zero.  Thus all $z_i$ vanish.  This proves strict negativity
of $z^{\mathsf T}\Delta z$ for nonzero zero-sum $z$.

Put $h_i=h_T(x_i)$ and $h=(h_i)_{i=1}^n$, regarded as a column
vector.
The path from $x_i$ to $x_k$ consists of an
ancestral segment of length $U_{ik}-h_i$ and another of length
$U_{ik}-h_k$.  Hence
\[
 \Delta_{ik}=(U_{ik}-h_i)+(U_{ik}-h_k)=2U_{ik}-h_i-h_k,
 \qquad\text{that is,}\qquad
 \Delta=2U-h\mathbf 1_n^{\mathsf T}-\mathbf 1_nh^{\mathsf T}.
\]
For a zero-sum vector $z$ the last two terms disappear, because each contains a factor $\mathbf 1_n^{\mathsf T}z=0$:
\[
 z^{\mathsf T}\Delta z
 =2z^{\mathsf T}Uz-(z^{\mathsf T}h)(\mathbf 1_n^{\mathsf T}z)-(z^{\mathsf T}\mathbf 1_n)(h^{\mathsf T}z)
 =2z^{\mathsf T}Uz .
\]
Thus $z^{\mathsf T}Uz=\tfrac12z^{\mathsf T}\Delta z<0$ for every nonzero zero-sum $z$.
\end{proof}

\begin{proposition}[Strict concavity and all optimizers]\label{str:strict-concavity}
Suppose that the sampled points in each tree are geometrically
distinct.  For $1<q<\infty$, $F_q$ is strictly concave in every nonzero
direction of the affine space with fixed row and column sums.  Every
minimizer is therefore extreme.  If both marginals are uniform of
equal cardinality, every minimizing plan is a scaled permutation.
Tied heights at distinct incomparable sampled points are allowed.
\end{proposition}

\begin{proof}
If $n=1$ or $m=1$, the fixed marginal equations determine every entry
of the coupling.  The affine space has no nonzero direction, and its
unique feasible point is extreme.  The assertions hold in that case.
Assume henceforth that $n,m\geq2$.

Use the value lists and sublevel matrices from
Proposition~\ref{str:concavity}.  For a particular entry $U_{ik}=u_{\bar a}$,
\[
 u_{N_U}-\sum_{a=1}^{N_U-1}(u_{a+1}-u_a)
                  \mathbf 1_{\{U_{ik}\leq u_a\}}
   =u_{N_U}-\sum_{a=\bar a}^{N_U-1}(u_{a+1}-u_a)=u_{\bar a}.
\]
Thus, entrywise,
\begin{equation}\label{str:kernel-layer-expansion}
 U=u_{N_U}\mathbf 1_n\mathbf 1_n^{\mathsf T}
                 -\sum_{a=1}^{N_U-1}(u_{a+1}-u_a)S^U_a.
\end{equation}
Let $\Psi_U=\sum_{a=1}^{N_U-1}S^U_a$.  For a nonzero zero-sum vector $z$,
Lemma~\ref{str:strict-tree} and~\eqref{str:kernel-layer-expansion} imply
\[
 0<-z^{\mathsf T}Uz
       =\sum_{a=1}^{N_U-1}(u_{a+1}-u_a)z^{\mathsf T}S^U_az.
\]
Every coefficient $u_{a+1}-u_a$ is positive and every quadratic form
$z^{\mathsf T}S^U_az$ is nonnegative by
Lemma~\ref{str:sublevel-psd}.  At least one of those quadratic forms
must therefore be positive.  Their unweighted sum satisfies
$z^{\mathsf T}\Psi_Uz>0$.  This proves that $\Psi_U$ is positive definite on
$\mathbf 1_n^\perp$.  By the same argument
$\Psi_V=\sum_{b=1}^{N_V-1}S^V_b$ is positive definite on
$\mathbf 1_m^\perp$.

Let $Z\ne0$ have zero row and column sums. Choose matrices $O_n$ and
$O_m$ whose columns are orthonormal bases of $\mathbf1_n^\perp$ and
$\mathbf1_m^\perp$, respectively. Thus $O_n$ has dimensions
$n\times(n-1)$ and $O_m$ has dimensions $m\times(m-1)$.
Write $\operatorname{Id}_d$ for the $d\times d$ identity matrix.
Orthonormality gives
\[
 O_n^{\mathsf T}O_n=\operatorname{Id}_{n-1},\qquad
 O_m^{\mathsf T}O_m=\operatorname{Id}_{m-1},
\]
so $O_nO_n^{\mathsf T}$ is the orthogonal projection onto
$\mathbf1_n^\perp$: it fixes $O_nw$ for every
$w\in\mathbb R^{n-1}$ because
$O_nO_n^{\mathsf T}O_nw=O_nw$, and it vanishes on every vector
orthogonal to all columns of $O_n$. The same argument applies to
$O_mO_m^{\mathsf T}$.

Every column of $Z$ has sum zero, and every row of $Z$ has sum zero.
Projecting its columns and then its rows therefore gives
\[
 O_nO_n^{\mathsf T}Z=Z,\qquad ZO_mO_m^{\mathsf T}=Z.
\]
Define the $(n-1)\times(m-1)$ matrix $Z_0=O_n^{\mathsf T}ZO_m$.
Inserting both projection identities yields
\[
 Z=O_nO_n^{\mathsf T}ZO_mO_m^{\mathsf T}
   =O_nZ_0O_m^{\mathsf T}.
\]
Since $Z\ne0$, this identity implies $Z_0\ne0$.
Define the symmetric square matrices
\[
 \Psi_{U,0}=O_n^{\mathsf T}\Psi_UO_n,\qquad
 \Psi_{V,0}=O_m^{\mathsf T}\Psi_VO_m.
\]
If $w\in\mathbb R^{n-1}$ is nonzero, then
$w^{\mathsf T}O_n^{\mathsf T}O_nw=w^{\mathsf T}w>0$, so $O_nw\ne0$ and
$O_nw\in\mathbf1_n^\perp$. Hence
\[
 w^{\mathsf T}\Psi_{U,0}w
   =(O_nw)^{\mathsf T}\Psi_U(O_nw)>0.
\]
Thus $\Psi_{U,0}$ is positive definite. Replacing $n,U$ by $m,V$
proves that $\Psi_{V,0}$ is positive definite as well.
Substituting the factorization of $Z$ and using cyclicity of the trace gives
\[
 \begin{split}
 \operatorname{tr}(\Psi_UZ\Psi_VZ^{\mathsf T})
 &=\operatorname{tr}
   (\Psi_UO_nZ_0O_m^{\mathsf T}\Psi_VO_mZ_0^{\mathsf T}O_n^{\mathsf T})\\
 &=\operatorname{tr}
   \bigl((O_n^{\mathsf T}\Psi_UO_n)Z_0
         (O_m^{\mathsf T}\Psi_VO_m)Z_0^{\mathsf T}\bigr)\\
 &=\operatorname{tr}(\Psi_{U,0}Z_0\Psi_{V,0}Z_0^{\mathsf T}).
 \end{split}
\]
The trace identity~\eqref{str:trace-square} was proved by matrix algebra
alone: it holds for every real rectangular matrix in place of $\pi$ and
every pair of symmetric positive semidefinite matrices of matching sizes
in place of $S^U_a,S^V_b$. Expanding the finite sums defining
$\Psi_U,\Psi_V$ and applying it, first to $Z$ with $S^U_a,S^V_b$ and then
to $Z_0$ with $\Psi_{U,0},\Psi_{V,0}$, gives
\begin{align}
 \sum_{a=1}^{N_U-1}\sum_{b=1}^{N_V-1}
       \|(S^U_a)^{1/2}Z(S^V_b)^{1/2}\|_F^2
  &=\operatorname{tr}(\Psi_UZ\Psi_VZ^{\mathsf T})\notag\\
  &=\operatorname{tr}(\Psi_{U,0}Z_0\Psi_{V,0}Z_0^{\mathsf T})\notag\\
  &=\|\Psi_{U,0}^{1/2}Z_0\Psi_{V,0}^{1/2}\|_F^2>0.
 \label{str:strict-tensor}
\end{align}
The strict inequality holds because positive definite square roots
are invertible: if the matrix inside the norm were zero, multiplication
by their inverses would give $Z_0=0$.

For $q>1$, Lemma~\ref{str:convex-difference} says that the scalar cost
is strictly Monge.  Since adjacent values in each list are distinct,
every coefficient $\mu_{ab}$ in~\eqref{str:mixed-difference} is strictly
positive.  The nonnegative summands in~\eqref{str:strict-tensor} cannot
all be zero, so their sum weighted by $\mu_{ab}$ is strictly positive.
For distinct matrices $\pi,\widetilde\pi$ with the same marginals,
$Z=\pi-\widetilde\pi$ is a nonzero zero-row-sum, zero-column-sum
direction.  Substitution into~\eqref{str:concavity-gap}, with
$0<\theta<1$, gives the strict concavity inequality.

Finally, if a minimizing plan $\pi$ were nonextreme, it could be written
as $(1-\theta)\pi^0+\theta\pi^1$ with $0<\theta<1$ and distinct
feasible $\pi^0,\pi^1$.  Strict concavity would give
\[
 F_q(\pi)>(1-\theta)F_q(\pi^0)+\theta F_q(\pi^1)
             \geq\min_{\pi'\in\Pi(p,r)}F_q(\pi')=F_q(\pi),
\]
a contradiction.  Every minimizer is thus extreme, and
Lemma~\ref{str:uniform-vertices} gives the uniform conclusion.  The
argument used only distinct geometric sample points and positive
lengths of their connecting edges; it never required distinct heights
of incomparable points.
\end{proof}

Strict concavity here forces minimizers to be extreme; it does not
force there to be only one minimizing extreme point.  For example,
two distinct vertices of a convex polytope can have the same minimum
value of a strictly concave function while every point between them
has a larger value.  No general uniqueness conclusion is part of
Proposition~\ref{str:strict-concavity}.  The exponent enters its proof
only through the strict positivity of the coefficients $\mu_{ab}$.
The same argument therefore gives strict concavity of $\mathcal F_c$ in
every nonzero fixed-marginal direction, and extremality of all its
minimizers, for every strictly Monge scalar cost $c$ on geometrically
distinct samples.

\begin{corollary}[Extreme local minimizers]\label{str:local-minima}
Under the distinct-sample hypotheses of Proposition~\ref{str:strict-concavity},
every local minimizer of $F_q$, $1<q<\infty$, on $\Pi(p,r)$ is extreme.
Here a local minimizer is a feasible plan whose objective is no larger
than that of every feasible plan in some Euclidean neighborhood.
With equal-size uniform marginals every local minimizer is a scaled
permutation; an extreme local minimizer with general marginals may
split mass.
\end{corollary}

This is the usual consequence of strict conditional concavity used in
graph matching; see Maron and Lipman~\cite[Section~2, Corollary~1]{maron2018}.
Its full proof for the LCA setting follows.

\begin{proof}
Let $\pi$ be a local minimizer and suppose, for contradiction, that it is not extreme. Then there are distinct feasible plans $\pi_0,\pi_1$ and $0<\theta<1$ such that $\pi=(1-\theta)\pi_0+\theta\pi_1$. Put $Z=\pi_1-\pi_0$. For every $0<t<\min\{\theta,1-\theta\}$, the identities
\[
 \pi+tZ=(1-\theta-t)\pi_0+(\theta+t)\pi_1,\qquad
 \pi-tZ=(1-\theta+t)\pi_0+(\theta-t)\pi_1
\]
express both plans as convex combinations of feasible plans, because
each coefficient lies in $(0,1)$ and each pair of coefficients sums
to one. They are therefore feasible. They are distinct because
$Z\ne0$ and $t>0$, their midpoint is $\pi$, and their Frobenius
distance from $\pi$ is $t\|Z\|_F$, which tends to zero as
$t\downarrow0$. Strict concavity gives
\[
 F_q(\pi)>
 \tfrac12\bigl(F_q(\pi+tZ)+F_q(\pi-tZ)\bigr).
\]
At least one of the two neighboring values is strictly smaller than $F_q(\pi)$, contradicting local minimality. With equal-size uniform marginals, every such local minimizer is consequently a scaled permutation. With general marginals an extreme local minimizer can split mass. \end{proof}

The fifth main theorem is now proved.

\begin{proof}[Proof of Theorem~\ref{thm:p2-E}]
Let the sampled lists, the probability vectors and the real-valued Monge cost $c$ be arbitrary. Concavity of $\mathcal F_c$ on the affine space of real matrices with the prescribed row and column sums is Proposition~\ref{str:concavity}. The existence of an extreme optimal coupling with at most $n_++m_+-1$ positive entries, of a scaled-permutation optimizer for equal-size uniform marginals, and of an extreme optimal coupling at $q=\infty$ for arbitrary finite kernels is Proposition~\ref{str:extreme-optimum}, and the costs $|a-b|^q$ with $1\le q<\infty$ are Monge by Lemma~\ref{str:convex-difference}. For geometrically distinct samples and $1<q<\infty$, strict concavity in every nonzero fixed-marginal direction and extremality of every global minimizer are Proposition~\ref{str:strict-concavity}, and extremality of every local minimizer is Corollary~\ref{str:local-minima}; the remark after Proposition~\ref{str:strict-concavity} explains why strictness does not imply uniqueness of the minimizing vertex.
\end{proof}

The relation of Theorem~\ref{thm:p2-E} to conditional concavity can now be stated precisely. For the squared scalar cost, expanding $(U_{ik}-V_{j\ell})^2$ and using the marginal equations gives
\[
 F_2(\pi)
 =\sum_{i,k}p_ip_kU_{ik}^2+\sum_{j,\ell}r_jr_\ell V_{j\ell}^2
   -2\operatorname{tr}(U\pi V\pi^{\mathsf T}).
\]
The first two terms are independent of $\pi$, and symmetry of $V$ identifies the four-index cross term with the displayed trace. This is the product-kernel energy of conditional-concavity methods: Maron and Lipman~\cite[Theorem~1]{maron2018} prove that it is concave in the fixed-marginal directions of doubly stochastic matrices when the two affinity matrices are generated by functions that are both conditionally positive definite, or both conditionally negative definite, of order one. LCA kernels have the corresponding property. By~\eqref{str:kernel-layer-expansion}, which is an entrywise identity valid for arbitrary sampled lists, and Lemma~\ref{str:sublevel-psd},
\[
 z^{\mathsf T}Uz=-\sum_{a=1}^{N_U-1}(u_{a+1}-u_a)\,z^{\mathsf T}S^U_az\le0
 \qquad\text{for every }z\in\mathbf1_n^\perp,
\]
with strict inequality for $z\ne0$ when the samples are geometrically distinct (Lemma~\ref{str:strict-tree}). Proposition~\ref{str:concavity} covers every Monge scalar cost on LCA-value grids, for arbitrary marginals and list sizes, through the finite mixed-difference expansion. All these objectives are quadratic in the coupling entries; what is extended is the class of scalar costs, for this kernel structure.

\begin{example}[Why the strictness hypotheses matter]\label{str:strictness-limits}
For $q=1$, arrange $\min_{j,\ell}V_{j\ell}>
\max_{i,k}U_{ik}$, for example by translating the target tree sufficiently
far upward.  Then $|U_{ik}-V_{j\ell}|=V_{j\ell}-U_{ik}$ for every
quadruple.  Summing using the marginals gives
\[
 F_1(\pi)=\sum_{j,\ell}r_jr_\ell V_{j\ell}
                 -\sum_{i,k}p_ip_kU_{ik},
\]
independent of $\pi$.  If $n=m=2$ with positive uniform masses, the
polytope contains both permutations and their nonextreme midpoint, so
all-minimizers-are-extreme is false at $q=1$.

Distinctness of geometric samples also cannot simply be omitted from
the strict assertion.  If all source labels denote the same point and
all target labels denote the same point, both kernels are constant.
The value $F_q$ is then constant over the whole coupling polytope for
every $q>0$.  More generally, coincident labels introduce directions
that the kernel may fail to distinguish.
\end{example}

\begin{example}[Nonconcavity below exponent one]\label{str:below-one}
Take two samples on a single upward path at heights $0,1$, and two
samples on another upward path at heights $10,11$.  The LCA height of
two points on an upward path is the greater of their heights, so
\[
 U=\begin{pmatrix}0&1\\1&1\end{pmatrix},\qquad
 V=\begin{pmatrix}10&11\\11&11\end{pmatrix}.
\]
With uniform two-point marginals, the feasible family is
\[
 \pi_\theta=
   \begin{pmatrix}\theta&1/2-\theta\\1/2-\theta&\theta\end{pmatrix},
       \qquad0\leq\theta\leq1/2.
\]
The algebraic expansion~\eqref{str:grid-expansion} holds even when the
mixed differences are negative; only its sign conclusion uses Monge.
Here there is one mixed difference,
\[
 \mu=11^q+9^q-2\,10^q.
\]
For $0<q<1$, the function $t\mapsto t^q$ is strictly concave on the
positive real line, because its second derivative is
$q(q-1)t^{q-2}<0$ there.  Since $10=(9+11)/2$ and $9\ne11$, strict concavity
gives $2\,10^q>9^q+11^q$, and hence $\mu<0$.  Both sublevel matrices
are $\bigl(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\bigr)$, so
the matrix $(S^U_1)^{1/2}\pi_\theta(S^V_1)^{1/2}$ has only one
possibly nonzero entry, its upper-left entry $\theta$.
Its squared Frobenius norm is therefore $\theta^2$, and
\eqref{str:quadratic-expansion} becomes
\[
 F_q(\pi_\theta)=\mathcal K_{c_q}(p,r)-\mu\theta^2.
\]
This function is strictly convex and nonconstant in $\theta$ because
$-\mu>0$.  In particular,
\[
 F_q(\pi_{1/4})
       -\tfrac12F_q(\pi_0)-\tfrac12F_q(\pi_{1/2})
       =\frac{\mu}{16}<0,
\]
which contradicts the concavity inequality.  Thus Proposition~\ref{str:concavity}
does not extend to $0<q<1$.  This example is not a proof that permutation
optimality fails in that range; failure of the concavity argument alone
does not establish such a failure.  Nor do the preceding results assert
concavity for an arbitrary nonnegative increasing loss of the absolute
discrepancy.
\end{example}

\section{Exact values as equality cases of the scalar distribution bound}
\label{str:exact-formulas}

The scalar kernel-distribution bound is classical
\cite[Lemma~6.1 and Proposition~6.2]{memoli2011}
\cite[Theorem~3.1]{chowdhury2019}.
We identify an explicit equality case: the identity plan
induces a monotone scalar coupling when paired kernel values have no
order reversal. The argument applies to arbitrary paired kernels with
that property; the tree-specific formula groups the cost by the least
common ancestor. In the common-tree formulation the condition concerns
the global order of LCA heights, including heights of incomparable
vertices. We include the scalar bound, the complete uncrossing argument,
and the tree grouping so every deduction can be checked directly.

\subsection{The kernel-value distribution bound}\label{str:distribution}
Every network coupling induces a coupling of the two distributions of kernel values, which gives a scalar lower bound for the network objective.

A finitely supported measure on $\mathbb R$ or on $\mathbb R^2$ is
determined by the masses it assigns to the finitely many points of its
support, and it is described below by these masses.
For any finite real kernel $U$ and probability vector $p$, define its
kernel-value distribution $\nu_U$ as the probability measure on $\mathbb R$
with
\[
 \nu_U(\{a\})=\sum_{\substack{i,k:\\U_{ik}=a}}p_ip_k\qquad(a\in\mathbb R),
\]
so that its support is the finite set of values of $U$ at pairs of
positive mass.
This is the distribution of $U_{\mathsf I\mathsf K}$ when $\mathsf I$ and $\mathsf K$ are independent
random sample indices with law $p$: explicitly,
$\mathbb P(\mathsf I=i,\mathsf K=k)=p_ip_k$.
The upright symbols $\mathsf I,\mathsf K$ denote random indices,
not sample-index sets.
Define $\nu_V$ in the same way using $V$ and $r$.
Equal kernel values are aggregated in this
measure.  The reduction from network distortion to transport between
kernel-value distributions is an established lower-bound principle;
see M\'emoli~\cite[Lemma~6.1 and Proposition~6.2]{memoli2011} and Chowdhury and M\'emoli~\cite[Theorem~3.1]{chowdhury2019}. We record the full
finite argument.

Write $\supp\nu_U$ and $\supp\nu_V$ for the finite sets of scalar values charged by $\nu_U$ and
$\nu_V$. A scalar coupling of these measures is a table
$\gamma=(\gamma(a,b))_{a\in\supp\nu_U,\,b\in\supp\nu_V}$ satisfying
\[
 \gamma(a,b)\geq0,\qquad
 \sum_{b\in\supp\nu_V}\gamma(a,b)=\nu_U(\{a\}),\qquad
 \sum_{a\in\supp\nu_U}\gamma(a,b)=\nu_V(\{b\}).
\]
The set of all such tables is denoted by
$\mathcal C(\nu_U,\nu_V)$.  It is nonempty because the table
$\nu_U(\{a\})\nu_V(\{b\})$ is feasible, and it is compact by the
same closedness and boundedness argument as for $\Pi(p,r)$.
Its support is the set of pairs $(a,b)$ with $\gamma(a,b)>0$.

\begin{lemma}[Scalar distribution lower bound]\label{str:scalar-lower-bound}
For every real-valued scalar cost $c$ on the finite value grid,
\begin{equation}\label{str:scalar-general-bound}
 \min_{\gamma\in\mathcal C(\nu_U,\nu_V)}
       \sum_{a,b}c(a,b)\gamma(a,b)
       \ \leq\ \min_{\pi\in\Pi(p,r)}\mathcal F_c(\pi),
\end{equation}
where $a,b$ range over the distinct positive-mass support values of
$\nu_U,\nu_V$.  Kernel values with zero mass may equivalently be
included as zero rows or columns.  In particular, if
$1\leq q<\infty$ and
\[
 W_q(\nu_U,\nu_V)
 =\left(\min_{\gamma\in\mathcal C(\nu_U,\nu_V)}
                   \sum_{a,b}|a-b|^q\gamma(a,b)\right)^{1/q},
\]
then
\begin{equation}\label{str:scalar-power-bound}
 W_q(\nu_U,\nu_V)\leq2\,\GW_q((U,p),(V,r)).
\end{equation}
The same inequality holds at $q=\infty$, with
$W_\infty$ defined explicitly by
\[
 W_\infty(\nu_U,\nu_V)
   =\min_{\gamma\in\mathcal C(\nu_U,\nu_V)}
                 \max_{(a,b)\in\operatorname{supp}\gamma}|a-b|.
\]
\end{lemma}

\begin{proof}
Given $\pi\in\Pi(p,r)$, take two independent samples
$(\mathsf I,\mathsf J)$ and $(\mathsf K,\mathsf L)$ from the finite joint law $\pi$.
Thus
$\mathbb P(\mathsf I=i,\mathsf J=j,\mathsf K=k,\mathsf L=\ell)
=\pi_{ij}\pi_{k\ell}$.
The distribution of $(U_{\mathsf I\mathsf K},V_{\mathsf J\mathsf L})$ is
\begin{equation}\label{str:induced-scalar}
 \gamma_\pi(a,b)
   =\sum_{\substack{i,k,j,\ell:\\U_{ik}=a,\ V_{j\ell}=b}}
                         \pi_{ij}\pi_{k\ell}.
\end{equation}
It has nonnegative entries.  Summing over $b$ and then using the row
marginals of $\pi$ gives
\[
 \sum_b\gamma_\pi(a,b)
   =\sum_{\substack{i,k:\\U_{ik}=a}}
       \left(\sum_j\pi_{ij}\right)
       \left(\sum_\ell\pi_{k\ell}\right)
   =\sum_{\substack{i,k:\\U_{ik}=a}}p_ip_k
   =\nu_U(\{a\}).
\]
For the other marginal, summing over $a$ groups all source
indices. The column marginal equations give
\[
 \sum_a\gamma_\pi(a,b)
 =\sum_{\substack{j,\ell:\\V_{j\ell}=b}}
       \left(\sum_i\pi_{ij}\right)
       \left(\sum_k\pi_{k\ell}\right)
 =\sum_{\substack{j,\ell:\\V_{j\ell}=b}}r_jr_\ell
 =\nu_V(\{b\}).
\]
Thus $\gamma_\pi$ is a feasible scalar coupling, and regrouping the
finite sum proves
\[
 \sum_{a,b}c(a,b)\gamma_\pi(a,b)
       =\sum_{i,k,j,\ell}c(U_{ik},V_{j\ell})\pi_{ij}\pi_{k\ell}
       =\mathcal F_c(\pi).
\]
The minimum over all scalar couplings cannot exceed the value at
$\gamma_\pi$.  This holds for every $\pi$, proving
\eqref{str:scalar-general-bound}.  The scalar minimum exists because
the finite scalar transport polytope is compact and the objective is
linear.  The network minimum exists because $\mathcal F_c$ is a finite
quadratic polynomial on the compact set $\Pi(p,r)$, even when
$c$ takes negative values.  In the power case all costs are
nonnegative; taking the increasing $q$th root and using
$2\GW_q=(\min_\pi F_q(\pi))^{1/q}$ gives
\eqref{str:scalar-power-bound}.

For the infinite exponent, a scalar pair $(a,b)$ has positive
$\gamma_\pi$-mass if and only if at least one of the nonnegative
summands in~\eqref{str:induced-scalar} is positive.  Such a summand is
positive exactly when both $(i,j)$ and $(k,\ell)$ belong to
$\operatorname{supp}\pi$.  Consequently the support maximum
of $|a-b|$ for $\gamma_\pi$ equals $\rho(\operatorname{supp}\pi)$.
Minimizing over the larger set of all scalar couplings gives the
asserted inequality at infinity.  The scalar bottleneck minimum
exists because its attained values belong to the finite set of
numbers $|a-b|$ on the scalar value grid. The set of attained values
is nonempty and finite, so it has a least element.
\end{proof}

\subsection{A complete scalar uncrossing argument}\label{str:scalar-uncrossing}
On the real line, the coupling that matches the two distributions monotonically is optimal for every Monge cost. We include a complete finite proof, because the equality case of Theorem~\ref{str:exact-identity} reduces to this statement.

\begin{lemma}[Monotone scalar couplings]\label{str:monotone-scalar}
Let two finitely supported probability measures on $\mathbb R$ be
given.  A coupling is called monotone if any two pairs $(a,b),(a',b')$
in its support satisfy
$(a-a')(b-b')\geq0$.  There is exactly one monotone coupling.
It minimizes every Monge scalar cost.  For a strictly Monge scalar
cost it is the unique minimizing coupling.  It also minimizes the
support maximum of $|a-b|$, although that bottleneck minimizer need
not be unique.
\end{lemma}

\begin{proof}
Aggregate repeated scalar support values and remove zero masses.
Write the resulting values as $a_1<\cdots<a_{N_1}$ and
$b_1<\cdots<b_{N_2}$, with positive masses $\alpha_i$ and $\beta_j$.
A scalar coupling is now a matrix $\gamma$ with these marginals.
A crossing means two positive entries
$\gamma_{i j'}$ and $\gamma_{i' j}$ with $i<i'$ and $j<j'$.
Absence of such a crossing is equivalent to the monotonicity in the
statement, since all retained scalar values are strictly ordered.

First take a Monge scalar cost $c$.  Its linear transport objective
has a minimizer on the compact transport polytope.  Among all
minimizers, choose one maximizing the continuous linear functional
\[
 \mathcal S(\gamma)=\sum_{i=1}^{N_1}\sum_{j=1}^{N_2} ij\,\gamma_{ij}.
\]
Such a choice exists: the set of minimizers is a nonempty closed subset
of a compact polytope, and hence compact.
Suppose this chosen coupling has a crossing at
$(i,j')$ and $(i',j)$.  Put
$\varsigma_0=\min\{\gamma_{i j'},\gamma_{i'j}\}>0$, and let $\widetilde\gamma$ be the matrix with
\[
 \widetilde\gamma_{ij'}=\gamma_{ij'}-\varsigma_0,\qquad
 \widetilde\gamma_{i'j}=\gamma_{i'j}-\varsigma_0,\qquad
 \widetilde\gamma_{ij}=\gamma_{ij}+\varsigma_0,\qquad
 \widetilde\gamma_{i'j'}=\gamma_{i'j'}+\varsigma_0,
\]
and all other entries unchanged.
Nonnegativity is preserved by the choice of $\varsigma_0$, and each of the rows $i,i'$ and of the columns $j,j'$
loses and gains the same mass $\varsigma_0$, so
$\widetilde\gamma$ is feasible.  The change in its scalar cost is
\[
 \varsigma_0\bigl(
 c(a_i,b_j)+c(a_{i'},b_{j'})
          -c(a_i,b_{j'})-c(a_{i'},b_j)\bigr)\leq0.
\]
If it is strictly negative, the original coupling was not minimizing.
If it is zero, $\widetilde\gamma$ is another minimizer, but
\[
 \mathcal S(\widetilde\gamma)-\mathcal S(\gamma)
   =\varsigma_0(ij+i'j'-ij'-i'j)
   =\varsigma_0(i'-i)(j'-j)>0,
\]
contradicting the secondary maximizing choice.  Thus some minimizing
coupling has no crossing.

We now prove that at most one coupling has no crossing.  Its first
entry must satisfy
\[
 \gamma_{11}=\min\{\alpha_1,\beta_1\}.
\]
Indeed, $\gamma_{11}$ cannot exceed either marginal.  If it were
strictly smaller than both, row one would have a positive entry in
some column $j'>1$, and column one would have a positive entry in
some row $i'>1$.  These entries would form a crossing.
The prescribed value of $\gamma_{11}$ exhausts at least one of its
two marginals.  Delete an exhausted row or column; if both are
exhausted, delete both.  In the case of unequal marginals, replace
the remaining marginal by its positive residual.  No other entry
in a deleted row or column can be positive because the assigned
entry has already exhausted it.  The restriction to the remaining
rows and columns still has no crossing, and its remaining marginals
are determined.  Apply the same argument to the first remaining
row and column.  At least one row or column is deleted each time,
so after finitely many steps every entry has been uniquely
determined.  This proves uniqueness of a monotone coupling.
For existence independently of any prescribed cost, apply the
preceding optimality argument to the identically zero scalar cost,
which is Monge.  That argument produces a noncrossing coupling.
The deletion procedure is valid after each step even though the
remaining total mass may be less than one: it uses only nonnegative
entries and equal remaining row and column totals.  When one of the
remaining index sets is empty, equality of those totals forces both
remaining totals to be zero, so every entry has been determined.
For an arbitrary Monge cost the earlier maximizing-score argument
produces a noncrossing minimizer; uniqueness of the noncrossing
coupling then proves that this same coupling minimizes every Monge
cost.  If the cost is strictly Monge, the uncrossing modification
strictly decreases cost whenever a crossing exists.  Every minimizer
is then noncrossing, and the uniqueness just proved makes the
minimizer unique.

It remains to establish the bottleneck assertion directly.
For ordered reals $a\leq a'$ and $b\leq b'$, set
$e=\max\{|a-b'|,|a'-b|\}$.  The inequalities
\[
 a-b\leq a'-b\leq e,\qquad
 b-a\leq b'-a\leq e
\]
give $|a-b|\leq e$.  Similarly,
\[
 a'-b'\leq a'-b\leq e,\qquad
 b'-a'\leq b'-a\leq e
\]
give $|a'-b'|\leq e$.  Hence
\begin{equation}\label{str:scalar-bottleneck-uncross}
 \max\{|a-b|,|a'-b'|\}
       \leq\max\{|a-b'|,|a'-b|\}.
\end{equation}

Every feasible scalar coupling has a nonempty support, and its
bottleneck cost belongs to the finite set
$\{|a_i-b_j|:1\leq i\leq N_1,\ 1\leq j\leq N_2\}$.
The set of attained costs is therefore a nonempty finite set and
has a smallest element $e_*$.  Couplings with cost at most $e_*$
are exactly the feasible couplings satisfying
$\gamma_{ij}=0$ whenever $|a_i-b_j|>e_*$.  They form a nonempty
compact subset of the transport polytope.  Choose in this set a
coupling maximizing $\mathcal S$.  If it has a crossing, the same four-entry
modification is feasible and, by
\eqref{str:scalar-bottleneck-uncross}, every added positive entry
still has discrepancy at most $e_*$.  It remains in the compact
set but strictly increases $\mathcal S$, a contradiction.  Hence it has
no crossing and must be the unique monotone coupling.  This
proves that the monotone coupling also minimizes the bottleneck
cost.  No assertion of strict uniqueness for this last objective
has been used or established.
\end{proof}

\subsection{Influence masses on a common combinatorial tree}
\label{str:influence}
On a common tree with a common probability vector, the distribution of LCA vertices of two independent samples has an explicit description by subtree masses.

Let $\mathcal T$ be a finite rooted combinatorial tree with vertex set
$\mathcal V$.  All sample points and all branch points are vertices;
one may subdivide edges to arrange this.  A vertex that is not sampled
is assigned probability zero.  Let $p=(p_v)_{v\in\mathcal V}$ satisfy
$p_v\geq0$ and $\sum_{v\in\mathcal V}p_v=1$, and let
$h,h':\mathcal V\to\mathbb R$ both increase strictly
from a child to its parent.  They determine two geometric realizations
of the same rooted tree by assigning an edge its positive difference
of endpoint heights.  The combinatorial LCA $u\vee w$ is the same in
the two realizations.  Their kernels are
$U_{uw}=h(u\vee w)$ and $V_{uw}=h'(u\vee w)$, and both use the
probability vector $p$.

Write $w\preceq v$ when $w$ is a descendant of $v$, allowing $w=v$.
A child of $v$ is a vertex directly joined to $v$ immediately below
it in the rooted tree.  For a vertex $v$, let
$M_p(v)=\sum_{w\preceq v}p_w$ be the mass of its descendant subtree,
including $v$ itself.  Define its influence mass by
\begin{equation}\label{str:influence-mass}
 \kappa_p(v)=M_p(v)^2-
                \sum_{\substack{w\text{ a child}\\\text{of }v}}M_p(w)^2.
\end{equation}
An empty child sum is zero.

\begin{lemma}[Distribution of LCA vertices]\label{str:influence-law}
The numbers $\kappa_p(v)$ are nonnegative and sum to one.
For two independent samples from $p$, the probability that their LCA
is $v$ equals $\kappa_p(v)$.  Consequently
\begin{equation}\label{str:height-distributions}
 \nu_U(\{a\})=\sum_{\substack{v\in\mathcal V:\\h(v)=a}}\kappa_p(v),\qquad
 \nu_V(\{b\})=\sum_{\substack{v\in\mathcal V:\\h'(v)=b}}\kappa_p(v)\qquad(a,b\in\mathbb R).
\end{equation}
\end{lemma}

\begin{proof}
Both samples lie in the descendant subtree of $v$ with probability
$M_p(v)^2$.  Within that event, their LCA is strictly below $v$
exactly when both samples lie in the descendant subtree of the same
child of $v$.  These child events are disjoint, because different
child subtrees are disjoint.  The event for a child $w$ has probability
$M_p(w)^2$.  Subtracting the probabilities of these disjoint events
gives~\eqref{str:influence-mass} as the probability of LCA $v$, proving
nonnegativity.

One can also verify the sign algebraically.  If the child masses
are $M_1,\ldots,M_d$, then
$M_p(v)=p_v+\sum_{a=1}^dM_a$, so
\[
 \kappa_p(v)
   =p_v^2+2p_v\sum_{a=1}^dM_a
                  +2\sum_{1\leq a<b\leq d}M_aM_b\geq0.
\]
Summing~\eqref{str:influence-mass} over all vertices cancels every
nonroot squared mass once: it occurs positively at that vertex
and negatively in the child sum of its unique parent.
Only the squared mass at the root remains, and it equals $1^2=1$.
Finally, the scalar value of the LCA kernel is $h(v)$ or $h'(v)$
on the event that the combinatorial LCA is $v$.
The asserted distributions follow by summing these event
probabilities, with equal heights aggregated if necessary.
\end{proof}

\begin{theorem}[Exact evaluation without global height-order reversals]
\label{str:exact-identity}
In the common-tree setting above, suppose
\begin{equation}\label{str:global-order}
 (h(v)-h(w))(h'(v)-h'(w))\geq0
 \quad\text{whenever }\kappa_p(v)\kappa_p(w)>0.
\end{equation}
Then the identity coupling $\pi^{\mathrm{id}}_{uv}
=p_u\mathbf 1_{\{u=v\}}$ is globally optimal for every Monge
scalar cost $c$, and
\begin{equation}\label{str:exact-general}
 \min_{\pi\in\Pi(p,p)}\mathcal F_c(\pi)
       =\sum_{v\in\mathcal V}\kappa_p(v)c(h(v),h'(v)).
\end{equation}
In particular,
\begin{align}
 \GW_q((U,p),(V,p))
   &=\frac12\left(\sum_{v\in\mathcal V}
          \kappa_p(v)|h'(v)-h(v)|^q\right)^{1/q},
       &&1\leq q<\infty,\label{str:exact-q}\\
 \GW_\infty((U,p),(V,p))
   &=\frac12\max_{\kappa_p(v)>0}|h'(v)-h(v)|.
       \label{str:exact-infinity}
\end{align}
\end{theorem}

\begin{proof}
The proposed identity plan is feasible: row $u$ has its single
possibly positive entry $p_u$ in column $u$, and column $u$ has the
same mass.  Under its product with itself, two independent label
pairs are $(u,u)$ and $(w,w)$ with probability $p_up_w$.
Their two LCA values are
$(h(u\vee w),h'(u\vee w))$.
Lemma~\ref{str:influence-law} therefore shows that the induced
scalar coupling is
\begin{equation}\label{str:identity-scalar-law}
 \Gamma(a,b)=\sum_{\substack{v\in\mathcal V:\\(h(v),h'(v))=(a,b)}}
       \kappa_p(v)\qquad(a,b\in\mathbb R).
\end{equation}
It has the scalar marginals in~\eqref{str:height-distributions}.
Condition~\eqref{str:global-order} states exactly that every pair
of its positive-mass support points has nonnegative coordinate
order product, so $\Gamma$ is monotone.  Lemma~\ref{str:monotone-scalar}
says that its scalar $c$-cost is the minimum among all scalar
couplings of those marginals.  Hence every feasible network coupling
$\pi$ satisfies
\[
 \mathcal F_c(\pi)
 \ \geq\ \min_{\gamma\in\mathcal C(\nu_U,\nu_V)}
                     \sum_{a,b}c(a,b)\gamma(a,b)
 \ =\ \sum_{v}\kappa_p(v)c(h(v),h'(v)),
\]
where the inequality is Lemma~\ref{str:scalar-lower-bound}.
The identity plan attains the expression on the right by
\eqref{str:identity-scalar-law}.  This proves both global optimality
and~\eqref{str:exact-general}.  Applying the result to $|a-b|^q$,
which is Monge for $q\geq1$, and then applying the normalization
in~\eqref{str:gw-finite} gives~\eqref{str:exact-q}.

For the infinite exponent, Lemma~\ref{str:monotone-scalar} says
that the same $\Gamma$ is a scalar bottleneck minimizer.
Its support maximum is
$\max_{\kappa_p(v)>0}|h'(v)-h(v)|$.
The infinite-exponent part of Lemma~\ref{str:scalar-lower-bound}
makes this a lower bound for $\rho(\operatorname{supp}\pi)$ for every network coupling.
The identity plan attains it by~\eqref{str:identity-scalar-law}.
Multiplying by $1/2$ gives~\eqref{str:exact-infinity}.
\end{proof}

\begin{remark}[What the order hypothesis allows]\label{str:order-scope}
The no-reversal condition~\eqref{str:global-order} only concerns
vertices with positive influence mass.  Zero masses at unsampled
vertices are allowed. Such a vertex may still have positive influence
mass: if two of its child subtrees have positive mass, their cross term
in the formula of Lemma~\ref{str:influence-law} is positive.
The order condition therefore concerns $\kappa_p(v)>0$, not merely
$p_v>0$.  Heights may move upward or downward at
different vertices.  Ties may separate, and distinct heights may
merge into a tie, provided that the displayed pairwise product
remains nonnegative.  The condition is stronger than preservation
of ancestry: incomparable vertices have no ancestral-order
constraint, but their heights still enter
\eqref{str:global-order}.
\end{remark}

\begin{corollary}[Uniqueness of the identity under injective heights]
\label{str:identity-unique}
Assume the setting of Theorem~\ref{str:exact-identity}, assume every
vertex has positive probability, and assume both $h$ and $h'$
are injective on the entire vertex set, meaning that each function
takes different values at any two different vertices.  Then the identity is
the unique optimal network coupling for every $1<q<\infty$.
\end{corollary}

\begin{proof}
The formula in Lemma~\ref{str:influence-law} gives
$\kappa_p(v)\geq p_v^2>0$ for every vertex.  Thus the support
of~\eqref{str:identity-scalar-law} consists of the pairs
$(h(v),h'(v))$ for all vertices $v$.  For $q>1$,
Lemma~\ref{str:convex-difference} makes $|a-b|^q$ strictly Monge.
By Lemma~\ref{str:monotone-scalar}, $\Gamma$ is the unique
minimizer of the scalar problem.

Let $\pi$ be any optimal network coupling.  Its induced scalar
coupling $\gamma_\pi$ has cost $F_q(\pi)$, by
Lemma~\ref{str:scalar-lower-bound}.  Theorem~\ref{str:exact-identity}
identifies this optimal network value with the optimal scalar
value.  Therefore $\gamma_\pi$ is scalar-optimal and must equal
$\Gamma$.
If $\pi_{ij}>0$, the product of this entry with itself has weight
$\pi_{ij}^2>0$ in~\eqref{str:induced-scalar}.  Its scalar pair is
$(U_{ii},V_{jj})=(h(i),h'(j))$ because the diagonal LCA of a
vertex with itself is that vertex.  All summands in
\eqref{str:induced-scalar} are nonnegative, so this pair has
positive mass in $\gamma_\pi=\Gamma$.
There must consequently be a vertex $v$ with
$h(i)=h(v)$ and $h'(j)=h'(v)$.
Injectivity of $h$ gives $v=i$; injectivity of $h'$ then gives
$j=v=i$.  Every positive entry of $\pi$ is diagonal.
The row marginal equation now forces $\pi_{ii}=p_i$ for every
$i$.  Hence $\pi=\pi^{\mathrm{id}}$.
\end{proof}

\begin{example}[Uniqueness can fail at infinity]\label{str:infinity-tie}
Consider a rooted tree with two leaves and one root, all three
vertices having mass $1/3$.  Take source heights $(0,1,3)$ and
target heights $(0,1,10)$ in the order (first leaf, second leaf,
root).  Both height functions are injective and have the same
global order.  The identity plan has support distortion $7$:
the root diagonal and every off-diagonal entry change from $3$
to $10$, and the two leaf diagonal discrepancies are zero.
The plan interchanging the leaves and fixing the root also has
support distortion $7$: its leaf diagonal discrepancies are $1$,
its root diagonal discrepancy is $7$, and all off-diagonal
discrepancies are $7$.

Every feasible plan has a positive entry in the target-root
column because that column has mass $1/3$.  If $\pi_{i,\mathrm{root}}>0$,
the pair of this entry with itself contributes the discrepancy
$|U_{ii}-10|$.  All source LCA values, and in particular all
$U_{ii}$, are at most $3$.  Thus $|U_{ii}-10|\geq7$, and every
plan has support distortion at least $7$.  The two exhibited
plans are both optimal, with $\GW_\infty=7/2$.
The strict finite-exponent uniqueness conclusion therefore
cannot be carried over to the infinite exponent.
\end{example}

\begin{example}[Ancestral order alone does not suffice]
\label{str:order-counterexample}
Use the same three-vertex rooted tree and uniform masses, now
with source heights $(0,1,3)$ and target heights
$(5/2,3/2,3)$ in the common vertex labeling.
Every child remains strictly below its parent in both trees.
Both leaves move upward, but their mutual height order reverses.
All off-diagonal LCA entries in both kernels equal $3$.
For the identity coupling and squared loss, only the two leaf
diagonals contribute, giving
\[
 F_2(\pi^{\mathrm{id}})
   =\frac{(5/2-0)^2+(3/2-1)^2}{9}
   =\frac{25/4+1/4}{9}=\frac{13}{18}.
\]
For the permutation interchanging the two leaves and fixing
the root, the diagonal discrepancies are $3/2,3/2,0$, so
\[
 F_2(\pi^{\mathrm{swap}})
   =\frac{(3/2)^2+(3/2)^2}{9}=\frac12<\frac{13}{18}.
\]
Thus identity optimality fails if the global order condition
is replaced merely by preservation of ancestry, even when
every changed leaf moves upward.

One can also certify the exact optimum here without numerical
optimization.  Proposition~\ref{str:extreme-optimum} reduces the
minimum to the six permutations.  Write a permutation as the
ordered list of target vertices assigned to the source first
leaf, second leaf, and root, with target vertices denoted
$a,b,s$ and heights $5/2,3/2,3$.  Distinct source vertices are
sent to distinct target vertices, so every off-diagonal
discrepancy remains zero.  For a permutation $\sigma$ the
entire cost is therefore
$\frac19\sum_{i=1}^3|h_i-h'_{\sigma(i)}|^2$, where
$h_1=0,h_2=1,h_3=3$ are the ordered source heights, and
$h'_a=5/2,h'_b=3/2,h'_s=3$ are the target heights.
The factor $1/9$ is the product of the two matched masses $1/3$
in each ordered pair.  The three squared diagonal discrepancies
and their resulting costs are as follows:
\[
\begin{array}{c|c|c}
 \sigma & 9F_2(P_\sigma/3)&F_2(P_\sigma/3)\\ \hline
 (a,b,s)&25/4+1/4+0&13/18\\
 (a,s,b)&25/4+4+9/4&25/18\\
 (b,a,s)&9/4+9/4+0&1/2\\
 (b,s,a)&9/4+4+1/4&13/18\\
 (s,a,b)&9+9/4+9/4&3/2\\
 (s,b,a)&9+1/4+1/4&19/18
\end{array}
\]
The smallest value is $1/2$, attained by the leaf interchange.
With the normalization of Section~\ref{subsec:p2-definitions}, the resulting distance is
$\GW_2=\frac12(1/2)^{1/2}=1/(2\sqrt2)$.
\end{example}

\begin{proposition}[A different exact condition at exponent one]
\label{str:one-sided-one}
In the common-tree setting, suppose that
$h'(v)\geq h(v)$ for every vertex of positive influence mass.
No global order condition is required.  Then the identity
coupling is optimal for $q=1$ and
\[
 \GW_1((U,p),(V,p))
      =\frac12\sum_v\kappa_p(v)\bigl(h'(v)-h(v)\bigr).
\]
The corresponding statement with all inequalities reversed
also holds, with the signs of the differences reversed.
\end{proposition}

\begin{proof}
For any real $a,b$, $|a-b|\geq b-a$.  Apply this inequality
term by term in $F_1(\pi)$ and use the marginals to obtain
\begin{align*}
 F_1(\pi)
 &\geq\sum_{i,k,j,\ell}
                  (V_{j\ell}-U_{ik})\pi_{ij}\pi_{k\ell}\\
 &=\sum_{j,\ell}p_jp_\ell V_{j\ell}
                    -\sum_{i,k}p_ip_k U_{ik}\\
 &=\sum_v\kappa_p(v)\bigl(h'(v)-h(v)\bigr).
\end{align*}
The last equality follows by taking the means of the two
distributions in~\eqref{str:height-distributions}.
The identity coupling has cost
$\sum_v\kappa_p(v)|h'(v)-h(v)|$ by
\eqref{str:identity-scalar-law}.
Under the sign assumption this is exactly the displayed
lower bound, since terms with $\kappa_p(v)=0$ do not
contribute.  The identity is therefore optimal, and the
factor $1/2$ gives the stated distance.
For completeness, suppose instead that $h(v)\geq h'(v)$ whenever
$\kappa_p(v)>0$. Applying $|a-b|\geq a-b$ and summing with the
fixed marginals gives
\[
 F_1(\pi)\geq
 \sum_{i,k}p_ip_kU_{ik}-\sum_{j,\ell}p_jp_\ell V_{j\ell}
 =\sum_v\kappa_p(v)\bigl(h(v)-h'(v)\bigr).
\]
The identity cost equals this lower bound because every difference
with positive coefficient is now nonnegative. Dividing that exact
minimum by two proves the reversed-sign assertion as well.
\end{proof}

\begin{remark}[Scope of the structural results]\label{str:final-scope}
The finite-threshold decomposition proves concavity for
real-valued Monge scalar costs on LCA kernels.
The distinct-point argument strengthens it to strict
concavity for the powers $1<q<\infty$.
Extreme optimal plans at $q=\infty$ follow separately from
support containment and apply to arbitrary finite kernels.
The exact common-tree formulas require either the global
no-reversal condition for $1\leq q\leq\infty$, or the
different one-sided condition just proved for $q=1$.
These hypotheses and conclusions are independent of the
leaf-mass comparison in Theorem~\ref{thm:p2-A}; that comparison is
not used in any proof in these appendices.
\end{remark}

\end{document}